\documentclass[a4paper,11pt,reqno]{amsart}
\usepackage[T1]{fontenc}
\usepackage[utf8]{inputenc}
\usepackage{lmodern}
\usepackage{amsmath,amssymb,amsthm,mathtools}
\usepackage{booktabs,array,xcolor,float}
\usepackage[hmargin=0.95in,vmargin=0.85in]{geometry}
\usepackage{url}
\usepackage{microtype}
\usepackage[colorlinks=true,linkcolor=blue!50!black,citecolor=green!35!black,urlcolor=blue!50!black]{hyperref}

\theoremstyle{plain}
\newtheorem{maintheorem}{Theorem}

\newtheorem{lemma}{Lemma}[section]
\newtheorem{proposition}[lemma]{Proposition}
\numberwithin{equation}{section}

\allowdisplaybreaks[2]

\newcommand{\E}{\mathbb{E}}
\newcommand{\PP}{\mathbb{P}}
\newcommand{\U}{\mathbb{U}}
\newcommand{\Qlaw}{\mathbb{Q}}
\newcommand{\e}{\mathrm{e}}
\newcommand{\ii}{\mathrm{i}}
\newcommand{\dif}{\mathrm{d}}
\newcommand{\eps}{\varepsilon}
\newcommand{\ind}{\mathbf{1}}
\newcommand{\T}{\mathsf{T}}
\newcommand{\J}{\mathbf{J}}             
\newcommand{\Ent}{\mathsf{H}}
\newcommand{\Lat}{\mathcal{L}}          
\newcommand{\past}{\mathcal{G}}         
\newcommand{\Reg}{\mathrm{Reg}}
\newcommand{\opp}{\iota}                
\newcommand{\cz}{\zeta}                 
\newcommand{\codeg}{\mathrm{c}}
\newcommand{\dett}{\mathrm{const}}      
\newcommand{\cut}{\vartheta}            
\newcommand{\regs}{\mathcal{R}}         
\newcommand{\Nreg}{\mathcal{N}}         
\newcommand{\main}{\mathsf{M}}          
\DeclareMathOperator{\Col}{Col}
\DeclareMathOperator{\per}{per}
\DeclareMathOperator{\tr}{tr}
\DeclareMathOperator{\Var}{Var}
\DeclareMathOperator{\Cov}{Cov}

\DeclareMathOperator{\inj}{inj}
\DeclareMathOperator{\homm}{hom}

\newcommand{\new}{\mathrm{new}}
\newcommand{\op}{\mathrm{op}}

\newcommand{\leanname}[1]{\texttt{\detokenize{#1}}}
\newcommand{\leanversion}{4.36.0}   
\newcommand{\leanrepository}{\small\url{https://github.com/emmavine/asymptotic-combinatorics/tree/main/intercalates/lean}}
\newcommand{\leanstatus}{Theorems~\ref{thm:clt}, \ref{thm:comparison} and~\ref{thm:sub} have been formally verified in Lean~4 with the library Mathlib, without any hypothesis\leanvariance. Section~\ref{sec:formal} says exactly what is verified and what is not.\leanaudit}
\newcommand{\leanvariance}{; this includes the variance and the polynomial rate for the entropy}
\newcommand{\leanvarianceitem}{\item Theorem~\ref{thm:clt}, variance: \leanname{Variance.theoremVariance}. $\E(X-\E X)^2/n^2\to\frac14$.}
\newcommand{\leanrateitem}{\item Theorem~\ref{thm:comparison}(a), rate: \leanname{Variance.Rate.entropyRate}. There are $c_*>0$, $C$ and $n_0$ such that for all $n\ge n_0$ and all $t\le n-b$ the relative entropy of the first $t$ rows is at most $Cn^{-c_*}$.}
\newcommand{\leanaudit}{ A separate AI agent, which had not written the proofs, compared the formal statements with the theorems of this paper, recompiled the development and had every module with declarations checked again by the program \texttt{leanchecker}, Mathlib being taken as compiled. It found no discrepancy. This does not replace a review by an expert.}
\newcommand{\programsplace}{The programs accompany the source files of this paper, in the folder \texttt{program}.}

\pdftrailerid{}
\hypersetup{pdftitle={A central limit theorem for intercalates in random Latin squares},pdfauthor={Emma Vine},pdfdisplaydoctitle=true}

\begin{document}

\title[Intercalates in random Latin squares]{A central limit theorem for intercalates\\ in random Latin squares}
\author{Emma Vine}
\email{emma.vine000@gmail.com}

\begin{abstract}
An intercalate of a Latin square is a $2\times2$ subsquare. Let $X$ be the number of intercalates of a uniformly random Latin square of order $n$. We prove that $X$ has mean $n(n-1)/4+o(n)$ and variance $(\frac14+o(1))n^2$, and that $(X-n(n-1)/4)/n$ converges in law to a centred Gaussian variable of variance $1/4$. This answers a question of Kwan, Sah and Sawhney and of Kopfov\'a, Kwan, Montgomery and Petrova. The latter report that an AI model seems to have answered their questions, in proofs which are not published, and we claim no priority. The proof compares the square with the array obtained by choosing one row after the other, uniformly among the permutations compatible with the previous rows. We show that the relative entropy of the first $n-n^{1/200}$ rows of a random Latin square with respect to this construction tends to zero, with a polynomial rate; in total variation, this comparison was announced before by Mira, and our proof uses several ideas from that work. Since the rows are exchangeable, the limit law of $X$ is determined by a small proportion of the rows, for which the construction can be analysed step by step. The theorems have been formally verified in Lean~4.
\end{abstract}

\maketitle

\section{Introduction}\label{sec:intro}

\subsection{The question}
A \emph{Latin square} of order $n$ is an $n\times n$ array filled with $n$ symbols, such that every symbol occurs exactly once in each row and in each column. An \emph{intercalate} is a $2\times2$ subsquare: two rows and two columns whose four cells contain only two symbols. Intercalates are the smallest places where a Latin square can be modified, since exchanging the two symbols of an intercalate gives another Latin square. Let $X$ be the number of intercalates of a uniformly random Latin square of order $n$.

McKay and Wanless \cite{MW} proved that $X\ge n^{3/2-o(1)}$ with probability $1-o(1)$, and conjectured that $X=(1+o(1))n^2/4$ with probability $1-o(1)$ (see \cite[p.~1]{KSS}). This is now known. The lower bound is due to Kwan and Sudakov \cite{KS}, and the upper bound to Kwan, Sah and Sawhney \cite[Theorem~1.1]{KSS}, who also give nearly optimal bounds for the probability of large deviations. For the mean, what was known is $\E X=(\frac14+o(1))n^2$: this is contained in a result of Allsop and Wanless \cite{AW} on Latin rectangles with any number of rows, and in \cite[Theorem~1.4]{KKMP}.

How does $X$ fluctuate? Kwan, Sah and Sawhney ask for a better understanding of the mean and of the law of $X$; they note that even the variance is not easy to estimate, and they expect a Gaussian limit with a standard deviation of order $n$ \cite[Section~1.1, p.~3]{KSS}. Kopfov\'a, Kwan, Montgomery and Petrova \cite{KKMP} come back to the question: ``we do not yet know the distribution of the fluctuations'' \cite[Section~1.5, p.~5]{KKMP}. They expect a Gaussian limit with variance $(\frac14+o(1))n^2$, and explain that their method would need the probabilities of small configurations with a relative error $o(n^{-2})$. In an update on the same page they report that an AI model seems to be able to answer all the questions of their list, this one included, and that they plan to verify these proofs and to explore how to disseminate the ideas. We have not seen these proofs and know of no published version of them; we claim no priority over them. Theorem~\ref{thm:clt} below gives the limit law, the variance and the mean up to $o(n)$.

\subsection{Results}
Our main result is the following.
\begin{maintheorem}\label{thm:clt}
Let $X$ be the number of intercalates of a uniformly random Latin square of order $n$. As $n\to\infty$,
\[
 \E X=\frac{n(n-1)}4+o(n),\qquad\Var X=\Bigl(\frac14+o(1)\Bigr)n^2\qquad\text{and}\qquad\frac{X-n(n-1)/4}n\Longrightarrow\mathcal N\bigl(0,\tfrac14\bigr),
\]
where $\Longrightarrow$ denotes convergence in law.
\end{maintheorem}

The centring matters: the difference between $n(n-1)/4$ and $n^2/4$ is half the standard deviation of the limit law. The mean and the variance do not follow from the convergence in law, and need a separate argument.

Let $\U$ be the uniform law on Latin squares of order $n$. We write a Latin square as the list $(M_1,\dots,M_n)$ of its rows. Let $\Qlaw$ be the law of the \emph{row by row construction}: $M_{t+1}$ is chosen uniformly at random among the permutations which agree nowhere with $M_1,\dots,M_t$. Such permutations exist as long as $t<n$, by Hall's theorem, so the construction always produces a Latin square; but it does not produce all of them with the same probability, already for $n=4$. Let $b=\lfloor n^{1/200}\rfloor$ and let $\Ent_n$ be the relative entropy of the law of $(M_1,\dots,M_{n-b})$ under $\U$ with respect to its law under $\Qlaw$.

\begin{maintheorem}\label{thm:comparison}
\begin{enumerate}
\item[(a)] There is an absolute constant $c_*>0$ such that $\Ent_n=O(n^{-c_*})$ as $n\to\infty$. Consequently the total variation distance between the laws of $(M_1,\dots,M_t)$ under $\U$ and under $\Qlaw$ tends to zero, uniformly in $t\le n-b$.
\item[(b)] If $k=k(n)=o(n^{1/3})$, the law of the first $k$ rows of a uniformly random Latin square is within $o(1)$, in total variation, of the uniform law on $k\times n$ Latin rectangles.
\end{enumerate}
\end{maintheorem}

A $k\times n$ \emph{Latin rectangle} is a $k\times n$ array of $n$ symbols in which no symbol is repeated in a row or in a column. Our proof of (a) gives $c_*=\frac1{800}$, which is not optimised. The second assertion of (a) follows from the first: relative entropy decreases when the last rows are forgotten, and Pinsker's inequality bounds the distance by $\sqrt{\Ent_n/2}$.

As an illustration of the method we also give a short proof of a theorem of Allsop and Wanless \cite{AW}. They prove more: their result holds for Latin rectangles, with the bound $O(1/n)$ for the probability of the exceptional event. A \emph{subsquare} of order $m$ is a set of $m$ rows and $m$ columns whose cells contain only $m$ symbols; it is proper if $m<n$.

\begin{maintheorem}[Allsop and Wanless]\label{thm:sub}
With probability $1-o(1)$ a uniformly random Latin square of order $n$ has no proper subsquare of any order $m\ge4$.
\end{maintheorem}

\subsection{What was known about the comparison, and what is new}\label{ss:credit}
Statements of the type of Theorem~\ref{thm:comparison} have appeared before, in the following order.
\begin{itemize}
\item Kopfov\'a, Kwan, Montgomery and Petrova \cite[Theorem~1.2]{KKMP} proved the case $k=2$ of (b): the first two rows are close in total variation to two uniformly random permutations which agree nowhere. This resolves a conjecture essentially due to Cameron, and stated in this form, it seems, by Cavenagh, Greenhill and Wanless \cite{CGW}, who studied the cycles formed by two rows (see \cite[p.~2]{KKMP}). The authors of \cite{KKMP} ask for the case of an arbitrary constant $k$, and for pointwise versions \cite[Section~1.5]{KKMP}.
\item Mineev and Devin \cite[Corollary~5.7]{Mineev} announce that for $d\le n^{3/5}/4-25\log n$ and large $n$ the number of ways to complete a $d\times n$ Latin rectangle to a Latin square does not depend on the rectangle, up to a factor which is $1+O(n^{-1/4})$ if $d\le n^{0.55}$. This means that the first $d$ rows have, up to this factor, the same probability as in a uniform rectangle, pointwise. It is much stronger than (b), but concerns fewer rows than (a).
\item Mira \cite[Corollary~5.3]{Mira} announces that for every $h$ with $n-h\to\infty$ the first $h$ rows are within $o(1)$ in total variation of the row by row construction, and that for $h\le(1-\eps)n$, with $\eps>0$ fixed, they are also close to a uniform Latin rectangle. In total variation this is stronger than Theorem~\ref{thm:comparison}, since it covers more rows. According to its page, this preprint is mainly AI-generated and has not been verified by a human.
\end{itemize}
We have not verified the last two proofs, and we do not use the results. So what is new in Theorem~\ref{thm:comparison} is not the comparison in total variation; it is the convergence to zero of the relative entropy, with a polynomial rate, which our proof for the variance requires. As far as we know, Theorem~\ref{thm:clt} is new, with the reservation made above about the unpublished answers mentioned in \cite{KKMP}.

Our proof of Theorem~\ref{thm:comparison} owes much to \cite{Mira}, more than a general plan. The following is taken from there, sometimes with a different proof:
\begin{itemize}
\item the comparison of the last rows with the first ones after a random ordering, and the idea of paying for the last rows by early blocks (there, blocks of two and three rows for the last three rows; our use of two disjoint blocks of $b$ rows in an entropy inequality is different);
\item the comparison of $\log Z$ for $j$ rows of a fixed Latin square and for a random $j$-regular graph, through words in which every row is repeated (Proposition~\ref{prop:comp}, see \cite[Section~2.2 and Lemma~2.1]{Mira});
\item the expansion by trees of Appendix~\ref{app:disc}, the passage to perfect matchings by a Gamma variable and the reduction of $\log Z$ to finitely many subgraph counts (Section~\ref{sec:polynomial}), which follow \cite[Appendix~A and Section~2.2]{Mira} closely;
\item the comparison of consecutive degrees (Lemma~\ref{lem:coupling}, see \cite[Appendix~B]{Mira}) and the relabelling of a block of rows (Lemma~\ref{lem:pack}, see \cite[Lemma~5.1]{Mira});
\item essentially, the concentration statement of Section~\ref{sec:conc}: \cite[Proposition~B.1]{Mira} shows that $\E_j\lvert Z/z_j-1\rvert$ has a small sum over the degrees, for the same graphs. Our proof is different and gives the rate $O(j^{-3/2}+n^{-2})$ for $j\ge b$;
\item the formula \eqref{eq:Lsim} for the number of Latin squares, as the product of the mean numbers of perfect matchings \cite[Section~5]{Mira}. Mira also evaluates the product, as $(1+o(1))\,\e^{5/6-n/2}(n!)^{3n}/(n^2)!$; we do not. This value is also announced by Mineev and Devin \cite{Mineev}, with a formal proof in Lean; for Latin rectangles with $o(n/\log^2n)$ rows see also Leckey, Liebenau and Wormald \cite{LLW}.
\end{itemize}
Lemma~\ref{lem:gamma} and the identity \eqref{eq:wick} are due to Divoux and Wang \cite{DW}. What we have not found in \cite{Mira} is the proof that the relative entropy tends to zero (there the relative entropy of a modified construction is shown to be bounded), the second moment of Section~\ref{sec:few} and the centred moments of Section~\ref{sec:moments}. The first part of the paper, Sections~\ref{sec:matchings} to~\ref{sec:subsquares}, is independent of \cite{Mira}.

Except for Section~\ref{sec:few} and the comparison of two blocks of rows in Section~\ref{ss:two}, the proof of Theorem~\ref{thm:comparison} is the transposition to complete bipartite graphs of the proof given in \cite{OF}, with the same debts, for one-factorizations of complete graphs; these are the analogue of Latin squares when $K_{n,n}$ is replaced by $K_{2n}$.

\subsection{How the paper has been checked}\label{ss:status}
The paper is self-contained: it can be read without \cite{OF} and without the formal proof, and uses only standard results. We claim no rate of convergence in Theorem~\ref{thm:clt}. \leanstatus\ No human expert has checked the paper; see the declaration at the end.

\subsection{Organisation}
After Section~\ref{sec:idea}, which explains the idea, the paper has two parts. In the first one, Sections~\ref{sec:matchings} to~\ref{sec:subsquares}, we deduce Theorems~\ref{thm:clt} and~\ref{thm:sub} from Theorem~\ref{thm:comparison}: Sections~\ref{sec:matchings} to~\ref{sec:blocks} prove a central limit theorem for the first $\kappa n$ rows of the construction, where $\kappa$ is a small constant; the limit law follows in Section~\ref{sec:limit}, the variance and the mean in Section~\ref{sec:variance} and Theorem~\ref{thm:sub} in Section~\ref{sec:subsquares}. The second part, Sections~\ref{sec:counting} to~\ref{sec:entropy}, proves Theorem~\ref{thm:comparison}; it uses nothing from the first part except the elementary Lemma~\ref{lem:crude}. An overview is given in Section~\ref{ss:overview}, and three long computations are placed in Appendices~\ref{app:few} to~\ref{app:disc}. The last sections describe the formal verification (Section~\ref{sec:formal}), numerical data (Section~\ref{sec:numerics}) and what is not proved (Section~\ref{sec:remarks}).

\section{The idea}\label{sec:idea}

\subsection{Latin squares as lists of perfect matchings}
Let $V_1$ be the set of columns and $V_2$ the set of symbols, $|V_1|=|V_2|=n$, and let $K_{n,n}$ be the complete bipartite graph with sides $V_1$ and $V_2$. A row is a bijection from the columns to the symbols, that is, a perfect matching of $K_{n,n}$, and a Latin square is a list $\Lat=(M_1,\dots,M_n)$ of perfect matchings such that every edge lies in exactly one of them. In this paper a \emph{graph} is a simple bipartite graph with sides $V_1$ and $V_2$, unless we say otherwise.

The union of two rows is a disjoint union of cycles of even length at least $4$, and the intercalates in these two rows are the cycles of length four. For $i\ne k$ let $X_{ik}$ be the number of cycles of length four in $M_i\cup M_k$. Then
\[
 X=\sum_{1\le i<k\le n}X_{ik}.
\]

\subsection{Exchangeability}
Under the law $\Qlaw$ of the row by row construction, $X$ can be followed step by step. By Theorem~\ref{thm:comparison} the laws $\U$ and $\Qlaw$ are close, but this has two limits. The last rows are not covered. And the bound for the total variation distance is only $O(n^{-1/1600})$: by itself this says nothing about means, since $X$ can be of order $n^3$ on an event of small probability, nor about the variance, which by this route would require the joint law of four rows with an error $o(n^{-2})$.

Under $\U$, however, the rows are exchangeable: permuting them does not change the law. Cut the set of rows into $K$ blocks $J_1,\dots,J_K$ of about $n/K$ rows, where $K$ is a large constant, and write
\[
 X=\sum_{1\le a\le b\le K}X[a,b],
\]
where $X[a,b]$ is the sum of the $X_{ik}$ over the pairs of one row of $J_a$ and one of $J_b$. The variable $X[a,b]$ depends on two blocks only. By exchangeability its law is that of $X[1,2]$ (or $X[1,1]$), which is a function of the first $2n/K$ rows, and for these rows $\U$ may be replaced by $\Qlaw$. More generally, a product of $k$ of these variables involves at most $2k$ blocks, so its law is determined by the first $2kn/K$ rows. If we know the joint law of the block variables in the first $\kappa n$ rows, where $\kappa>0$ is an arbitrarily small constant, then we know all the moments of order at most $\kappa K/2$ of the sum over \emph{all} pairs of blocks. As $K\to\infty$ this determines the characteristic function of the sum. The last rows need no separate treatment, because each of them can be moved to the front.

Under $\U$ the moments of $X$ may be dominated by rare events, so we truncate each variable $(X[a,b]-c[a,b])/n$, where $c[a,b]$ is a deterministic centre, at a large constant. This changes the sum with small probability, and the expectation of a product of bounded continuous functions is controlled by convergence in law. No information on the tails of $X$ under $\U$ is needed for the limit law.

\subsection{What remains to be done}
We need a central limit theorem for the block variables under $\Qlaw$, in the first $\kappa n$ rows, where the graph of the edges which are still allowed is nearly complete. When the row $M_{t+1}$ is added, the number of new intercalates has conditional mean about $t/2$ and conditional variance about $t/2$, and the sum of the centred increments is a martingale. The delicate point is the sum of the conditional means: each of them, of order $n$, must be deterministic up to $o(1)$. This requires
\begin{itemize}
\item the probability that two given edges lie in a uniform perfect matching of a nearly complete graph, with a relative error $o(1/n)$ (Section~\ref{sec:matchings});
\item the number of pairs of edges which are still allowed and would complete an intercalate with an earlier row, a quantity of order $n^3$, up to an error $o(n^2)$ (Section~\ref{sec:opposite}).
\end{itemize}
This number satisfies a linear recursion during the construction, which damps its fluctuations.

\subsection{The variance}
For the second moment, rare squares have to be controlled. We use the variational formula $\E_\U f\le(\Ent_n+\log\E_\Qlaw\e^{\lambda f})/\lambda$ for the square of a normalised block variable; with $\lambda=n^{-\epsilon}$ it requires a polynomial rate for $\Ent_n$, and tails under $\Qlaw$ which are Gaussian up to a small power of $n$. Values larger than $n^{1/2+\epsilon}$ are excluded by the elementary comparison $\U\le\e^{Cn\log^2n}\,\Qlaw$.

\subsection{Overview of the proof of the comparison theorem}\label{ss:overview}
Let $Z(G)$ be the number of perfect matchings of a graph $G$, which is the permanent of its adjacency matrix, and let $\Col(G)$ be the number of ways to write $G$ as an ordered union of disjoint perfect matchings. After $n-j$ rows of the construction the remaining graph $\Gamma_j$ is $j$-regular and there are $Z(\Gamma_j)$ choices for the next row. Let $z_j$ be the mean of $Z$ over all $j$-regular graphs, $P_j=z_1\cdots z_j$ and $f_j=\Col/P_j$. If $L_n$ is the number of Latin squares, then
\[
 \frac{L_n}{P_n}=\E_\Qlaw\Bigl[f_b(\Gamma_b)\prod_{j>b}\frac{Z(\Gamma_j)}{z_j}\Bigr],\qquad
 \Ent_n+\log\frac{L_n}{P_n}=\E_\U\log f_b(\Gamma_b)+\sum_{j>b}\E_\U\log\frac{Z(\Gamma_j)}{z_j}.
\]
We show that under $\Qlaw$ the product in the first one tends to $1$ in probability; this gives $L_n\ge(1-O(b^{-1/4}))P_n$. It rests on two estimates for uniformly random regular graphs: $f_k$ is concentrated when $k$ tends to infinity slowly (Section~\ref{sec:few}), and $\E|Z/z_j-1|=O(j^{-3/2}+n^{-2})$, which is summable (Sections~\ref{sec:moments} to~\ref{sec:conc}). In the second identity we bound the right side from above. Under $\U$ the last $b$ rows can be exchanged with the first or with the second block of $b$ rows, and these two blocks are nearly independent under $\Qlaw$; so
\[
 2\,\E_\U\log f_b(\Gamma_b)=\E_\U\log f_b(G^{(1)})f_b(G^{(2)})\le\Ent_n+\log\E_\Qlaw f_b(G^{(1)})f_b(G^{(2)})\le\Ent_n+O(b^{-2}),
\]
where $G^{(1)}$ and $G^{(2)}$ are the unions of the two blocks. The sum over $j$ is at most $O((\Ent_n+1)/b)$, because $\log Z$ is, up to a negligible error, a combination of a bounded number of counts of small subgraphs, and the union of $j$ rows of a Latin square contains on average not many more of them than a random $j$-regular graph. Altogether
\[
 \Ent_n+\log\frac{L_n}{P_n}\le\frac{\Ent_n}2+O\Bigl(\frac{\Ent_n+1}b\Bigr),
\]
and since the logarithm is at least $-O(b^{-1/4})$, $\Ent_n=O(b^{-1/4})=O(n^{-1/800})$.

\subsection{Conventions for the first part}\label{ss:conventions}
The constant $\kappa$ is absolute and is fixed once and for all. We require $0<\kappa\le\frac1{100}$ and $C_0\kappa\le\e^{-2}$, where $C_0$ is the larger of the two absolute constants in front of $\kappa$ in \eqref{eq:etarec} and \eqref{eq:thetarec}; these two constants do not depend on $\kappa\le\frac1{100}$. No other condition on $\kappa$ is used. We put $\tau=\lfloor\kappa n\rfloor$. For $t\le\tau$,
\[
 F_t=M_1\cup\dots\cup M_t,\qquad G_t=K_{n,n}\setminus F_t,\qquad j=n-t,\qquad q=\frac tn .
\]
So $F_t$ is $t$-regular, $G_t$ is $j$-regular, and $j=(1-q)n$, $(1-q)/j=1/n$. Let $\past_t$ be the $\sigma$-field generated by $M_1,\dots,M_t$. We speak of a \emph{history} for a possible value of $(M_1,\dots,M_t)$. Constants $C$ are absolute, or depend only on sizes which are fixed in the statement; they may change from line to line. They do not depend on $t\le\tau$. Statements are for $n$ large. In the first part the letters $a$ and $b$ may denote indices of blocks; the number $b=\lfloor n^{1/200}\rfloor$ is used only in the second part, except in \eqref{eq:DV}, where it is written in full.

In a graph $H$ let $N_H(v)$ be the set of neighbours of $v$. For distinct vertices \emph{on the same side} we write $\codeg_t(u,v)=|N_{F_t}(u)\cap N_{F_t}(v)|$. The symbol $\dett$ stands for a quantity which depends only on $n$, $t$ and the sets of rows under consideration, not on the history; it may change from one occurrence to the next.

\section{Perfect matchings of nearly complete bipartite graphs}\label{sec:matchings}

For a bipartite graph $\Gamma$ with a perfect matching let $M$ be uniform on its perfect matchings, and $\pi_\Gamma(e)=\PP(e\in M)$ for an edge $e$. For a set $V'$ of vertices, $\Gamma-V'$ is the graph induced on the other vertices; for an edge $e=uv$ we write $\Gamma-e$ for $\Gamma-\{u,v\}$. Given that $M$ contains $e$, the rest of $M$ is uniform on the perfect matchings of $\Gamma-e$, so the probability that $M$ contains several edges is a product of values of $\pi$ in smaller and smaller graphs.

\subsection{First order}

\begin{lemma}\label{lem:crude}
Let $\Gamma$ be a bipartite graph with two sides of size $m$, in which every vertex has at most $\nu$ non-neighbours on the other side, and suppose $m-1-2\nu>0$. Then $\Gamma$ has a perfect matching and $\pi_\Gamma(e)\le(m-1-2\nu)^{-1}$ for every edge $e$.
\end{lemma}
\begin{proof}
All degrees are at least $m-\nu>m/2$, so Hall's condition holds. Let $e=uv$. If $M\ni uv$, consider the edges $xy$ of $M\setminus\{uv\}$, with $x$ on the side of $u$, such that $uy$ and $xv$ are edges of $\Gamma$. There are at least $m-1-2\nu$ of them. For each, $M'=M-uv-xy+uy+xv$ is a perfect matching of $\Gamma$. The triple $(M',u,v)$ determines $y$ and $x$, the partners of $u$ and $v$, hence $M$. So $m-1-2\nu$ times the number of perfect matchings containing $uv$ is at most the number of all perfect matchings.
\end{proof}

The next identity is the basis of all precise estimates. Let $v\ne v'$ be two neighbours of $u$ in $\Gamma$; they are on the same side. Put
\[
 \Delta=N_\Gamma(v)\setminus N_\Gamma(v'),\qquad \Delta'=N_\Gamma(v')\setminus N_\Gamma(v).
\]
Then
\begin{equation}\label{eq:switch}
 \pi_\Gamma(uv)(1-\sigma')=\pi_\Gamma(uv')(1-\sigma),\qquad
 \sigma'=\sum_{x\in \Delta'}\pi_{\Gamma-uv}(xv'),\quad \sigma=\sum_{x\in\Delta}\pi_{\Gamma-uv'}(xv).
\end{equation}
Indeed, let $x$ be the partner of $v'$ in a perfect matching $M\ni uv$. Then $x\ne u$, and either $x\in \Delta'$ or $x$ is a common neighbour of $v$ and $v'$. In the second case $M-uv-xv'+uv'+xv$ is a perfect matching containing $uv'$, in which the partner of $v$ is a common neighbour of $v$ and $v'$; this is a bijection. So the probability that $uv\in M$ and the partner of $v'$ is not in $\Delta'$ equals the probability that $uv'\in M$ and the partner of $v$ is not in $\Delta$. This is \eqref{eq:switch}. We shall also use
\begin{equation}\label{eq:BB}
 |\Delta'|-|\Delta|=\deg_\Gamma(v')-\deg_\Gamma(v).
\end{equation}

\begin{lemma}\label{lem:first}
There is a constant $C$ with the following property. Let $\Gamma$ be a bipartite graph with two sides of size $m\in[n/2,n]$, in which every vertex has at most $\kappa n$ non-neighbours on the other side. Suppose that $|\deg_\Gamma(v)-D|\le r$ for all $v$, where $D$ is a real number and $0\le r\le n/200$. Then $|D\,\pi_\Gamma(e)-1|\le C(r+1)/n$ for every edge $e$.
\end{lemma}
\begin{proof}
Let $i_*=\lceil\log n\rceil$. For $0\le i\le i_*$ let $\mathcal C_i$ be the class of the bipartite graphs $\Gamma$ with two sides of the same size, between $n/2-i$ and $n$, with at most $\kappa n$ non-neighbours at each vertex, and with a number $D=D(\Gamma)$ such that $|\deg_\Gamma(v)-D|\le r+i$ for all $v$. By Lemma~\ref{lem:crude}, $\pi_\Gamma\le3/n$ on these classes. Removing the two ends of an edge lowers every degree by $0$ or $1$, so it leads from $\mathcal C_i$ to $\mathcal C_{i+1}$, with $D-1$ in place of $D$. Let $\eta_i$ be the supremum of $|D\,\pi_\Gamma(e)-1|$ over $\mathcal C_i$ and over the edges.

In \eqref{eq:switch}, $|\Delta|,|\Delta'|\le\kappa n$, hence $\sigma,\sigma'\le3\kappa$. So $\pi_\Gamma(uv)/\pi_\Gamma(uv')$ lies between $1-3\kappa$ and $(1-3\kappa)^{-1}$. Since $\sum_{v'\in N_\Gamma(u)}\pi_\Gamma(uv')=1$, it follows that $\pi_\Gamma(uv)$ is $\deg_\Gamma(u)^{-1}$ up to such a factor, and $\eta_i\le\frac12$ for all $i\le i_*$.

Now let $i<i_*$. By \eqref{eq:BB} and the definition of $\eta_{i+1}$,
\[
 \sigma'-\sigma=\frac{|\Delta'|-|\Delta|}{D-1}+O(\kappa\,\eta_{i+1})=O\Bigl(\frac{r+i+1}n\Bigr)+O(\kappa\,\eta_{i+1}).
\]
So $\pi_\Gamma(uv)/\pi_\Gamma(uv')=1+O(\frac{r+i+1}n)+O(\kappa\,\eta_{i+1})$, and averaging over $v'\in N_\Gamma(u)$ gives
\begin{equation}\label{eq:etarec}
 \eta_i\le C\,\frac{r+i+1}n+C\kappa\,\eta_{i+1},
\end{equation}
where $C$ does not depend on $\kappa\le\frac1{100}$. By the choice of $\kappa$ in Section~\ref{ss:conventions}, $C\kappa\le\e^{-2}$. Iterating $i_*$ times, $\eta_0\le C'\frac{r+1}n+\frac12\e^{-2i_*}\le C''\frac{r+1}n$.
\end{proof}

\subsection{Second order}
We now apply this to $\Gamma=G_t$ and to the graphs obtained from it by removing a few vertices. The history enters through the graph $F=F_t$. We say that $\Reg(t)$ holds if, for all vertices $u\ne v$ on the same side,
\begin{equation}\label{eq:reg}
 |\codeg_t(u,v)-q^2n|\le n^{0.6}.
\end{equation}
For a matching $S\subset G_t$ let $e_F(S)$ be the number of edges of $F$ which join two different edges of $S$. If $|S|=k$, there are $k(k-1)$ places for such edges.

\begin{lemma}\label{lem:second}
Let $k$ be fixed, $t\le\tau$, and let $S\subset G_t$ be a set of $k$ disjoint edges. Let $M$ be a uniform perfect matching of $G_t$.
\begin{enumerate}
\item[(a)] For every history,
$\displaystyle\ \PP(S\subset M)=j^{-k}\Bigl(1+\frac{\frac12k(k-1)-e_F(S)}j+O_k\Bigl(\frac{t+1}{n^2}\Bigr)\Bigr).$
\item[(b)] If $\Reg(t)$ holds, then
$\displaystyle\ \PP(S\subset M)=j^{-k}\Bigl(1+\frac{\frac12k(k-1)(1+q)-e_F(S)}j+O_k\bigl(n^{-1.4}\bigr)\Bigr).$
\end{enumerate}
\end{lemma}

\begin{proof}[Proof of (b)]
For a set $V'$ formed by $m$ vertices of each side let $\Gamma=G_t-V'$ and $f(x)=|N_F(x)\cap V'|$. Then
\begin{equation}\label{eq:degGamma}
 \deg_\Gamma(x)=j-m+f(x).
\end{equation}
Let $m_1=\lceil\log n\rceil+k$, and for $m\le m_1$ let $\theta_m$ be the supremum, over $V'$ and over the edges $uv$ of $\Gamma$, of
\[
 \Bigl|\,j\,\pi_\Gamma(uv)-1-\frac{m(1+q)-f(u)-f(v)}j\,\Bigr| .
\]
Lemma~\ref{lem:first} with $D=j$ and $r=m$ gives $\theta_m\le C(m+1)/n$. We show that for $m<m_1$
\begin{equation}\label{eq:thetarec}
 \theta_m\le C(m+1)^2n^{-1.4}+C\kappa\,\theta_{m+1}.
\end{equation}

Let $v,v'$ be distinct neighbours of $u$ in $\Gamma$, and let $\Delta,\Delta'$ be as in \eqref{eq:switch}. A vertex of $\Delta'$ is not adjacent to $v$ in $G_t$, so $\Delta'=N_F(v)\setminus(N_F(v')\cup V')$. By \eqref{eq:reg},
\[
 |\Delta'|=q(1-q)n+O(n^{0.6}+m),\qquad |\Delta|=q(1-q)n+O(n^{0.6}+m),
\]
and $|\Delta'|-|\Delta|=f(v')-f(v)$ by \eqref{eq:BB} and \eqref{eq:degGamma}. We estimate $\sigma'$ with the definition of $\theta_{m+1}$, applied to $V''=V'\cup\{u,v\}$. Let $f''(x)=|N_F(x)\cap V''|$. As $u$ is adjacent to $v'$ in $G_t$, we have $f''(v')=f(v')$, and $f''(x)=f(x)+1$ for $x\in \Delta'$, since $xv\in F$. Therefore
\[
 j\sigma'=|\Delta'|\Bigl(1+\frac{(m+1)(1+q)-f(v')-1}j\Bigr)-\frac1j\sum_{x\in\Delta'}f(x)+O(\kappa n\theta_{m+1}),
\]
and the same formula holds for $j\sigma$, with $\Delta$ and $f(v)$ instead of $\Delta'$ and $f(v')$. We subtract. The terms common to both brackets are multiplied by $|\Delta'|-|\Delta|=O(m)$, and
\[
 |\Delta'|f(v')-|\Delta|f(v)=q(1-q)n\bigl(f(v')-f(v)\bigr)+O(mn^{0.6}+m^2).
\]
If $V'_v$ is the set of the $m$ vertices of $V'$ on the side of $v$, then, since $N_F(v)\cap N_F(v')$ contributes to neither $\Delta'$ nor $\Delta$,
\[
 \sum_{x\in \Delta'}f(x)-\sum_{x\in \Delta}f(x)=\sum_{w\in V'_v}\bigl(\codeg_t(w,v)-\codeg_t(w,v')\bigr)+O(m^2)=O(mn^{0.6}+m^2).
\]
Since $q(1-q)n/j=q$, we obtain
\begin{equation}\label{eq:diff}
 j(\sigma'-\sigma)=(1-q)\bigl(f(v')-f(v)\bigr)+O\bigl((m+1)^2n^{-0.4}\bigr)+O(\kappa n\theta_{m+1}).
\end{equation}
Also $\sigma=q+O((m+1)n^{-0.4})$. So the factor $1-q$ in \eqref{eq:diff} cancels in
\[
 \frac{\pi_\Gamma(uv')}{\pi_\Gamma(uv)}=\frac{1-\sigma'}{1-\sigma}=1-\frac{\sigma'-\sigma}{1-\sigma}
 =1-\frac{f(v')-f(v)}j+O\bigl((m+1)^2n^{-1.4}\bigr)+O(\kappa\,\theta_{m+1}).
\]
Finally we sum over $v'\in N_\Gamma(u)$. If $V'_u$ is the part of $V'$ on the side of $u$, then by \eqref{eq:reg}
\[
 \sum_{v'\in N_\Gamma(u)}f(v')=\sum_{w\in V'_u}|N_F(w)\cap N_\Gamma(u)|=mq(1-q)n+O(mn^{0.6}+m^2),
\]
and with \eqref{eq:degGamma}
\[
 \frac1{\pi_\Gamma(uv)}=j-m+f(u)+f(v)-mq+O\bigl((m+1)^2n^{-0.4}\bigr)+O(\kappa n\theta_{m+1}).
\]
This is \eqref{eq:thetarec}, where again $C$ does not depend on $\kappa\le\frac1{100}$, so that $C\kappa\le\e^{-2}$. Iterating \eqref{eq:thetarec} from $m\le k$ up to $m_1$, where $\theta_{m_1}\le1$, gives $\theta_m=O_k(n^{-1.4})$ for $m\le k$.

Let $S=\{e_1,\dots,e_k\}$. The probability that $S\subset M$ is the product of the values $\pi_{\Gamma_i}(e_i)$, where $\Gamma_i$ is obtained from $G_t$ by removing the ends of $e_1,\dots,e_{i-1}$. For $\Gamma_i$ we have $m=i-1$, and $f(u)+f(v)$ is the number of edges of $F$ between $e_i=uv$ and the previous edges. Since $\sum_{i\le k}(i-1)=\frac12k(k-1)$, the product is the right side of (b).
\end{proof}
\begin{proof}[Proof of (a)]
We argue in the same way for $m\le k$ only, without \eqref{eq:reg}. By Lemma~\ref{lem:first}, $j\,\pi_{\Gamma-uv}(xv')=1+O_k(1/n)$, and now $|\Delta|,|\Delta'|\le t$. So $\sigma=O(t/n)$ and $\sigma'-\sigma=\frac{f(v')-f(v)}j+O_k(t/n^2)$, and therefore
\[
 \frac{\pi_\Gamma(uv')}{\pi_\Gamma(uv)}=1-\frac{\sigma'-\sigma}{1-\sigma}=1-\frac{f(v')-f(v)}j+O_k\Bigl(\frac t{n^2}\Bigr).
\]
We sum over the $j-m+f(u)$ neighbours $v'$ of $u$. Since $\sum_{v'}f(v')\le mt$, this gives $1/\pi_\Gamma(uv)=j-m+f(u)+f(v)+O_k((t+1)/n)$, that is $j\,\pi_\Gamma(uv)=1+\frac{m-f(u)-f(v)}j+O_k((t+1)/n^2)$. Multiply as before.
\end{proof}

\subsection{Centred moments}
For an edge $e$ of $G_t$ let $\cz_e=\ind_{\{e\in M\}}-1/j$, where $M=M_{t+1}$ is uniform on the perfect matchings of $G_t$.

\begin{lemma}\label{lem:centred}
Let $e_1,\dots,e_r$ be distinct edges of $G_t$ with $r\le8$, let $1\le k_1,\dots,k_r\le8$, and let $s$ be the number of indices $i$ such that $k_i=1$ and $e_i$ has no common vertex with the other $e_l$. Then for every history
\[
 \Bigl|\E\Bigl[\prod_{i=1}^r\cz_{e_i}^{k_i}\Bigm|\past_t\Bigr]\Bigr|\le Cn^{-r-\omega(s)},\qquad \omega(0)=0,\quad\omega(s)=1\ (s\ge1).
\]
If $\Reg(t)$ holds, one can take $\omega(s)=1.4$ for $s\ge3$.
\end{lemma}
\begin{proof}
From $\cz_e^2=(1-\frac2j)\cz_e+\frac1j(1-\frac1j)$ we get $\cz_e^k=a_k\cz_e+b_k$ with $|a_k|\le C$ and $|b_k|\le C/n$ for $2\le k\le8$. Expanding, we are led to products over sets $H$ of distinct edges which contain the $s$ isolated edges, each edge that disappears being paid by a factor $C/n$. So let all exponents be $1$ and let $H=\{e_1,\dots,e_r\}$. Then
\[
 \E\Bigl[\prod_{e\in H}\cz_e\Bigm|\past_t\Bigr]=\sum_{S\subset H}\Bigl(-\frac1j\Bigr)^{|H\setminus S|}\PP(S\subset M\mid\past_t),
\]
and only matchings $S$ contribute. By Lemma~\ref{lem:second}, $\PP(S\subset M)=j^{-|S|}(1+c(S)/j+\eps_S)$, where $c(S)$ is a sum of terms attached to the pairs of edges of $S$, and $\eps_S$ is $O(1/n)$ in general and $O(n^{-1.4})$ under $\Reg(t)$. Let $I$ be the set of the $s$ isolated edges and write $S=S_1\sqcup S_2$ with $S_1\subset I$ and $S_2\subset H\setminus I$. For fixed $S_2$ every $S_1$ is allowed. The alternating sum over $S_1$ of the constant term vanishes if $s\ge1$. The alternating sum of $c(S)$, a polynomial of degree at most $2$ in the indicators of the elements of $S_1$, vanishes if $s\ge3$.
\end{proof}

\begin{lemma}\label{lem:linear}
For every history, all real weights $(w_e)$ on the edges of $G_t$ and every constant $\bar w$,
\[
 \Var\Bigl(\sum_{e\in M_{t+1}}w_e\Bigm|\past_t\Bigr)\le\frac Cn\sum_{e\in G_t}(w_e-\bar w)^2 .
\]
\end{lemma}
\begin{proof}
A perfect matching has $n$ edges, so subtracting $\bar w$ from all weights changes the sum by a constant, and we may assume $\bar w=0$. The variance is at most $\sum_{e,e'}|w_ew_{e'}|\,|\E[\cz_e\cz_{e'}|\past_t]|$. By Lemma~\ref{lem:centred} the expectation is $O(n^{-1})$ if $e=e'$, $O(n^{-2})$ if $e$ and $e'$ share one vertex, and $O(n^{-3})$ if they are disjoint. For a given $e$ there are $1$, at most $2n$ and at most $n^2$ edges $e'$ of these kinds. Conclude with $2|w_ew_{e'}|\le w_e^2+w_{e'}^2$.
\end{proof}

\section{The first rows of the construction}\label{sec:process}

In this section and the next three, probabilities and expectations refer to the law $\Qlaw$ of the row by row construction, for the rows up to $\tau=\lfloor\kappa n\rfloor$.

\subsection{Regularity}

\begin{lemma}\label{lem:reg}
For $n$ large, $\Reg(t)$ holds for all $t\le\tau$ with probability at least $1-\exp(-n^{0.05})$.
\end{lemma}
\begin{proof}
Let $u\ne v$ be on the same side, $M=M_{t+1}$ and $F=F_t$. The partners $M(u)$ and $M(v)$ are different, so
\[
 \codeg_{t+1}(u,v)-\codeg_t(u,v)=\ind[M(u)\in N_F(v)]+\ind[M(v)\in N_F(u)].
\]
There are $t-\codeg_t(u,v)$ vertices $x\in N_F(v)$ with $ux\in G_t$, and each edge of $G_t$ has probability $j^{-1}(1+O(1/n))$ by Lemma~\ref{lem:first}. Let $g_t=t^2/n$ and $z_t=\codeg_t(u,v)-g_t$. Since $2(t-g_t)/j=2t/n=g_{t+1}-g_t-1/n$,
\[
 \E[z_{t+1}|\past_t]=\Bigl(1-\frac2j\Bigr)z_t+O\Bigl(\frac1n\Bigr),
\]
and $|z_{t+1}-z_t|\le4$. After multiplication by $\prod_{s<t}(1-2/(n-s))^{-1}$, which lies in $[1,C]$, this is a martingale with bounded increments up to a total error $O(1)$. By Azuma's inequality $|z_t|\le n^{0.6}$ except with probability $2\exp(-cn^{0.2})$. Take a union bound over the pairs $u,v$ and over $t$.
\end{proof}

\subsection{Coloured configurations}\label{ss:conf}
We also call the number $i$ of a row $M_i$ its \emph{colour}, and we say that the edges of $M_i$ have the colour $i$. A \emph{coloured configuration} is a finite set $H$ of distinct edges of $K_{n,n}$, each with a colour in $\{1,\dots,\tau\}$, such that two edges of the same colour are always disjoint. We say that $H$ \emph{occurs} if every edge of $H$ belongs to the row given by its colour.

\begin{lemma}\label{lem:conf}
If $H$ is a coloured configuration with a bounded number $r$ of edges, then
\[
 \Qlaw(H\text{ occurs})=n^{-r}\Bigl(1+O_r\Bigl(\frac1n\Bigr)\Bigr).
\]
\end{lemma}
\begin{proof}
Let $H_s$ be the set of edges of $H$ with a colour larger than $s$, and suppose that $H_s\subset G_s$. We compute the probability, given $\past_s$, that $M_{s+1}$ contains the $h$ edges of $H$ of colour $s+1$ and none of $H_{s+1}$. Let $j=n-s$. If $h=0$ it is $1-|H_s|/j+O(1/n^2)$, by Lemma~\ref{lem:first} for one edge and Lemma~\ref{lem:crude} for two. If $h\ge1$ it is $j^{-h}(1+O(1/n))$: use Lemma~\ref{lem:first} successively in graphs with at most $h$ vertices removed on each side, and Lemma~\ref{lem:crude} for the event that $M_{s+1}$ contains in addition an edge of $H_{s+1}$. Multiply over $s$; there are at most $r$ steps of the second kind. The first formula is $\prod_{e\in H_s}(1-\frac1j)$ up to a factor $1+O(1/n^2)$. So an edge of colour $s$ contributes
\[
 \prod_{i=0}^{s-2}\Bigl(1-\frac1{n-i}\Bigr)\cdot\frac1{n-s+1}=\frac1n ,
\]
and the errors multiply to $1+O(1/n)$.
\end{proof}

\subsection{Linear recursions}
Several quantities will be followed with the next lemma.

\begin{lemma}\label{lem:rec}
Let $Z_t$, $0\le t\le\tau$, be $\past_t$-measurable with $|Z_t|\le n^{C}$ and $Z_0$ deterministic. Suppose that when $\Reg(t)$ holds
\[
 \E[Z_{t+1}|\past_t]=(1-\lambda_t)Z_t+\delta_t+\eps_t ,
\]
where $\lambda_t\in[0,C/n]$ and $\delta_t$ are deterministic, $\E[|\eps_t|\ind_{\Reg(t)}]\le\bar\eps$ and $\E[\Var(Z_{t+1}|\past_t)\ind_{\Reg(t)}]\le\bar v$. Let $z_0=Z_0$ and $z_{t+1}=(1-\lambda_t)z_t+\delta_t$. Then, for $t\le\tau$,
\[
 \E|Z_t-z_t|\le C\bigl(n\bar\eps+\sqrt{n\bar v}+n^{-10}\bigr).
\]
\end{lemma}
\begin{proof}
Let $D_{s+1}=Z_{s+1}-\E[Z_{s+1}|\past_s]$, let $\gamma_t=\prod_{s<t}(1-\lambda_s)^{-1}\in[1,C]$, and let $\chi_s$ be the indicator that $\Reg(s')$ holds for all $s'\le s$. On the event $\chi_{\tau}=1$,
\[
 \gamma_t(Z_t-z_t)=\sum_{s<t}\gamma_{s+1}\chi_s(\eps_s+D_{s+1}).
\]
Since $\chi_s$ is $\past_s$-measurable, the variables $\chi_sD_{s+1}$ are martingale differences, and the right side has mean absolute value at most $C(n\bar\eps+\sqrt{n\bar v})$. The complementary event has probability at most $\exp(-n^{0.05})$ by Lemma~\ref{lem:reg}, and there $|Z_t-z_t|\le n^{C}$. (The $z_t$ are polynomially bounded, because $\Reg(t)$ occurs with positive probability and so $\delta_t$ is polynomially bounded.)
\end{proof}

\section{Opposite edges}\label{sec:opposite}

\subsection{Intercalates as pairs of edges}
Regard $M_i$ as an involution of the vertices which exchanges the two sides. For an edge $e=xy\notin M_i$, with $x\in V_1$ and $y\in V_2$, let $\opp_i(e)$ be the edge which joins $M_i(y)\in V_1$ to $M_i(x)\in V_2$. This is an involution without fixed points on the edges of $K_{n,n}\setminus M_i$, and $e$ and $\opp_i(e)$ are disjoint. The two edges of $K_{n,n}$ which join $e$ to $\opp_i(e)$ both belong to $M_i$. In particular
\begin{equation}\label{eq:unique}
 \text{a pair of disjoint edges is of the form }\{e,\opp_i(e)\}\text{ for at most one }i.
\end{equation}
If $M$ is a perfect matching disjoint from $M_i$, the four-cycles of $M\cup M_i$ correspond to the pairs $\{e,\opp_i(e)\}\subset M$. For $i\le t$ put
\[
 R_i(t)=\#\bigl\{\{e,\opp_i(e)\}\subset G_t\bigr\},\qquad \mathsf P_i(t)=\#\bigl\{\{e,\opp_i(e)\}\subset F_t\setminus M_i\bigr\}.
\]
There are $\frac12n(n-1)$ pairs $\{e,\opp_i(e)\}$ in all, and $F_t\setminus M_i$ has $(t-1)n$ edges, so by inclusion and exclusion
\begin{equation}\label{eq:RV}
 R_i(t)=\frac{n(n-1)}2-(t-1)n+\mathsf P_i(t)=\frac{n(n-2t+1)}2+\mathsf P_i(t).
\end{equation}

For a set $A\subset\{1,\dots,\tau\}$ of rows let $A_t=A\cap\{1,\dots,t\}$, $a_t=|A_t|$, and $R_A(t)=\sum_{i\in A_t}R_i(t)$, $\mathsf P_A(t)=\sum_{i\in A_t}\mathsf P_i(t)$. The number of intercalates which the row $t+1$ forms with the rows of $A_t$, and its conditional mean, are
\[
 Y_A(t+1)=\sum_{i\in A_t}X_{i,t+1},\qquad B_A(t)=\E[Y_A(t+1)|\past_t].
\]
For $p=\{e,\opp_i(e)\}\subset G_t$ we have $e_F(p)=2$, exactly. By Lemma~\ref{lem:second}(a), $\PP(p\subset M_{t+1}|\past_t)=j^{-2}(1-\frac1j+O(\frac{t+1}{n^2}))$, and $\frac1j-\frac1n=O(\frac t{n^2})$. So for every history
\begin{equation}\label{eq:Bcrude}
 B_A(t)=\frac{R_A(t)}{j^2}\Bigl(1-\frac1n\Bigr)+O\Bigl(\frac{a_t(t+1)}{n^2}\Bigr).
\end{equation}
We expand in the centred indicators of Lemma~\ref{lem:centred}:
\begin{equation}\label{eq:LQ}
 Y_A(t+1)=\frac{R_A(t)}{j^2}+L_A+Q_A,\qquad
 L_A=\frac1j\sum_{e\in G_t}\bigl(a_t-c_A(e)\bigr)\cz_e,\qquad
 Q_A=\sum_{i\in A_t}\ \sum_{p=\{e,\opp_i(e)\}\subset G_t}\cz_e\cz_{\opp_i(e)},
\end{equation}
where, for $e\in G_t$,
\[
 c_A(e)=\#\{i\in A_t:\opp_i(e)\in F_t\}.
\]

\begin{lemma}\label{lem:varall}
For every history, $\Var(Y_A(t+1)|\past_t)\le Cn$.
\end{lemma}
\begin{proof}
By Lemma~\ref{lem:linear}, $\Var(L_A|\past_t)\le Cn^{-2}\cdot n^{-1}\cdot n^2a_t^2\le Cn$. We bound $\E[Q_A^2|\past_t]$, a sum over two elements $(i,p)$ and $(i',p')$, by Lemma~\ref{lem:centred} with $\omega(s)=1$ for $s\ge1$. There are at most $n^3$ elements $(i,p)$.
\begin{itemize}
\item $p=p'$. Then $i=i'$ by \eqref{eq:unique}. The contribution is $O(n^3\cdot n^{-2})$.
\item $p$ and $p'$ have exactly one common edge $e=xy$. Then $i\ne i'$, so $M_i(x)\ne M_{i'}(x)$ and $M_i(y)\ne M_{i'}(y)$: the edges $\opp_i(e)$ and $\opp_{i'}(e)$ are disjoint. There are $O(n^4)$ choices, three distinct edges, and two of them are isolated and occur once: $O(n^4\cdot n^{-4})$.
\item $p$ and $p'$ have no common vertex: $O(n^6\cdot n^{-5})$.
\item $p$ and $p'$ have no common edge and exactly one common vertex. Given $(i,p)$ there are $O(n)$ choices for $i'$ and $O(n)$ for the edge of $p'$ at the common vertex; the other edge of $p'$ is then determined. Two of the four edges are isolated: $O(n^5\cdot n^{-5})$.
\item $p$ and $p'$ have no common edge and at least two common vertices $v_1,v_2$. In the four-cycle formed by $p'$ and two edges of $M_{i'}$, the vertices $v_1$ and $v_2$ are joined by an edge of $p'$, or by an edge of $M_{i'}$, or are opposite. In the second case $i'$ is determined and one vertex is free. In the first and third cases $i'$ is free, and then $p'$ is determined. So there are $O(n)$ choices for $(i',p')$: $O(n^4\cdot n^{-4})$.\qedhere
\end{itemize}
\end{proof}

\subsection{Pairs of new edges closed by old ones}
We need a second statistic of the new row $M=M_{t+1}$. Let $\mathsf P^*=\mathsf P^*(t+1)$ be the number of four-cycles with two opposite edges in $M$ and the two others in $F=F_t$ (of any colours). This is also $\mathsf P_{t+1}(t+1)$. Such a cycle is given by vertices $x,x'\in V_1$ and $y,y'\in V_2$ with $xy,x'y'\in F$ and $xy',x'y\in M$, and by two such quadruples. Let
\[
 \Omega=\#\{(x,x',y,y'):\ xy,x'y'\in F,\ xy',x'y\in G_t\}.
\]
Inclusion and exclusion on the conditions $xy'\in G_t$ and $x'y\in G_t$ gives
\begin{equation}\label{eq:W}
 \Omega=n^2t^2-2nt^3+\sum_{x,x'\in V_1}\codeg_t(x,x')^2,\qquad \codeg_t(x,x):=t .
\end{equation}

\begin{lemma}\label{lem:Vstar}
Suppose that $\Reg(t)$ holds. Then
\[
 \E[\mathsf P^*|\past_t]=\frac{\Omega}{2j^2}\Bigl(1-\frac1n\Bigr)+O(n^{0.6})\qquad\text{and}\qquad\Var(\mathsf P^*|\past_t)\le Cn^{2.6}.
\]
\end{lemma}
\begin{proof}
\emph{Mean.} For $S=\{xy',x'y\}$ we have $e_F(S)=2$. Apply Lemma~\ref{lem:second}(b) with $k=2$ to the $\Omega/2=O(n^4)$ cycles, and note that $((1+q)-2)/j=-1/n$.

\emph{Variance.} Expanding as in \eqref{eq:LQ}, $\mathsf P^*=h_t+\frac1j\sum_ew_e\cz_e+\sum\cz_e\cz_{e'}$, where $h_t$ is a function of the history, the last sum is over the $\Omega/2$ cycles, $e,e'$ being their two edges in $G_t$, and $w_e$ is the number of the cycles which contain $e$. For $e=xy'$,
\[
 w_e=\#\{(y,x'):y\in N_F(x),\ x'\in N_F(y'),\ x'y\in G_t\}=t^2-\sum_{y\in N_F(x)}\codeg_t(y,y')=t^2-tq^2n+O(n^{1.6}).
\]
By Lemma~\ref{lem:linear} the linear part has variance $O(n^{-2}\cdot n^{-1}\cdot n^2\cdot n^{3.2})=O(n^{2.2})$. The second moment of the quadratic part is a sum over two cycles, with edges $e,e'$ and $f,f'$ in $G_t$. We use Lemma~\ref{lem:centred}. If the two pairs of edges coincide: $O(n^4\cdot n^{-2})$. If they have exactly one common edge: $O(n^6\cdot n^{-4})$ when the two other edges are disjoint, and $O(n^5\cdot n^{-3})$ when they meet. If they have no common edge: $O(n^8\cdot n^{-5.4})$ when the four edges are disjoint, $O(n^7\cdot n^{-5})$ when there is exactly one common vertex, and $O(n^6\cdot n^{-4})$ otherwise. The largest of these bounds is $n^{2.6}$.
\end{proof}

\subsection{All four-cycles of \texorpdfstring{$F_t$}{F\_t}}

\begin{lemma}\label{lem:squares}
Let $S_t$ be the number of four-cycles in $F_t$, whatever their colours. There are deterministic numbers $s_t$ such that $\E|S_t-s_t|\le Cn^{2.6}$ for $t\le\tau$.
\end{lemma}
\begin{proof}
Let $p_3(x,y)$ be the number of paths with three edges of $F=F_t$ from $x\in V_1$ to $y\in V_2$. A new four-cycle contains one or two edges of $M=M_{t+1}$, so
\[
 S_{t+1}=S_t+\sum_{xy\in M}p_3(x,y)+\mathsf P^* .
\]
There are $nt^3$ walks of three edges of $F$ from $V_1$ to $V_2$. If $xy\in F$, the walks from $x$ to $y$ are $2t-1$ degenerate ones and those which form a four-cycle with $xy$. If $xy\in G_t$ they are the paths counted by $p_3(x,y)$. Hence, exactly,
\[
 \sum_{xy\in G_t}p_3(x,y)=nt^3-nt(2t-1)-4S_t=nt(t-1)^2-4S_t .
\]
Suppose that $\Reg(t)$ holds. As $p_3\le t^2$ and every edge of $G_t$ has probability $j^{-1}+O(n^{-2.4})$, the conditional mean of $\sum_{xy\in M}p_3(x,y)$ is $\dett-\frac4jS_t+O(n^{1.6})$. In \eqref{eq:W} the last sum is $\dett+O(n^{3.6})$, so $\E[\mathsf P^*|\past_t]=\dett+O(n^{1.6})$ by Lemma~\ref{lem:Vstar}.

For the variance, if $xy\in G_t$ then $p_3(x,y)=\sum_{a\in N_F(y)}\codeg_t(a,x)=tq^2n+O(n^{1.6})$. By Lemma~\ref{lem:linear} the first sum has conditional variance $O(n^{-1}\cdot n^2\cdot n^{3.2})=O(n^{4.2})$, and $\Var(\mathsf P^*|\past_t)=O(n^{2.6})$. Lemma~\ref{lem:rec} applies with $\lambda_t=4/j$, $\bar\eps=Cn^{1.6}$ and $\bar v=Cn^{4.2}$.
\end{proof}

\subsection{Pairs of opposite edges in \texorpdfstring{$F_t$}{F\_t}}

\begin{lemma}\label{lem:cA}
$\displaystyle \E\sum_{e\in G_t}\bigl(c_A(e)-a_tq\bigr)^2\le Cn^3$ for all $t\le\tau$ and $A\subset\{1,\dots,\tau\}$.
\end{lemma}
\begin{proof}
Fix $x\in V_1$ and $y\in V_2$, and let $\tilde c$ be the number of quadruples $(i,k,x',y')$ with $i\in A_t$, $k\le t$, $x'\ne x$, $y'\ne y$, $x'y,xy'\in M_i$ and $x'y'\in M_k$. If $xy\in G_t$ then $\tilde c=c_A(xy)$. By Lemma~\ref{lem:conf} its mean is $a_t(t-1)(n-1)^2\cdot n^{-3}(1+O(\frac1n))=a_tq+O(1)$. For the second moment consider two quadruples which occur. If they have the same $i$ they coincide, since $x'=M_i(y)$ and $y'=M_i(x)$; this gives $O(n)$. If $i\ne i'$, the two vertices $x'$ are different, and so are the two vertices $y'$. Then the six coloured edges are distinct, and those of the same colour are disjoint. By Lemma~\ref{lem:conf} these pairs contribute $(a_tq)^2(1+O(\frac1n))+O(n)$. So $\E(\tilde c-a_tq)^2=O(n)$. Sum over $x,y$.
\end{proof}

\begin{proposition}\label{prop:VA}
For $A\subset\{1,\dots,\tau\}$ there are deterministic numbers $\mathsf p_A(t)$ such that, for $t\le\tau$,
\[
 \E|\mathsf P_A(t)-\mathsf p_A(t)|\le Cn^{1.8}.
\]
Moreover $\E \mathsf P_A(t)=\frac12a_tt^2+O(a_t(t+1))$.
\end{proposition}
\begin{proof}
\emph{Second assertion.} $\mathsf P_i(t)$ is half the number of $(x,x',y,y')$ with $x\ne x'$, $y\ne y'$, $x'y,xy'\in M_i$ and $xy,x'y'\in F_t\setminus M_i$. There are $n^2(n-1)^2$ such quadruples of vertices and $(t-1)^2$ pairs of colours for $xy$ and $x'y'$, and each configuration has probability $n^{-4}(1+O(\frac1n))$.

\emph{Recursion.} When the row $M=M_{t+1}$ is added, a pair $\{e,\opp_i(e)\}$ with $i\in A_t$ may be completed by one edge of $M$ or consist of two edges of $M$, and if $t+1\in A$ there is a new term $\mathsf P_{t+1}(t+1)=\mathsf P^*$. So
\[
 \mathsf P_A(t+1)=\mathsf P_A(t)+\sum_{e\in M}c_A(e)+Y_A(t+1)+\ind_{t+1\in A}\mathsf P^* .
\]
Suppose that $\Reg(t)$ holds. We compute the conditional means.

(i) Each $i\in A_t$ gives $|F_t\setminus M_i|-2\mathsf P_i(t)$ edges $e\in G_t$ with $\opp_i(e)\in F_t$. Hence $\sum_{e\in G_t}c_A(e)=a_t(t-1)n-2\mathsf P_A(t)$, and by Lemma~\ref{lem:second}(b) with $k=1$ the first sum has conditional mean $\frac1j(a_t(t-1)n-2\mathsf P_A(t))+O(n^{0.6})$.

(ii) By \eqref{eq:Bcrude} and \eqref{eq:RV}, $\E[Y_A(t+1)|\past_t]=j^{-2}(\frac12a_tn(n-2t+1)+\mathsf P_A(t))+O(1)$.

(iii) The last sum in \eqref{eq:W} is the number of closed walks of length four in $F_t$ starting in $V_1$, which is $4S_t+2nt^2-nt$: those around a four-cycle and the degenerate ones. By Lemma~\ref{lem:squares}, $\E|\Omega-\dett|\ind_{\Reg(t)}\le Cn^{2.6}$. So $\E[\mathsf P^*|\past_t]=\dett+\eps$ with $\E|\eps|\ind_{\Reg(t)}\le Cn^{0.6}$ by Lemma~\ref{lem:Vstar}.

Altogether the hypothesis of Lemma~\ref{lem:rec} holds with $\lambda_t=\frac2j-\frac1{j^2}$ and $\bar\eps=Cn^{0.6}$. As for the variances, the first sum has conditional variance at most $\frac Cn\sum_{e\in G_t}(c_A(e)-a_tq)^2$ by Lemma~\ref{lem:linear}, which is $O(n^2)$ in mean by Lemma~\ref{lem:cA}; $\Var(Y_A(t+1)|\past_t)=O(n)$ by Lemma~\ref{lem:varall}; and $\Var(\mathsf P^*|\past_t)=O(n^{2.6})$ by Lemma~\ref{lem:Vstar}. So $\bar v=Cn^{2.6}$, and $n\bar\eps+\sqrt{n\bar v}\le Cn^{1.8}$.
\end{proof}

The value of $\mathsf P_A(t)$ is of order $n^3$, and the central limit theorem needs it with an error $o(n^2)$.

\section{The new intercalates at each step}\label{sec:increments}

\begin{proposition}[conditional mean]\label{prop:mean}
For $A\subset\{1,\dots,\tau\}$ there are deterministic numbers $b_A(t)$ such that, for $t\le\tau$,
\[
 \E|B_A(t)-b_A(t)|\le Cn^{-0.2},\qquad
 b_A(t)=\frac{a_t}2+O\Bigl(\frac{a_t(t+1)}{n^2}\Bigr)+O(n^{-0.2}).
\]
\end{proposition}
\begin{proof}
Suppose first that $\Reg(t)$ holds. For $p=\{e,\opp_i(e)\}\subset G_t$ we have $e_F(p)=2$, and Lemma~\ref{lem:second}(b) gives $\PP(p\subset M_{t+1}|\past_t)=j^{-2}(1-\frac1n+O(n^{-1.4}))$. There are at most $a_tn^2$ such pairs, so
\[
 B_A(t)=\frac{R_A(t)}{j^2}\Bigl(1-\frac1n\Bigr)+O(n^{-0.4}).
\]
By \eqref{eq:RV} and Proposition~\ref{prop:VA}, $R_A(t)$ is within $O(n^{1.8})$ of a deterministic number in mean. This gives the first bound; when $\Reg(t)$ fails we use $B_A(t)\le n^2$ and Lemma~\ref{lem:reg}.

For the value, \eqref{eq:Bcrude} holds for every history. By \eqref{eq:RV} and Proposition~\ref{prop:VA},
\[
 \E R_A(t)=\frac{a_t}2\bigl(n^2-2tn+n+t^2\bigr)+O(a_t(t+1))=\frac{a_t}2(j^2+n)+O(a_t(t+1)),
\]
and $j^{-2}(j^2+n)(1-\frac1n)=1+O(\frac{t+1}{n^2})$, because $n/j^2=\frac1n+O(\frac t{n^2})$. Finally $|b_A(t)-\E B_A(t)|\le Cn^{-0.2}$.
\end{proof}

\begin{proposition}[conditional covariance]\label{prop:cov}
Let $A,A'\subset\{1,\dots,\tau\}$ be equal or disjoint. For $t\le\tau$,
\[
 \E\Bigl|\Cov\bigl(Y_A(t+1),Y_{A'}(t+1)\bigm|\past_t\bigr)-\ind_{A=A'}\frac{a_t}2\Bigr|\le Cn^{0.6}.
\]
\end{proposition}
\begin{proof}
We use \eqref{eq:LQ}. By Lemmas~\ref{lem:linear} and~\ref{lem:cA}, $\E\Var(L_A|\past_t)\le Cn^{-2}n^{-1}n^3=C$. Also $|\E[Q_A|\past_t]|\le n^3\cdot Cn^{-3}$. By Lemma~\ref{lem:varall} and the Cauchy--Schwarz inequality, the covariances between linear and quadratic parts are $O(\sqrt n)$ in mean. There remains $\E[Q_AQ_{A'}|\past_t]$, a sum over $(i,p)$ and $(i',p')$ with $i\in A_t$ and $i'\in A'_t$. Suppose that $\Reg(t)$ holds, since the complementary event has a negligible contribution.

If $p=p'$ then $i=i'$ by \eqref{eq:unique}, which requires $A=A'$. Here $\E[\cz_e^2\cz_{e'}^2|\past_t]=j^{-2}(1+O(\frac1n))$, and the sum is $j^{-2}R_A(t)(1+O(\frac1n))$. By Proposition~\ref{prop:VA} and \eqref{eq:RV}, $R_A(t)$ is $\frac12a_tj^2$ up to an error which is $O(n^2)$ in mean. So this part is $\frac{a_t}2+O(1)$ in mean. If $p$ and $p'$ have no common vertex, then $\omega(4)=1.4$, and the contribution is $O(n^6\cdot n^{-5.4})=O(n^{0.6})$. The other cases are those of the proof of Lemma~\ref{lem:varall}, and contribute $O(1)$.
\end{proof}

\begin{proposition}[fourth moment]\label{prop:fourth}
If $\Reg(t)$ holds, $\E\bigl[(Y_A(t+1)-B_A(t))^4\bigm|\past_t\bigr]\le Cn^{2.6}$.
\end{proposition}
\begin{proof}
It suffices to bound the fourth moments of $L_A$ and $Q_A$, whose conditional means are $O(1)$.

$\E[Q_A^4|\past_t]$ is a sum over four elements $(i_1,p_1),\dots,(i_4,p_4)$. Join two of the indices $1,\dots,4$ if the corresponding pairs $p$ have a common vertex, and let $c$ be the number of components. We construct each component one element at a time. The first element has $O(n^3)$ choices and brings two edges. Each later element contains a vertex already present. If it brings two new edges it has $O(n^2)$ choices; if it brings one new edge, the other one is present and only $i$ is free, which gives $O(n)$ choices; if it brings none it has $O(1)$ choices. So the number of choices times $n^{-r}$, where $r$ is the number of distinct edges, is $O(n)$ for each component and $O(n^c)$ in all. If $c\ge3$, at least two components consist of one element, so at least four edges are isolated and occur once, and Lemma~\ref{lem:centred} gives the additional factor $n^{-1.4}$. The total is $O(n^{4-1.4}+n^2)$.

For $L_A$ the weights $(a_t-c_A(e))/j$ lie in $[0,1]$, so $\E[L_A^4|\past_t]\le \sum|\E[\cz_{e_1}\cz_{e_2}\cz_{e_3}\cz_{e_4}|\past_t]|$ over all quadruples of edges. With the same components, now for single edges, the number of choices times $n^{-r}$ is again $O(n^c)$. For $c=4$ we have $s=4$ and gain $n^{-1.4}$; for $c=3$, $s\ge2$ and we gain $n^{-1}$. The total is $O(n^{2.6}+n^2)$.
\end{proof}

\section{A central limit theorem for the first rows}\label{sec:blocks}

\subsection{Martingales}
We use the following standard form of the central limit theorem, with a short proof.

\begin{lemma}\label{lem:clt}
For each $n$ let $\xi_1,\dots,\xi_m$ be martingale differences with respect to $(\past_s)$, with finite fourth moments, let $v_s=\E[\xi_s^2|\past_{s-1}]$ and $\Sigma_s=v_1+\dots+v_s$. If $\Sigma_m\to\sigma^2$ in probability, where $\sigma\ge0$ is a constant, and $\sum_s\E\xi_s^4\to0$, then $\xi_1+\dots+\xi_m$ converges in law to $\mathcal N(0,\sigma^2)$.
\end{lemma}
\begin{proof}
Replacing $\xi_s$ by $\xi_s\ind[\Sigma_s\le2\sigma^2+1]$ preserves the hypotheses, since $\Sigma_s$ is $\past_{s-1}$-measurable, and changes nothing with probability $1-o(1)$. So we may assume $\Sigma_m\le2\sigma^2+1$. Let $u\in\mathbb R$, $T_s=\xi_1+\dots+\xi_s$ and $\Phi_s=\exp(\ii uT_s+\frac12u^2\Sigma_s)$, a bounded variable. Then
\begin{align*}
 \E[\Phi_s-\Phi_{s-1}|\past_{s-1}]&=\Phi_{s-1}\bigl(\e^{u^2v_s/2}\,\E[\e^{\ii u\xi_s}|\past_{s-1}]-1\bigr),\\
 \E[\e^{\ii u\xi_s}|\past_{s-1}]&=1-\tfrac12u^2v_s+O_u\bigl(\E[|\xi_s|^3|\past_{s-1}]\bigr).
\end{align*}
Let $w_s=\E[\xi_s^4|\past_{s-1}]$. By the Cauchy--Schwarz inequality $v_s^2\le w_s$ and $\E[|\xi_s|^3|\past_{s-1}]\le(v_sw_s)^{1/2}$. Hence
\[
 |\E\Phi_m-1|\le C_u\,\E\sum_s\bigl(w_s+(v_sw_s)^{1/2}\bigr)\le C_u\Bigl(\E\sum_sw_s+\Bigl(\E\sum_sv_s\Bigr)^{1/2}\Bigl(\E\sum_sw_s\Bigr)^{1/2}\Bigr)\to0.
\]
As $\exp(\frac12u^2\Sigma_m)\to\exp(\frac12u^2\sigma^2)$ in $L^1$, it follows that $\E\e^{\ii uT_m}\to\e^{-u^2\sigma^2/2}$.
\end{proof}

\subsection{Blocks}
Let $l$ be fixed and let $I_1,\dots,I_l$ be consecutive intervals of rows with union $\{1,\dots,\tau'\}$, $\tau'\le\tau$, and with sizes $\ell_1,\dots,\ell_l$ such that $\ell_a/n\to x_a>0$. For $a\le b$ let
\[
 X[a,b]=\sum X_{ik}\quad\text{over the unordered pairs }\{i,k\},\ i\ne k,\ i\in I_a,\ k\in I_b .
\]

\begin{proposition}\label{prop:blocks}
Let $c[a,b]=\sum_{t+1\in I_b}b_{I_a}(t)$ for $a\le b\le l$. Under $\Qlaw$, the variables $(X[a,b]-c[a,b])/n$ converge jointly in law to independent centred Gaussian variables $Z_{ab}$ with
\[
 \Var Z_{ab}=\frac{x_ax_b}2\quad(a<b),\qquad\Var Z_{aa}=\frac{x_a^2}4 .
\]
Moreover
\begin{equation}\label{eq:centres}
\begin{aligned}
 c[a,b]&=\frac{\ell_a\ell_b}2+O\Bigl(\frac{\ell_a\ell_b\tau'}{n^2}\Bigr)+o(n)\qquad(a<b),\\
 c[a,a]&=\frac{\ell_a(\ell_a-1)}4+O\Bigl(\frac{\ell_a^2\tau'}{n^2}\Bigr)+o(n).
\end{aligned}
\end{equation}
\end{proposition}
\begin{proof}
We have $X[a,b]=\sum_{t+1\in I_b}Y_{I_a}(t+1)$. For real numbers $\lambda_{ab}$, $a\le b$, and for $t+1\in I_b$ put
\[
 \xi_{t+1}=\frac1n\sum_{a\le b}\lambda_{ab}\bigl(Y_{I_a}(t+1)-B_{I_a}(t)\bigr)
\]
if $\Reg(s)$ holds for all $s\le t$, and $\xi_{t+1}=0$ otherwise. These are martingale differences, and the second case has probability $o(1)$. By Proposition~\ref{prop:cov}, and by Lemma~\ref{lem:varall} on the exceptional event, the sum of the conditional variances converges in $L^1$ to
\[
 \sigma^2=\sum_{a<b}\lambda_{ab}^2\frac{x_ax_b}2+\sum_a\lambda_{aa}^2\frac{x_a^2}4 ,
\]
with an error $O(n\cdot n^{0.6}/n^2)$ from the proposition; note that $\sum_{t+1\in I_a}|I_a\cap\{1,\dots,t\}|=\ell_a(\ell_a-1)/2$. By Proposition~\ref{prop:fourth} the fourth moments add up to $O(n\cdot n^{2.6}/n^4)$. Lemma~\ref{lem:clt} gives $\sum_t\xi_{t+1}\Rightarrow\mathcal N(0,\sigma^2)$ for all $(\lambda_{ab})$, that is, the joint convergence, for the centring by $\sum_{t+1\in I_b}B_{I_a}(t)$. By Proposition~\ref{prop:mean} this random centring differs from $c[a,b]$ by $O(n\cdot n^{-0.2})$ in mean, which is $o(n)$. Finally \eqref{eq:centres} is the sum of the values in Proposition~\ref{prop:mean}.
\end{proof}

\section{The limit law}\label{sec:limit}

We deduce the limit law of Theorem~\ref{thm:clt} from Theorem~\ref{thm:comparison}, which is proved in the second part of the paper. Fix an integer $K\ge100/\kappa$ and cut $\{1,\dots,n\}$ into $K$ blocks $J_1,\dots,J_K$ of sizes $\lfloor n/K\rfloor$ or $\lceil n/K\rceil$. For $1\le a\le b\le K$ let $X[a,b]$ be the sum of $X_{ik}$ over the pairs of one row of $J_a$ and one of $J_b$ (two different rows of $J_a$ if $a=b$), so that
\[
 X=\sum_{1\le a\le b\le K}X[a,b].
\]

\subsection{Few blocks}
Let $\mathcal J$ be a set of at most $\kappa K/2$ blocks. Under $\U$ the joint law of the $X[a,b]$, $a,b\in\mathcal J$, does not change if the rows are permuted so that the blocks of $\mathcal J$ come first, in any order. They then occupy rows with numbers at most $\tau$, and by Theorem~\ref{thm:comparison} the law of these rows under $\U$ is within $o(1)$ of their law under $\Qlaw$. So Proposition~\ref{prop:blocks} applies to $\U$, with centres which may depend on the order chosen. But two centres $c,c'$ for the same variable $X[a,b]$ are such that $(X[a,b]-c)/n$ and $(X[a,b]-c')/n$ converge in law, under $\U$, to the same law; so $c-c'=o(n)$. We fix the centres once and for all: $c[a,b]$ is the centre obtained when $J_a,J_b$ are the first two blocks, and $c[a,a]$ the one obtained when $J_a$ is the first block. We have shown:
\begin{equation}\label{eq:few}
\begin{minipage}{0.85\textwidth}
for every set $\mathcal J$ of at most $\kappa K/2$ blocks, the variables $(X[a,b]-c[a,b])/n$, $a\le b$ in $\mathcal J$, converge jointly under $\U$ to independent centred Gaussian variables $Z_{ab}$ with variances $\frac1{2K^2}$ if $a<b$ and $\frac1{4K^2}$ if $a=b$.
\end{minipage}
\end{equation}
In \eqref{eq:centres} we have $\tau'\le2\lceil n/K\rceil$. The main terms add up to $\frac12\binom n2$, so the total centre is
\begin{equation}\label{eq:mK}
 m^{(K)}=\sum_{a\le b}c[a,b]=\frac{n(n-1)}4+\eps_{K,n},\qquad\limsup_{n\to\infty}\frac{|\eps_{K,n}|}n\le\frac CK .
\end{equation}

\subsection{Truncated moments}
Let $(Z_{ab})_{1\le a\le b\le K}$ be independent centred Gaussian variables indexed by \emph{all} pairs of blocks, with the variances of \eqref{eq:few}. Their sum $S_K$ is a centred Gaussian variable of variance
\[
 \binom K2\frac1{2K^2}+K\cdot\frac1{4K^2}=\frac14 .
\]
For $L>0$ let $\cut_L(x)=\max(-L,\min(L,x))$ and
\[
 \Xi_{K,L}=\sum_{1\le a\le b\le K}\cut_L\Bigl(\frac{X[a,b]-c[a,b]}n\Bigr),\qquad S_{K,L}=\sum_{1\le a\le b\le K}\cut_L(Z_{ab}).
\]
Let $k=2\lfloor\kappa K/8\rfloor$. For $r\le k$ expand $\Xi_{K,L}^r$ into products of $r$ factors. The number of products depends only on $K$, and each product involves at most $2k\le\kappa K/2$ blocks. Since $\cut_L$ is bounded and continuous, \eqref{eq:few} gives
\begin{equation}\label{eq:moments}
 \lim_{n\to\infty}\E_\U \Xi_{K,L}^r=\E S_{K,L}^r\qquad(r\le k).
\end{equation}
This is the step where a small number of rows determines the whole. The sum $\Xi_{K,L}$ differs from $(X-m^{(K)})/n$ only if one of the variables is truncated, so
\begin{equation}\label{eq:trunc}
 \limsup_{n\to\infty}\U\Bigl(\frac{X-m^{(K)}}n\ne \Xi_{K,L}\Bigr)\le\delta(K,L):=\sum_{a\le b}\PP(|Z_{ab}|\ge L),\qquad\lim_{L\to\infty}\delta(K,L)=0 .
\end{equation}

\subsection{Conclusion}
We compare characteristic functions. Let $u\in\mathbb R$. For real $x$ and even $k$ we have $|\e^{\ii x}-\sum_{r<k}(\ii x)^r/r!|\le x^k/k!$. We apply this to $x=u\Xi_{K,L}$ under $\U$ and to $x=uS_{K,L}$. By \eqref{eq:moments} the sums over $r<k$ have the same limit, so
\[
 \limsup_{n\to\infty}\bigl|\E_\U\e^{\ii u\Xi_{K,L}}-\E\e^{\ii uS_{K,L}}\bigr|\le\frac{2u^k}{k!}\,\E S_{K,L}^k\le\frac{2u^k}{k!}\,\E S_K^k=\frac{2(u^2/8)^{k/2}}{(k/2)!}=:\rho_K(u).
\]
For the second inequality, expand both moments: the $Z_{ab}$ are symmetric, and $\cut_L$ is odd with $|\cut_L(x)|\le|x|$, so every term of the first one lies between $0$ and the corresponding term of the second one. The equality is the formula $\E S_K^k=2^{-k}k!/(2^{k/2}(k/2)!)$. Also $|\E\e^{\ii uS_{K,L}}-\e^{-u^2/8}|\le2\delta(K,L)$. With \eqref{eq:trunc} we obtain
\[
 \limsup_{n\to\infty}\Bigl|\E_\U\exp\Bigl(\ii u\,\frac{X-m^{(K)}}n\Bigr)-\e^{-u^2/8}\Bigr|\le\rho_K(u)+4\delta(K,L).
\]
Let $L\to\infty$: the last term disappears. By \eqref{eq:mK}, replacing $m^{(K)}$ by $\frac{n(n-1)}4$ costs at most $C|u|/K$. Hence
\[
 \limsup_{n\to\infty}\Bigl|\E_\U\exp\Bigl(\ii u\,\frac{X-n(n-1)/4}n\Bigr)-\e^{-u^2/8}\Bigr|\le\rho_K(u)+\frac{C|u|}K .
\]
The left side does not depend on $K$, and the right side tends to $0$ as $K\to\infty$, because $k\to\infty$. By L\'evy's theorem $(X-\frac{n(n-1)}4)/n$ converges in law to $\mathcal N(0,\frac14)$.\qed

\section{The variance and the mean}\label{sec:variance}

Convergence in law says nothing about the moments of $X$, which may come from rare squares with many more intercalates than usual. We now show that they do not, for the moments of order two.

\begin{proposition}\label{prop:second}
As $n\to\infty$, $\displaystyle\ \E_\U\Bigl(\frac{X-n(n-1)/4}n\Bigr)^2\to\frac14$.
\end{proposition}

This completes the proof of Theorem~\ref{thm:clt}. Indeed, the variables $(X-\frac{n(n-1)}4)/n$ have bounded second moments and converge in law to a centred variable, so their means tend to $0$; this is the formula for the mean, and the one for the variance follows. In this section $c$ denotes a small positive constant which may change from line to line.

\subsection{Reduction to three estimates}
Fix $K$ as in Section~\ref{sec:limit}, and let $\widehat X[a,b]=(X[a,b]-c[a,b])/n$ for $a\le b\le K$. By \eqref{eq:mK}, $(X-\frac{n(n-1)}4)/n$ is the sum of these variables and of a bounded number. As we know the limit law, it suffices to show that the squares $\widehat X[a,b]^2$ are uniformly integrable under $\U$, that is
\begin{equation}\label{eq:UI}
 \lim_{L\to\infty}\limsup_{n\to\infty}\E_\U\bigl[\widehat X[a,b]^2;\,|\widehat X[a,b]|>L\bigr]=0\qquad(a\le b).
\end{equation}
By exchangeability we may assume that $J_a$ and $J_b$ are the first two blocks (the first one, if $a=b$); the centre $c[a,b]$ was defined for this order. So $\widehat X[a,b]$ is a function of the first $\tau$ rows, and for these we have two ways to pass from $\U$ to $\Qlaw$. The first one is the variational formula for the relative entropy,
\begin{equation}\label{eq:DV}
 \E_\U f\le\frac1\lambda\bigl(\Ent_n+\log\E_\Qlaw\e^{\lambda f}\bigr)\qquad(\lambda>0),
\end{equation}
valid for every function $f$ of the first $n-\lfloor n^{1/200}\rfloor$ rows. The second one is much cruder, but covers all events.

\begin{lemma}\label{lem:crudelaw}
For every $t\le n$ and every nonnegative function $f$ of the first $t$ rows, $\E_\U f\le\e^{Cn\log^2n}\,\E_\Qlaw f$.
\end{lemma}

\begin{proposition}\label{prop:tail}
For every $\eta\in(0,\frac1{100}]$ there are $C$ and $c>0$ such that for $n$ large, $a\le b$ and $u\ge C$,
\[
 \Qlaw\bigl(|\widehat X[a,b]|\ge u\bigr)\le C\exp\bigl(-cu^2n^{-2\eta}\bigr)+C\exp\bigl(-c(un)^{2/3}\bigr).
\]
Moreover $\E_\Qlaw\widehat X[a,b]^4\le C$.
\end{proposition}

For $u$ of order $n$ the second term is $\exp(-cn^{4/3})$; up to logarithms in the exponent this is the probability, under $\U$, that $X$ exceeds its mean by a constant factor \cite[Theorem~1.2]{KSS}.

\begin{proof}[Proof of \eqref{eq:UI}, hence of Proposition~\ref{prop:second}]
Let $c_*$ be the constant of Theorem~\ref{thm:comparison}(a); we may assume $c_*\le\frac1{100}$. Let $\epsilon=c_*/2$, $\eta=\epsilon/8$, $\lambda=n^{-\epsilon}$ and $T_0=n^{(1+\epsilon)/2}$, and write $\widehat X$ for $\widehat X[a,b]$.

\emph{Values between $L$ and $T_0$.} Let $f=\widehat X^2\,\ind_{\{L<|\widehat X|\le T_0\}}$. By Theorem~\ref{thm:comparison}(a), $\Ent_n\le Cn^{-2\epsilon}$, so $\Ent_n/\lambda\to0$, and in \eqref{eq:DV} we have $\log\E_\Qlaw\e^{\lambda f}\le\E_\Qlaw[\e^{\lambda f}-1]$. Where $\lambda f\le1$ we use $\e^{\lambda f}-1\le2\lambda f$; this part is at most $2\lambda\,\E_\Qlaw[\widehat X^2;|\widehat X|>L]\le C\lambda/L^2$, by the bound for the fourth moment. Where $\lambda f>1$, let $u=\lfloor|\widehat X|\rfloor$, so that $u\le T_0$, $(u+1)^2>1/\lambda$ and $\widehat X^2\le4u^2$ for $n$ large. The contribution of a given $u$ is at most $\e^{4\lambda u^2}\,\Qlaw(|\widehat X|\ge u)$. Now $\lambda=n^{-\epsilon}$ is much smaller than $n^{-2\eta}$, and
\[
 \lambda u^2\le n^{-\epsilon}T_0^{4/3}u^{2/3}=n^{-\epsilon/3}(un)^{2/3}.
\]
So by Proposition~\ref{prop:tail} this contribution is at most $C\exp(-cu^2n^{-2\eta})+C\exp(-c(un)^{2/3})\le C\exp(-cn^{\epsilon-2\eta})$. There are at most $n$ values of $u$. Altogether $\E_\U f\le o(1)+C/L^2$.

\emph{Values larger than $T_0$.} We have $|\widehat X|\le n^2$. By Lemma~\ref{lem:crudelaw} and Proposition~\ref{prop:tail},
\[
 \E_\U\bigl[\widehat X^2;|\widehat X|>T_0\bigr]\le n^4\e^{Cn\log^2n}\bigl(C\e^{-cT_0^2n^{-2\eta}}+C\e^{-c(T_0n)^{2/3}}\bigr)\to0,
\]
because $T_0^2n^{-2\eta}=n^{1+3\epsilon/4}$ and $(T_0n)^{2/3}=n^{1+\epsilon/3}$.
\end{proof}

The truncation in the proof of Proposition~\ref{prop:tail} costs the factor $n^{-2\eta}$ in the tail. This is why $\lambda$ has to tend to zero as a power of $n$, and why the argument needs a rate $\Ent_n=O(n^{-c_*})$ and not only $\Ent_n\to0$; any $c_*>0$ is sufficient. For the mean alone $\Ent_n\to0$ is sufficient: one can apply the variational formula, row by row, to the number of intercalates which a row forms with the previous ones.

\begin{proof}[Proof of Lemma~\ref{lem:crudelaw}]
It suffices to compare the probabilities of complete Latin squares, since the rows after $t$ can then be forgotten. For such a square $\Lat$ we have $\Qlaw(\Lat)=\prod_{j=1}^nZ_j^{-1}$, where $Z_j$ is the number of perfect matchings of the $j$-regular graph which remains before the row $n-j+1$ is chosen. By the theorem of Br\`egman \cite{Br}, and by the van der Waerden bound proved by Egorychev \cite{Eg} and Falikman \cite{Fa},
\[
 (j/\e)^n\le n!\,(j/n)^n\le Z_j\le(j!)^{n/j}.
\]
Summing $\Qlaw(\Lat)\le\prod_j(j/\e)^{-n}$ over the $L_n$ Latin squares gives $\U(\Lat)=1/L_n\le\prod_j(j/\e)^{-n}$. Since $\log j!\le j\log j-j+\log j+1$,
\[
 \log\frac{\U(\Lat)}{\Qlaw(\Lat)}\le\sum_{j=1}^n\Bigl(\frac nj\log j!-n\log j+n\Bigr)\le n\sum_{j=1}^n\frac{\log j+1}j\le Cn\log^2n.\qedhere
\]
\end{proof}

These two theorems were used in the same way by McKay and Wanless, who showed that any two Latin rectangles with $k$ rows have the same number of completions up to a factor $\e^{O(n\log^2n)}$, see \cite[Theorem~3.3]{KSS}.

\subsection{Concentration for one row}
For maps $N,N'$ from a set of columns to $V_2$ let $d(N,N')$ be the number of columns on which they differ. A real function $\varphi$ is \emph{$\rho$-Lipschitz} if $|\varphi(N)-\varphi(N')|\le\rho\,d(N,N')$. Such a function, defined on some of the maps, extends to all maps with the same constant, by the formula $\min_{N'}(\varphi(N')+\rho\,d(N,N'))$.

\begin{lemma}\label{lem:dual}
Let $n$ be large. Let $\Gamma$ be a bipartite graph with a set $A$ of columns and a set $B$ of symbols, $|B|=|A|+1$, $|A|\ge\frac n2-1$, in which every vertex has at most $\kappa n$ non-neighbours on the other side. For $w\in B$ let $M_w$ be a uniform perfect matching of $\Gamma-w$, regarded as a map from $A$ to $V_2$. If $\varphi$ is $1$-Lipschitz, then $|\E\varphi(M_w)-\E\varphi(M_{w'})|\le2$ for all $w,w'\in B$.
\end{lemma}
\begin{proof}
Let $\alpha_i$ be the best bound for these differences when we only assume $|A|\ge\frac n2-1-i$, for all $\Gamma$, $w$, $w'$ and $\varphi$. Let $\alpha'_i$ be the best bound in the symmetric situation: $|A|=|B|+1$, $|B|\ge\frac n2-1-i$, and for $u\in A$ the matching $M'_u$ is a uniform perfect matching of $\Gamma-u$, extended to $A$ by giving to $u$ a fixed value, the same for all $u$; we compare $\E\varphi(M'_u)$ and $\E\varphi(M'_v)$. Clearly $\alpha_i,\alpha'_i\le n$. We claim that for $i\le\log n$
\begin{equation}\label{eq:dual}
 \alpha_i\le1+5\kappa\,\alpha'_{i+1},\qquad\alpha'_i\le2+5\kappa(1+\alpha_{i+1}).
\end{equation}
Since $5\kappa\le\frac1{20}$, iterating $\lfloor\log n\rfloor$ times gives $\alpha_0\le2$ for $n$ large.

For the first inequality let $p_u$ be the probability that $M_w(u)=w'$ and $p'_u$ the probability that $M_{w'}(u)=w$. For $u\in A$ let $\psi(u)$ be the mean of $\varphi$ for the map which is equal to $w$ at $u$, and elsewhere to a uniform perfect matching of $\Gamma-\{w,w',u\}$. If $p'_u>0$, this is the conditional mean of $\varphi(M_{w'})$ given $M_{w'}(u)=w$. If $p_u>0$, the conditional mean of $\varphi(M_w)$ given $M_w(u)=w'$ differs from $\psi(u)$ by at most $1$, since the rest of the matching has the same law. So
\[
 |\E\varphi(M_w)-\E\varphi(M_{w'})|\le1+\Bigl|\sum_u(p_u-p'_u)\psi(u)\Bigr|\le1+\frac12\sum_u|p_u-p'_u|\cdot\max_{u,v}|\psi(u)-\psi(v)| .
\]
The last maximum is at most $\alpha'_{i+1}$, applied to the graph $\Gamma-\{w,w'\}$. If $u$ is adjacent to $w$ and to $w'$, then $p_u$ and $p'_u$ are the number of perfect matchings of $\Gamma-\{w,w',u\}$, divided by two numbers which do not depend on $u$; so the sign of $p_u-p'_u$ is the same for all these $u$. At most $\kappa n$ other vertices have $p_u>0$, and at most $\kappa n$ have $p'_u>0$. By Lemma~\ref{lem:crude} all these probabilities are at most $3/n$. Hence $\sum_u|p_u-p'_u|\le9\kappa$.

For the second inequality, argue in the same way with the partner $s$ of $v$ in $M'_u$, and the partner $s$ of $u$ in $M'_v$. The rests have the same law, and the two maps differ on $u$ and $v$ only; this gives the term $2$. Let $\psi'(s)$ be the mean of $\varphi$ for the second map. If $s$ is replaced by $s'$, the value at $u$ changes, and the rest is a uniform perfect matching of $\Gamma-\{u,v,s'\}$ instead of $\Gamma-\{u,v,s\}$; this gives $1+\alpha_{i+1}$.
\end{proof}

\begin{lemma}\label{lem:row}
Let $t\le\tau$, let $D$ be a set of at most $n/2$ columns, and let $\varphi$ be a $\rho$-Lipschitz function of the restriction of $M=M_{t+1}$ to $D$. For every history and every real $\lambda$,
\[
 \E\bigl[\exp\bigl(\lambda(\varphi(M)-\E[\varphi(M)|\past_t])\bigr)\bigm|\past_t\bigr]\le\e^{C\lambda^2\rho^2n}.
\]
\end{lemma}
\begin{proof}
Reveal the values of $M$ on $D$ one column after the other. At each step the rest of $M$ is a uniform perfect matching of a graph with sides of size at least $n/2$, obtained from $G_t$ by removing vertices. For two possible values $w,w'$ of the next column the rests are uniform perfect matchings of $\Gamma-w$ and $\Gamma-w'$, with $\Gamma$ as in Lemma~\ref{lem:dual}. So the two conditional means of $\varphi$ differ by at most $\rho(1+2)$. The increments of this martingale lie in intervals of length $3\rho$, and Hoeffding's lemma gives the bound, with at most $n$ steps.
\end{proof}

Cut the set of columns into five parts of size at most $\lceil n/5\rceil$, and let $\mathsf D_1,\dots,\mathsf D_{15}$ be these parts and the unions of two of them. Each of these sets has at most $n/2$ elements. We attach to each pair of columns the set $\mathsf D_g$ formed by the one or two parts which contain them. In this way a sum over columns, or over pairs of columns, is a sum of $15$ functions, the $g$-th of which depends on the restriction of $M$ to $\mathsf D_g$. If each of them is $\rho$-Lipschitz, then by H\"older's inequality the conclusion of Lemma~\ref{lem:row} holds for the sum, with another constant~$C$.

\subsection{The conditional means}
We use the notation of Section~\ref{sec:opposite}.

\begin{proposition}\label{prop:condmeans}
For all sets $A,I\subset\{1,\dots,\tau\}$ there is a deterministic number $\beta$ such that for every real $\lambda$
\[
 \E_\Qlaw\exp\Bigl(\lambda\Bigl(\sum_{t+1\in I}B_A(t)-\beta\Bigr)\Bigr)\le\exp\bigl(C\lambda^2n^2+C|\lambda|n\bigr).
\]
\end{proposition}
\begin{proof}
All estimates in this proof hold for every history. By Lemma~\ref{lem:first} and Lemma~\ref{lem:second}(a), one edge of $G_t$ belongs to $M=M_{t+1}$ with probability $j^{-1}(1+O(\frac1n))$, and two disjoint edges with probability $j^{-2}(1+O(\frac1n))$. We apply this to the recursions of Section~\ref{sec:opposite}.

In the proof of Lemma~\ref{lem:squares}, $S_{t+1}=S_t+\sum_{e\in M}p_3(e)+\mathsf P^*$, where $0\le p_3\le n^2$ and $\sum_{e\in G_t}p_3(e)=\dett-4S_t$; and $\mathsf P^*$ counts the pairs $\{xy',x'y\}\subset M$ in a set of $\frac12\Omega=\dett+2S_t=O(n^4)$ pairs. So
\[
 S_{t+1}=\Bigl(1-\frac4j+\frac2{j^2}\Bigr)S_t+\dett+O(n^2)+\mathsf d_{t+1},
\]
where $\mathsf d_{t+1}$ is $\sum_{e\in M}p_3(e)+\mathsf P^*$ minus its conditional mean. An entry $xy'$ of $M$ belongs to at most $t$ of the pairs counted by $\mathsf P^*$, since $y\in N_{F_t}(x)$ determines the other entry. So after a decomposition into $15$ parts we have $Cn^2$-Lipschitz functions, and by Lemma~\ref{lem:row} $\E[\e^{\lambda\mathsf d_{t+1}}|\past_t]\le\e^{C\lambda^2n^5}$.

In the proof of Proposition~\ref{prop:VA}, $\mathsf P_A(t+1)=\mathsf P_A(t)+\sum_{e\in M}c_A(e)+Y_A(t+1)+\ind_{t+1\in A}\mathsf P^*$, where $0\le c_A\le n$ and $\sum_{e\in G_t}c_A(e)=\dett-2\mathsf P_A(t)$. An entry of $M$ belongs to at most one of the pairs counted by $Y_A$ for each row of $A_t$. With \eqref{eq:Bcrude} and \eqref{eq:RV} we obtain in the same way
\[
 \mathsf P_A(t+1)=\Bigl(1-\frac2j+\frac1{j^2}\Bigr)\mathsf P_A(t)+\ind_{t+1\in A}\frac2{j^2}S_t+\dett+O(n)+\mathsf d'_{t+1},\qquad\E[\e^{\lambda\mathsf d'_{t+1}}|\past_t]\le\e^{C\lambda^2n^3}.
\]

The coefficients of these recursions are deterministic, and the first ones are between $0$ and $1$. Solving them, $S_t$ is $\dett+O(n^3)$ plus a combination of the $\mathsf d_r$, $r\le t$, with deterministic coefficients in $[0,1]$. Then $\mathsf P_A(t)$ is $\dett+O(n^2)$ plus a combination of the $\mathsf d'_r$ with coefficients in $[0,1]$ and of the $\mathsf d_r$ with coefficients in $[0,\frac Cn]$, since there are at most $n$ terms $\frac2{j^2}$. By \eqref{eq:Bcrude} and \eqref{eq:RV}, $B_A(t)=\dett+(1-\frac1n)j^{-2}\,\mathsf P_A(t)+O(1)$. Summing over $t$,
\[
 \sum_{t+1\in I}B_A(t)=\beta+O(n)+\sum_r(\theta_r\mathsf d_r+\theta'_r\mathsf d'_r),\qquad|\theta_r|\le\frac C{n^2},\quad|\theta'_r|\le\frac Cn,
\]
with deterministic $\beta$, $\theta_r$ and $\theta'_r$. Condition on the rows one after the other, from the last to the first, and use the Cauchy--Schwarz inequality for the two terms of each row: the exponential moment of the sum over $r$ is at most $\exp(C\lambda^2\sum_r(n^{-4}n^5+n^{-2}n^3))\le\exp(C\lambda^2n^2)$.
\end{proof}

\subsection{Truncation}\label{ss:trunc}
Let $T_1=n^\eta$. For $A\subset\{1,\dots,\tau\}$ write $Y_A(t+1)=\sum_{g\le15}Y_g(M)$, where $Y_g$ counts the intercalates whose pair of columns is attached to $\mathsf D_g$. The function $Y_g$ may change a lot when one entry of $M$ is modified, so we replace it by
\[
 \widetilde Y_g(M)=\min_N\bigl(Y_g(N)+T_1\,d_g(M,N)\bigr),
\]
over the perfect matchings $N$ of $G_t$, where $d_g$ counts the differences on $\mathsf D_g$. This function is $T_1$-Lipschitz, and $\widetilde Y_g\le Y_g$. For a column $x$ let $W_x$ be the number of the intercalates counted by $Y_g(M)$ which use the column $x$. The intercalates of $M$ which avoid the columns where $M$ and $N$ differ are also intercalates of $N$. So $Y_g(M)-Y_g(N)$ is at most the sum of $W_x$ over the columns $x\in\mathsf D_g$ where they differ, and therefore
\begin{equation}\label{eq:excess}
 0\le Y_g(M)-\widetilde Y_g(M)\le\sum_{x\in\mathsf D_g}\max(W_x-T_1,0)\le\sum_{x\in\mathsf D_g}W_x\,\ind_{\{W_x>T_1\}}.
\end{equation}

\begin{lemma}\label{lem:excessmean}
For $n$ large and every history, $\sum_g\E[Y_g-\widetilde Y_g|\past_t]\le1$.
\end{lemma}
\begin{proof}
Let $x$ be a column and $s$ a symbol. For $i\in A_t$ let $x_i=M_i(s)$ be the column which contains $s$ in the row $i$, and $s_i=M_i(x)$. If $M(x)=s$, then $W_x$ is at most the number of $i$ with $M(x_i)=s_i$, and the edges $xs$ and $x_is_i$ are disjoint. By Lemma~\ref{lem:crude}, applied $m+1$ times in graphs with sides of size at least $n/2$, the probability that $M(x)=s$ and $W_x\ge m$ is at most $\binom tm(\frac3n)^{m+1}\le\frac3n(3\kappa)^m$ for $m\le n/3$. As $W_x\le n$, each of the $15$ expectations is at most $n\cdot n^2\cdot\frac3n(3\kappa)^{T_1}$, by \eqref{eq:excess} and summation over $x$ and $s$. This tends to $0$.
\end{proof}

\subsection{Entries which belong to many intercalates}
Fix $g$, and let $\mathcal S$ be the set of the entries in the first $\tau$ rows and in the columns of $\mathsf D_g$. An entry is a triple (row, column, symbol). The intercalates which contain an entry $e=(k,x',s')$ correspond to the triples $(i,x,s)$ with $i\ne k$ and $x\ne x'$ such that the three entries
\[
 (k,x,s),\qquad(i,x',s),\qquad(i,x,s')
\]
belong to the square. We call this set of three entries a \emph{petal} of $e$. Two different petals of $e$ are disjoint, and they do not contain $e$. Let $\overline W_e$ be the number of petals of $e$ contained in $\mathcal S$.

\begin{lemma}\label{lem:LW}
For a finite set $H$ of entries of a Latin square, there are at most $|H|^{3/2}$ pairs formed by an entry $e$ and a petal of $e$ contained in $H$.
\end{lemma}
\begin{proof}
Such a pair is determined by $(i,x,s)$: the row $k$ is the one where the column $x$ contains $s$, the column $x'$ is the one where the row $i$ contains $s$, and $s'$ is the symbol of the cell $(i,x)$. The pairs $(x,s)$, $(i,s)$ and $(i,x)$ belong to three sets with at most $|H|$ elements each. So the number of triples is at most the number of triangles in a graph with three classes of vertices and at most $|H|$ edges between any two of them. If $N(x,s)$ is the number of the triangles which contain the edge $xs$, then $N(x,s)^2\le\deg(x)\deg(s)$, where the degrees are counted towards the third class. By the Cauchy--Schwarz inequality $(\sum N(x,s))^2\le|H|\sum_{x,s}\deg(x)\deg(s)\le|H|^3$.
\end{proof}

\begin{proposition}\label{prop:stars}
For every $\eta\in(0,\frac1{100}]$ there is $c>0$ such that for $n$ large and all $u>0$, with $T_1=n^\eta$,
\[
 \Qlaw\Bigl(\sum_{e\in\mathcal S}\overline W_e\,\ind_{\{\overline W_e>T_1\}}\ge u\Bigr)\le\exp\bigl(-c\max(u^{2/3},n^\eta)\bigr).
\]
\end{proposition}
\begin{proof}
Let $m_0=\lceil T_1/2\rceil$ and $h_0=(u/2)^{2/3}$. Suppose that the event occurs, and let $H\subset\mathcal S$ with $|H|<h_0$. Then \emph{some $e\in\mathcal S$ has at least $m_0$ petals contained in $\mathcal S$ and not contained in $H$.} Otherwise every $e$ with $\overline W_e>T_1$ has more than $\overline W_e-\frac{T_1}2\ge\frac12\overline W_e$ petals contained in $H$, and by Lemma~\ref{lem:LW} $|H|^{3/2}\ge\frac u2$, a contradiction.

Let $r=\lceil h_0/(4m_0)\rceil$. We choose successively $e_1,\dots,e_r$ in $\mathcal S$, and after each $e_\nu$ an ordered list of $m_0$ petals of $e_\nu$ contained in $\mathcal S$ and not contained in $H_{\nu-1}$, where $H_0=\varnothing$ and $H_\nu$ is the union of $H_{\nu-1}$, of $\{e_\nu\}$ and of these petals. Since $|H_{\nu-1}|\le(r-1)(3m_0+1)<h_0$, this is possible at each step, with at least $m_0!$ lists. So on our event there are at least $(m_0!)^r$ such sequences.

We bound the mean number of these sequences. A set $H$ of entries of $\mathcal S$ occurs with probability at most $(3/n)^{|H|}$: there are at most $n/2$ entries in each row, and we may apply Lemma~\ref{lem:crude} successively. So each new entry has a weight $3/n$. Only sets $H$ which occur in some Latin square matter; such a set has at most one entry for a given cell, for a given row and symbol, and for a given column and symbol.
\begin{itemize}
\item For $e_\nu$ there are at most $n^2$ choices in $H_{\nu-1}$ and $n^3$ choices of a new entry: total weight at most $n^2+3n^2=4n^2$.
\item A petal $(i,x,s)$ of $e_\nu=(k,x',s')$ always has a new entry, since it is not contained in $H_{\nu-1}$ and does not meet $e_\nu$ and the petals already chosen. If its three entries are new, the weight is at most $n^3(3/n)^3=27$. If exactly one is old, there are at most $n$ choices for it, because it is in the row $k$, or in the column $x'$, or has the symbol $s'$; one of the numbers $i,x,s$ remains free, and the weight is at most $3\cdot n\cdot n(3/n)^2=27$. If exactly two are old, one of them has at most $n$ choices and determines the other: at most $3\cdot n\cdot(3/n)=9$. The total is $63$.
\end{itemize}
By Markov's inequality the probability of our event is at most
\[
 \Bigl(\frac{4n^2\,63^{m_0}}{m_0!}\Bigr)^r\le\Bigl(4n^2\Bigl(\frac{63\e}{m_0}\Bigr)^{m_0}\Bigr)^r .
\]
As $m_0\ge\frac12n^\eta$, this is at most $\exp(-\frac\eta4\,rm_0\log n)$ for $n$ large. Finally $rm_0\ge\max(h_0/4,m_0)$.
\end{proof}

The extraction of a sequence of configurations, followed by a first moment bound, is also the method of \cite[Lemma~6.1]{KSS} for the upper tail of $X$.

\subsection{Proof of Proposition~\ref{prop:tail}}
Let $A$ and $I$ be the sets of rows of $J_a$ and $J_b$, placed at the beginning, so that $X[a,b]=\sum_{t+1\in I}Y_A(t+1)$, and let $\mathsf B=\sum_{t+1\in I}B_A(t)$. By Proposition~\ref{prop:condmeans}, $\Qlaw(|\mathsf B-\beta|\ge un)\le2\e^{-cu^2}$ for $u\ge C$, and all moments of $(\mathsf B-\beta)/n$ are bounded. The centre $c[a,b]$ is the sum of the numbers $b_A(t)$ of Proposition~\ref{prop:mean}, so $|\beta-c[a,b]|\le\E_\Qlaw|\mathsf B-\beta|+\E_\Qlaw|\mathsf B-c[a,b]|\le Cn$.

\emph{Tails.} For $g\le15$ let $\mathsf N_g$ be the sum over $t+1\in I$ of $\widetilde Y_g-\E[\widetilde Y_g|\past_t]$. By Lemma~\ref{lem:row}, $\E_\Qlaw\e^{\lambda\mathsf N_g}\le\e^{C\lambda^2n^2T_1^2}$, hence $\Qlaw(|\mathsf N_g|\ge un)\le2\exp(-cu^2n^{-2\eta})$. By \eqref{eq:excess} and Lemma~\ref{lem:excessmean},
\[
 \sum_g\mathsf N_g+\mathsf B-n\le X[a,b]\le\sum_g\mathsf N_g+\mathsf B+\sum_g\ \sum_{e\in\mathcal S_g}\overline W_e\,\ind_{\{\overline W_e>T_1\}},
\]
where $\mathcal S_g$ is the set $\mathcal S$ for the columns $\mathsf D_g$: the number $W_x$ for the row $t+1$ is at most $\overline W_e$, where $e$ is the entry of this row in the column $x$. The tail of the last sum is given by Proposition~\ref{prop:stars}. Adjusting the constants, we obtain the first assertion.

\emph{Fourth moment.} It remains to bound the fourth moment of the martingale $X[a,b]-\mathsf B$. Let $\mathsf M_t$ be its value after $t$ rows and $\xi=\mathsf M_{t+1}-\mathsf M_t$, which is $Y_A(t+1)-B_A(t)$ or $0$. Expanding, and using $4|\mathsf M_t\xi^3|\le2\mathsf M_t^2\xi^2+2\xi^4$,
\[
 \E_\Qlaw\mathsf M_{t+1}^4\le\E_\Qlaw\mathsf M_t^4+8\,\E_\Qlaw[\mathsf M_t^2\xi^2]+3\,\E_\Qlaw\xi^4 .
\]
By Lemma~\ref{lem:varall}, $\E_\Qlaw[\xi^2|\past_t]\le Cn$ for every history, so $\E_\Qlaw\mathsf M_t^2\le Cn^2$ and the second term is $O(n^3)$. By Proposition~\ref{prop:fourth} and Lemma~\ref{lem:reg}, $\E_\Qlaw\xi^4\le Cn^{2.6}+n^8\e^{-n^{0.05}}$. Summing over at most $n$ rows, $\E_\Qlaw\mathsf M_t^4\le Cn^4$.\qed

\section{Subsquares}\label{sec:subsquares}

\begin{proof}[Proof of Theorem~\ref{thm:sub}]
Consider a subsquare of order $m$ with $4\le m<n$. Let $W_1$ be its set of columns and $W_2$ its set of symbols, $|W_1|=|W_2|=m$. Its $m$ rows map $W_1$ onto $W_2$. Another row maps $W_1$ into the complement of $W_2$, so $m\le n/2$. We only retain the following: there are four different rows $s_1,\dots,s_4$ and sets $W_1\subset V_1$, $W_2\subset V_2$ of the same size $m$, $4\le m\le n/2$, such that $M_{s_i}(W_1)=W_2$ for $i=1,\dots,4$. Cut the rows into $K=\lceil10/\kappa\rceil$ blocks as in Section~\ref{sec:limit}. The four rows lie in at most four blocks, and there are $\binom K4$ sets of four blocks. By exchangeability and Theorem~\ref{thm:comparison} it suffices to show that under $\Qlaw$, with probability $1-o(1)$, there are no such $s_1,\dots,s_4\le\tau$, $W_1$ and $W_2$.

Fix $W_1$ and $W_2$ of size $m$. Given the past, we apply Lemma~\ref{lem:crude} $m\le n/2$ times, in graphs whose sides have at least $n/2$ vertices:
\[
 \Qlaw\bigl(M_s(W_1)=W_2\bigm|\past_{s-1}\bigr)\le m!\prod_{i<m}\frac1{n-i-1-2\kappa n}\le(1-5\kappa)^{-m}\binom nm^{-1}.
\]
So the mean number of choices of $(W_1,W_2,s_1,\dots,s_4)$ is at most
\[
 n^4\sum_{4\le m\le n/2}(1-5\kappa)^{-4m}\binom nm^{-2}=O(n^{4-6}).
\]
For the last estimate write $\binom nm^{-2}\le\binom n4^{-3/2}2^{-m/2}$, and note that $(1-5\kappa)^{-4}\le1.23<\sqrt2$ since $\kappa\le\frac1{100}$.
\end{proof}

For $m=3$ the same computation, with three rows, gives a mean of order $1$; the number of subsquares of order $3$ converges in law to a Poisson variable of mean $\frac1{18}$ \cite[Theorem~1.3]{KKMP}.

\section{Elementary counting}\label{sec:counting}

We now begin the proof of Theorem~\ref{thm:comparison}, which is independent of Sections~\ref{sec:process} to~\ref{sec:subsquares}.

\subsection{Notation for the second part}\label{ss:notation}
For $0\le j\le n$ let $\regs_j$ be the set of $j$-regular graphs with sides $V_1,V_2$, let $\Nreg_j$ be their number, and let $\mu_j$ be the uniform law on $\regs_j$, with expectation $\E_j$. We recall that $Z(G)$ is the number of perfect matchings of $G$ and $\Col(G)$ the number of ordered lists of disjoint perfect matchings with union $G$. Put
\[
 z_j=\E_jZ,\qquad P_j=\prod_{i=1}^jz_i,\qquad f_j=\frac{\Col}{P_j},\qquad p=\frac jn,\qquad q=1-p,\qquad L_n=\Col(K_{n,n}).
\]
So $L_n$ is the number of Latin squares of order $n$. A regular bipartite graph of positive degree has a perfect matching, hence $Z(G)\ge1$ and $\Col(G)\ge1$ for all $G\in\regs_j$, $j\ge1$. The bipartite complement $G^c=K_{n,n}\setminus G$ of a graph of law $\mu_j$ has law $\mu_{n-j}$. A \emph{relabelling} is a pair of permutations, of $V_1$ and of $V_2$. We always use $b=\lfloor n^{1/200}\rfloor$, and $n$ is large; in particular $b\ge3$. In statements which are made for all $n$, small values of $n$ are absorbed in the constants. Some letters have different meanings in the two parts of the paper:
\begin{center}
\small
\begin{tabular}{@{}l>{\raggedright\arraybackslash}p{0.40\textwidth}>{\raggedright\arraybackslash}p{0.46\textwidth}@{}}
\toprule
 & first part & second part and appendices\\
\midrule
$c$ & $c[a,b]$: centre of $X[a,b]$; $\codeg_t(u,v)$: codegree; $c_A(e)$: see \eqref{eq:LQ} & $c$, $c_i$: coefficients of subgraph counts\\
$p$ & $p=\{e,\opp_i(e)\}$: pair of opposite edges; $\mathsf P_i$, $\mathsf P_A$: numbers of such pairs & $p=j/n$: density\\
$K$ & number of blocks of rows & a fixed exponent, or an auxiliary graph\\
$L$ & level of truncation; $L_A$: linear part of $Y_A$ & $L_n$: number of Latin squares; $L$: order of the expansion of $\log W_H$\\
$H$ & set of edges, coloured or not & set of edges, or regular graph; $\Ent_n$ is always the relative entropy\\
\bottomrule
\end{tabular}
\end{center}

\subsection{Matchings avoiding a sparse graph}

\begin{lemma}\label{lem:avoid}
In the complete bipartite graph $K_{m,m}$ let a graph of maximum degree at most $l$ be forbidden, with $8(l+1)\le m$.
\begin{enumerate}
\item[(a)] For every allowed edge $xy$, a uniform allowed perfect matching contains $xy$ with probability $\frac1m(1+O(\frac{l+1}m))$.
\item[(b)] If $m_0$ edges are forbidden, a uniform perfect matching of $K_{m,m}$ avoids them with probability $\exp\bigl(-\frac{m_0}m+O(\frac{m_0(l+1)}{m^2})\bigr)$.
\end{enumerate}
\end{lemma}
\begin{proof}
(a) The upper bound is Lemma~\ref{lem:crude}. For the lower bound, let $M$ be an allowed perfect matching with $xy\notin M$, let $y'$ and $x'$ be the partners of $x$ and $y$, and replace $xy',x'y$ by $xy,x'y'$. The result is allowed unless $x'y'$ is forbidden, and each matching which contains $xy$ is obtained at most $m-1$ times. Given $y'$, at most $l$ values of $x'$ make $x'y'$ forbidden, and each has probability $O(1/m)$ by the upper bound in the graph without $x$ and $y'$. So $1-O(\frac{l+1}m)\le m\,\PP(xy\in M)$. (b) Exclude the forbidden edges one after the other, and apply (a) each time.
\end{proof}

\begin{lemma}\label{lem:near}
For $0\le i\le n^{1/3}$ and every $G\in\regs_{n-i}$, $Z(G)=n!\,\exp\bigl(-i+O(\frac{i(i+1)}n)\bigr)$. Hence $|Z(G)/z_{n-i}-1|\le Ci(i+1)/n$.
\end{lemma}
\begin{proof}
Lemma~\ref{lem:avoid}(b) with $m=n$, $m_0=ni$ and $l=i$.
\end{proof}

\begin{lemma}\label{lem:inc}
For $1\le j\le n$, $\Nreg_jz_j=\Nreg_{j-1}z_{n-j+1}$. Hence $\Nreg_jP_j=\prod_{i=1}^jz_{n-i+1}$.
\end{lemma}
\begin{proof}
Count the pairs ($G\in\regs_j$, a perfect matching $M\subset G$). Removing $M$ gives the pairs ($G'\in\regs_{j-1}$, $M\subset G'^c$), and $G'^c$ runs over $\regs_{n-j+1}$. The second assertion follows by induction, since $\Nreg_0=1$.
\end{proof}

\begin{lemma}\label{lem:smallcounts}
Let $\mathcal T_k$ be the set of ordered lists of $k$ disjoint perfect matchings, that is, of $k\times n$ Latin rectangles, and $C_k=|\mathcal T_k|=\sum_{G\in\regs_k}\Col(G)$. Uniformly for $k\le n^{1/3}$,
\[
 C_k=(n!)^k\exp\Bigl(-\frac{k(k-1)}2+O\Bigl(\frac{k^3}n\Bigr)\Bigr),\qquad \Nreg_kP_k=C_k\Bigl(1+O\Bigl(\frac{k^3}n\Bigr)\Bigr),
\]
and $\Qlaw(M_1=x_1,\dots,M_k=x_k)=(1+O(\frac{k^3}n))\,C_k^{-1}$ for every $(x_1,\dots,x_k)\in\mathcal T_k$.
\end{lemma}
\begin{proof}
When $i$ rows have been chosen, the next one has $n!\exp(-i+O(\frac{i(i+1)}n))$ possible values by Lemma~\ref{lem:near}, whatever the past. Multiply over $i<k$. The same estimate holds for the product $\prod_{i<k}z_{n-i}$, which is $\Nreg_kP_k$ by Lemma~\ref{lem:inc}.
\end{proof}

Theorem~\ref{thm:comparison}(b) follows from Theorem~\ref{thm:comparison}(a) and the last assertion of Lemma~\ref{lem:smallcounts}: for $k=o(n^{1/3})$ the law of the first $k$ rows under $\Qlaw$ is within $o(1)$ of the uniform law on $\mathcal T_k$.

\subsection{Regular graphs of small degree}
The asymptotic number of regular bipartite graphs of small degree is known, see \cite{LW} and the references given there. We need only the following upper bound; a short proof by switchings is given in Appendix~\ref{app:sparse}.

\begin{proposition}\label{prop:sparse}
Uniformly for $1\le k\le2b$,
$\displaystyle\ \Nreg_k\le\bigl(1+O(n^{-1/2})\bigr)\,\frac{(nk)!}{(k!)^{2n}}\,\e^{-(k-1)^2/2}.$
\end{proposition}

\section{Few rows: the second moment}\label{sec:few}

The aim of this section is the following estimate, which says that the number of Latin rectangles whose rows have a given union is concentrated when the number of rows tends to infinity more slowly than a small power of $n$.

\begin{proposition}\label{prop:block}
Uniformly for $3\le k\le2b$, $\displaystyle\ \E_k(f_k-1)^2\le\frac C{k^2}+O(n^{-1/20})$. In particular $\E_b(f_b-1)^2\le C/b^2$.
\end{proposition}

By Lemma~\ref{lem:smallcounts}, $\E_kf_k=C_k/(\Nreg_kP_k)=1+O(k^3/n)$. So we need an upper bound for the second moment.

\subsection{Cells}
A pair of ordered decompositions of one graph $G\in\regs_k$ into perfect matchings can be described as follows. For $u\in V_1$ let $\phi_u$ be the permutation of $\{1,\dots,k\}$ which sends the colour, in the first decomposition, of an edge at $u$ to its colour in the second one; define $\psi_v$ in the same way for $v\in V_2$. Let
\[
 S_{ij}=\{u\in V_1:\phi_u(i)=j\},\qquad T_{ij}=\{v\in V_2:\psi_v(i)=j\}\qquad(1\le i,j\le k).
\]
The edges with colours $(i,j)$ form a bijection $\beta_{ij}$ from $S_{ij}$ to $T_{ij}$. So $|S_{ij}|=|T_{ij}|=:m_{ij}$, and $G$ is simple if and only if no two of the $\beta_{ij}$ have a common edge. Conversely, permutations $\phi_u,\psi_v$ with $|S_{ij}|=|T_{ij}|$ and bijections $\beta_{ij}$ without common edges define such a pair. Hence $\sum_{G\in\regs_k}\Col(G)^2$ is the number of such data. Without the condition on common edges, their number is
\begin{equation}\label{eq:Ik}
 I_k=\sum_{\substack{(\phi,\psi)\\|S_{ij}|=|T_{ij}|}}\ \prod_{i,j}m_{ij}!=\E|\per\mathbf Z|^{2n},
\end{equation}
where $\mathbf Z$ is a $k\times k$ matrix of independent standard complex Gaussian variables; indeed $\E\prod\mathbf Z_{ij}^{m_{ij}}\overline{\mathbf Z_{ij}}^{m'_{ij}}$ is $\prod m_{ij}!$ if $m=m'$ and $0$ otherwise.

\begin{lemma}\label{lem:cells}
Let $\beta_a\colon S_a\to T_a$ be independent uniform bijections, for at most $k^2$ indices $a$, with $|S_a|=|T_a|=m_a\ge m_*$ and $k^2=o(m_*)$. The probability that no edge belongs to two of them is at most
\[
 \exp\Bigl\{-\Bigl(1-\frac{Ck^2}{m_*}\Bigr)\sum_{a<c}\frac{|S_a\cap S_c|\,|T_a\cap T_c|}{m_am_c}\Bigr\}.
\]
\end{lemma}
\begin{proof}
Exclude one after the other the events $\{e\in\beta_a\cap\beta_c\}$, $e\in(S_a\cap S_c)\times(T_a\cap T_c)$. It suffices to show that, given the previous exclusions, the next event has probability at least $(1-Ck^2/m_*)/(m_am_c)$. Given these exclusions and all the bijections except $\beta_{a'}$, the bijection $\beta_{a'}$ is uniform among those which avoid a graph of maximum degree at most $k^2$. By Lemma~\ref{lem:avoid}(a) each edge belongs to it with probability $O(1/m_*)$, and with probability at least $(1-Ck^2/m_*)/m_{a'}$ if it is allowed. The edge $e$ is forbidden to $\beta_c$ only if it is in another $\beta_{a'}$ for which the event $\{e\in\beta_{a'}\cap\beta_c\}$ has been excluded, and this has probability $O(k^2/m_*)$. So $e\in\beta_c$ has probability at least $(1-Ck^2/m_*)/m_c$. Condition also on $e\in\beta_c$. Since the event under consideration has not been excluded yet, $\beta_c$ does not forbid $e$ to $\beta_a$; and for $a'\ne a,c$ the probability that $e\in\beta_{a'}$ is still $O(1/m_*)$. The same argument gives the factor $(1-Ck^2/m_*)/m_a$.
\end{proof}

\subsection{The Gaussian integral}
The size of $I_k$ is given by the next proposition, which is proved in Appendix~\ref{app:gauss} by separating the moduli and the arguments of the entries of $\mathbf Z$.
\begin{proposition}\label{prop:Ik}
Uniformly for $3\le k\le2b$, $I_k\le(1+O(n^{-1/10}))\,\main_k$, where
\[
 \main_k=(k!)^{2n}\Bigl(\frac n{\e k}\Bigr)^{nk}(2\pi n)^{k-1/2}k^{-1/2}\Bigl(1-\frac1{(k-1)^2}\Bigr)^{-(k-1)^2/2}.
\]
Moreover the terms of \eqref{eq:Ik} for which one of the following conditions fails add up to at most $\e^{-n^{1/10}}\main_k$: for all $i\ne i'$ and $j\ne j'$,
\begin{equation}\label{eq:typical}
 m_{ij}=\frac nk\bigl(1+O(n^{-\frac1{10}})\bigr),\qquad |S_{ij}\cap S_{i'j'}|\ \text{ and }\ |T_{ij}\cap T_{i'j'}|\ \text{ are }\ \frac n{k(k-1)}\bigl(1+O(n^{-\frac1{10}})\bigr).
\end{equation}
\end{proposition}

\subsection{Proof of Proposition~\ref{prop:block}}
When \eqref{eq:typical} holds, there are $\frac12k^2(k-1)^2$ pairs of cells which can meet, and each contributes $(1+O(n^{-1/10}))(k-1)^{-2}$ to the sum in Lemma~\ref{lem:cells}, where $m_*\ge n/(2k)$. So the probability in that lemma is at most $\exp(-\frac{k^2}2+O(k^2n^{-1/10}+k^5/n))=(1+O(n^{-1/20}))\e^{-k^2/2}$. The exceptional terms, at most $\e^{-n^{1/10}}\main_k$, are negligible even compared with $n^{-1}\e^{-k^2/2}\main_k$. Hence $\sum_G\Col(G)^2\le(1+O(n^{-1/20}))\,\e^{-k^2/2}\main_k$. With Lemma~\ref{lem:smallcounts} and Proposition~\ref{prop:sparse},
\begin{align*}
 \E_kf_k^2&=\frac{\Nreg_k\sum_G\Col(G)^2}{(\Nreg_kP_k)^2}\le(1+O(n^{-1/20}))\,\frac{(nk)!}{(k!)^{2n}}\cdot\frac{\main_k}{(n!)^{2k}}\,\e^{-\frac{(k-1)^2}2-\frac{k^2}2+k(k-1)}\\
 &=(1+O(n^{-1/20}))\,\e^{-1/2}\Bigl(1-\frac1{(k-1)^2}\Bigr)^{-(k-1)^2/2},
\end{align*}
by Stirling's formula in the form $(nk)!=(1+O(\frac1n))(\frac{nk}\e)^{nk}\sqrt{2\pi nk}$ and $(n!)^{2k}=(1+O(\frac kn))(\frac n\e)^{2nk}(2\pi n)^k$. The logarithm of the last expression is $O(k^{-2})+O(n^{-1/20})$. As $\E_kf_k=1+O(k^3/n)$, the first assertion follows. For $k=b$, $b^{-2}\ge n^{-1/100}$ is the largest error.\qed

\section{Centred moments of a random regular graph}\label{sec:moments}

Sections~\ref{sec:moments} to~\ref{sec:conc} prove that the number of perfect matchings of a random regular graph is concentrated. Everything rests on the next estimate. For an edge $e$ of $K_{n,n}$ let $a_e=\ind_{\{e\in G\}}-p$, for a set $H$ of edges let $a_H=\prod_{e\in H}a_e$, with $a_\varnothing=1$, and put $p_*=\min(p,q)$, $j_*=\min(j,n-j)$.

\begin{proposition}\label{prop:moments}
For every $k$ there is $C$ such that for all $n$, all $1\le j\le n-1$ and every set $H$ of at most $k$ edges,
\begin{equation}\label{eq:moment}
 |\E_j\,a_H|\le C\,p_*^{|H|}\,j_*^{-\lceil |H|/2\rceil}.
\end{equation}
\end{proposition}

If the edges were independent, the left side would be $0$. In a regular graph one loses a factor of order $1/j$ for every two edges. The proof gains these factors one at a time. Exchanging two edges rewrites the moment of $H$ as that of a set in which one edge of $H$ is replaced by a path with three edges, up to error terms which are small because the rows and columns of the centred adjacency matrix sum to zero. A long enough path then makes the moment negligible. The details are in Appendix~\ref{app:moments}.

\subsection{A crude bound and a bound for the norm}

\begin{lemma}\label{lem:crudeincl}
If $F$ is a set of at most $n/16$ edges then $\mu_j(F\subset G)\le(8p)^{|F|}$, and consequently $\E_j|a_F|\le(9p)^{|F|}$.
\end{lemma}
\begin{proof}
If $8p>1$ there is nothing to prove; let $j\le n/8$. Let $E$ be a set of edges, $uv\notin E$ with $u\in V_1$, and $U$ the set of ends of the edges of $E\cup\{uv\}$, with $|U|\le n/8$. If $G\supset E\cup\{uv\}$, at least $nj-j|U|-2j^2\ge nj/2$ edges $xy$ of $G$ satisfy $x\in V_1\setminus(U\cup N_G(v))$ and $y\in V_2\setminus(U\cup N_G(u))$. Replacing $uv,xy$ by $uy,xv$ gives a $j$-regular graph $G'\supset E$, which arises at most $j^2$ times, since $y\in N_{G'}(u)$ and $x\in N_{G'}(v)$. Hence $\mu_j(E\cup\{uv\}\subset G)\le2p\,\mu_j(E\subset G)$. Induction gives the first claim. For the second use $|a_e|\le\ind_{\{e\in G\}}+p$ and expand.
\end{proof}

Let $A$ be the $n\times n$ adjacency matrix of $G$, with rows indexed by $V_1$ and columns by $V_2$, let $\J$ be the $n\times n$ matrix with all entries $1$, and $\mathbf V=A-p\J$.

\begin{lemma}\label{lem:hoeffding}
For $\lambda>0$, $\mu_j(\|\mathbf V\|_{\op}>\lambda)\le\exp(Cn\log n-\lambda^2/2)$.
\end{lemma}
\begin{proof}
Let $\mathbb P$ be the law of the random bipartite graph with independent edges of probability $p$. All $j$-regular graphs have $nj$ edges, so $\mu_j$ is $\mathbb P$ conditioned on $j$-regularity. Under $\mathbb P$ the degrees of the vertices of $V_2$ are independent binomial variables with mode $pn=j$, so with probability at least $(n+1)^{-n}$ they are all equal to $j$. Given this event the graph is uniform among the graphs with these degrees in $V_2$, and there are at most $(n+1)^n$ sequences of degrees in $V_1$. The regular one is carried by the largest number of graphs. Indeed, let $u,u'\in V_1$ have degrees $g_u\ge g_{u'}+2$, and fix all edges except those which join $u$ or $u'$ to the set $S$ of vertices adjacent to exactly one of them. The number of graphs with these data and these degrees is $\binom{|S|}h$, where $h$ is the number of neighbours of $u$ in $S$ and $2h-|S|=g_u-g_{u'}\ge2$. Passing to $g_u-1$, $g_{u'}+1$ gives $\binom{|S|}{h-1}$, which is not smaller, and the degrees in $V_2$ do not change. Such moves lead to the regular sequence. Hence $\mathbb P(G\text{ is }j\text{-regular})\ge(n+1)^{-2n}$.

The unit sphere of $\mathbb R^n$ has a $\frac14$-net with at most $9^n$ points, and $\|\mathbf V\|_{\op}\le2\max|x^{\T}\mathbf Vy|$ over pairs of points of the net. Here $x^\T\mathbf Vy=\sum_{u,v}x_uy_v(\ind_{\{uv\in G\}}-p)$ and $\sum_{u,v}(x_uy_v)^2=1$, so Hoeffding's inequality gives $\mathbb P(|x^{\T}\mathbf Vy|>\lambda/2)\le2\e^{-\lambda^2/2}$.
\end{proof}

\subsection{Repeated edges}

\begin{lemma}\label{lem:repeated}
Consider a product of a bounded number of factors $a_e$ in which $m$ distinct edges occur, $u$ of them exactly once. Its expectation under $\mu_j$, $1\le j\le n-1$, is at most $Cp_*^{m}j_*^{-\lceil u/2\rceil}$ in absolute value.
\end{lemma}
\begin{proof}
Let first $p\le\frac12$. For $i\ge2$ we have $a_e^i=c_ia_e+c'_i$ with $|c_i|\le1$ and $|c'_i|\le p$, by induction from $a_e^2=(q-p)a_e+pq$. Expand the powers. In each resulting term the surviving edges form a set containing the $u$ single ones, and each missing edge is compensated by a factor $c'_i$. Apply Proposition~\ref{prop:moments}. For $p>\frac12$ take complements.
\end{proof}

\section{Inclusion probabilities and the norm bound}\label{sec:norm}

\begin{lemma}\label{lem:incprob}
Let $F$ be a fixed graph with $e$ edges and $\varkappa$ pairs of adjacent edges, embedded in $K_{n,n}$. Uniformly for $1\le j\le n$,
\begin{equation}\label{eq:incprob}
 \mu_j(F\subset G)=p^{e}\Bigl\{1-\varkappa\Bigl(\frac1j-\frac1n\Bigr)+O(j^{-2})\Bigr\}.
\end{equation}
\end{lemma}
\begin{proof}
For $j=n$ both sides are $1$. Expand $\mu_j(F\subset G)=\E_j\prod_{f\in F}(p+a_f)=\sum_{S\subset F}p^{e-|S|}\E_ja_S$, where $\E_ja_f=0$. For two edges the value is exact. Since the rows and columns of $\mathbf V$ sum to zero, $\E_j[a_fa_g]=-pq/(n-1)$ for adjacent $f\ne g$, and then $\E_j[a_fa_g]=pq/(n-1)^2$ for disjoint $f,g$. As $\frac q{pn}=\frac1j-\frac1n$, an adjacent pair contributes $-(\frac1j-\frac1n)+O(j^{-2})$ to $\mu_j(F\subset G)/p^e$, and a disjoint pair $O(j^{-2})$. For $|S|\ge3$ use \eqref{eq:moment}. If $p\le\frac12$ it gives $|\E_ja_S|/p^{|S|}\le Cj^{-2}$. If $p>\frac12$ then $p_*/p\le2(n-j)/n$ and $j_*=n-j$, and we obtain $O((n-j)^{\lfloor|S|/2\rfloor}n^{-|S|})=O(n^{-2})$.
\end{proof}

For $H\in\regs_j$, with adjacency matrix $A_H$, let $Y_H=\frac1pA_H-\J$ and $B_H=\frac1nY_H$; the index is omitted when the graph is clear. The rows and columns of $Y_H$ sum to zero, and $\|B_H\|_{\op}=\|\mathbf V\|_{\op}/j$. We say that $H$ satisfies the \emph{norm bound} if
\begin{equation}\label{eq:norm}
 \|B_H\|_{\op}\le j^{-1/3}.
\end{equation}
For a fixed Latin square $\Lat$ let $\Lat_j$ be the union of a uniformly random set of $j$ of its $n$ rows. This random $j$-regular graph is studied in Section~\ref{sec:entropy}.

\begin{lemma}\label{lem:norm}
Let $c>0$ and $K$ be fixed. Uniformly for $j\ge b/2$, $\mu_j\bigl(\|B_G\|_{\op}>c\,j^{-1/3}\bigr)=O(n^{-K})$, and for $\Lat_j$ in place of $G$ the same bound holds, uniformly in $\Lat$.
\end{lemma}
\begin{proof}
It suffices to show that $\E\tr(\mathbf V\mathbf V^{\T})^k\le C_kn^2j^k$ for every fixed $k$, since Markov's inequality then bounds the probability by $C'n^2j^{-k/3}$, and $k$ is arbitrary.

\emph{For $\mu_j$} we show the stronger bound $\E_j\tr(\mathbf V\mathbf V^{\T})^k\le Cnj_*^k$ for $1\le j\le n-1$. Taking complements, let $p\le\frac12$. The trace is a sum over closed walks of length $2k$ in $K_{n,n}$. Let a walk have $v$ distinct vertices and $m$ distinct edges, $u$ of them used once; then $v\le m+1$ and $2m-u\le 2k$. By Lemma~\ref{lem:repeated} its term is at most $Cp^mj^{-u/2}$, and there are $O(n^v)$ walks of a given shape. Since $np=j$, the walks of this shape contribute $O(n^{m+1}p^mj^{-u/2})=O(nj^{m-u/2})=O(nj^k)$.

\emph{For $\Lat_j$}, let $\Pi_i$ be the permutation matrix of the row $i$ of $\Lat$; then $\sum_i\Pi_i=\J$. Choose each row independently with probability $p$, with indicators $\xi_i$, and let $\mathbf V=\sum_i(\xi_i-p)\Pi_i$. In the expansion of $\E\tr(\mathbf V\mathbf V^{\T})^k$, a word of $2k$ rows contributes only if each row in it occurs at least twice, and then at most $np^{\sigma}$ in absolute value, $\sigma\le k$ being the number of distinct rows. As there are at most $C_kn^{\sigma}$ such words, the total is at most $C_knj^k$. Conditioning on exactly $j$ rows costs a factor at most $n+1$, since $j=pn$ is the mode of the binomial law. (This conditioning argument is used in the proof of \cite[Lemma~2.1]{Mira}.)
\end{proof}

\section{A polynomial and its zero-free disc}\label{sec:polynomial}

The number of perfect matchings of a regular graph is the value at $1$ of a polynomial whose logarithm is, up to a negligible error, the sum of a bounded number of its Taylor coefficients. These are combinations of counts of small subgraphs. This section makes this precise.

\subsection{The polynomial}
Let $H\in\regs_j$, $Y=Y_H$ and $B=B_H$. Let $\sigma$ be a uniformly random bijection from $V_1$ to $V_2$ and
\[
 W_H(z)=\E_\sigma\prod_{x\in V_1}\bigl(1+zY_{x\sigma(x)}\bigr).
\]
Then $W_H(0)=1$ and $W_H(1)=Z(H)/(n!\,p^n)$. Let also $R_B(z)=\sum_S\prod_{e\in S}zB_e$, the sum over all sets $S$ of disjoint edges of $K_{n,n}$, the empty set included. We write $[z^i]f$ for the coefficient of $z^i$ in $f$, and $(n)_i=n(n-1)\cdots(n-i+1)$.

The next lemma expresses $W_H$ through $R_B$ and a Gamma variable. The same representation is used in \cite[Appendix~A]{Mira}.

\begin{lemma}[{\cite[Lemma~3.4]{DW}}]\label{lem:gamma}
Let $\mathbf g$ have the Gamma law with shape $n+1$ and rate $n$. Then $W_H(z)=\E\,R_B(z/\mathbf g)$, in the sense that $[z^i]W_H=\E[\mathbf g^{-i}]\,[z^i]R_B$ for $0\le i\le n$, and $\E\mathbf g^{-i}=n^i/(n)_i\le\e^i$.
\end{lemma}
\begin{proof}
A set of $i$ disjoint edges is contained in $\sigma$ with probability $1/(n)_i$, so $[z^i]W_H=\frac{n^i}{(n)_i}[z^i]R_B$, while $\E\mathbf g^{-i}=n^i\,\Gamma(n+1-i)/\Gamma(n+1)$. The last inequality follows from $-\sum_{l<i}\log(1-\frac ln)\le i$.
\end{proof}

\subsection{Sets of disjoint edges with small weights}\label{ss:gas}
The next proposition is a general fact on symmetric matrices. It is \cite[Lemmas~7.2 and~7.3]{OF}, in a slightly more general form. The proof follows \cite[Appendix~A]{Mira}; we give it in full in Appendix~\ref{app:disc}, because everything else depends on it. The Gaussian identity \eqref{eq:wick} used there is due to Divoux and Wang \cite[Lemma~3.5 and proof of Proposition~3.8]{DW}. The interpolation formula \eqref{eq:tree} is a classical tool of cluster expansions, see Abdesselam and Rivasseau \cite{AR}. The statements of this section are purely asymptotic: with the constants chosen here they become effective only for extremely large $n$, since they need for instance that $b^{10^{-5}}$ be large.

\begin{proposition}\label{prop:disc}
Let $\eta=10^{-5}$. Let $\mathfrak B$ be a real symmetric $N\times N$ matrix with zero diagonal, whose rows sum to zero and have absolute sums at most $2$, and suppose that $\|\mathfrak B\|_{\op}\le2D^{-1/3}$ for some $D\ge\frac12N^{1/200}$. Let $R(z)=\sum_S\prod_{e\in S}z\mathfrak B_e$, the sum over all sets $S$ of disjoint edges of the complete graph on $\{1,\dots,N\}$. If $N$ is large, then for $|z|\le D^{2\eta}$ we have $R(z)\ne0$, and $\log R(z)=o(N)$ for the branch vanishing at $z=0$, uniformly in $z$ and $\mathfrak B$.
\end{proposition}

\subsection{Perfect matchings}

\begin{lemma}\label{lem:zero}
Let $L$ be a fixed integer with $\eta(L+1)>1200$. For $n$ large, $j\ge b$ and every $H\in\regs_j$ with $\|B_H\|_{\op}\le 2j^{-1/3}$, $W_H$ has no zero on $|z|\le j^{\eta}$ and $\log W_H(z)=O(n)$ there, for the branch vanishing at $0$. Consequently
\begin{equation}\label{eq:finite}
 \log W_H(1)=\Lambda_H+O(n^{-4}),\qquad \Lambda_H:=\sum_{i=1}^{L}[z^i]\log W_H .
\end{equation}
\end{lemma}
\begin{proof}
The matrix $\mathfrak B=\left(\begin{smallmatrix}0&B\\B^{\T}&0\end{smallmatrix}\right)$, of size $N=2n$, satisfies the hypotheses of Proposition~\ref{prop:disc} with $D=j$: its rows sum to zero, the absolute row sums are $2(n-j)/n$, its norm is that of $B$, and $j\ge b\ge\frac12(2n)^{1/200}$. The corresponding function $R$ is $R_B$. So $R_B(z)\ne0$ and $\log R_B(z)=o(n)$ for $|z|\le j^{2\eta}$. Let $|z|\le j^\eta$.

\emph{The part of $\E R_B(z/\mathbf g)$ with $|\mathbf g-1|\ge\frac14$ is exponentially small.} By Cauchy's estimate $|[z^i]R_B|\le\e^{o(n)}j^{-2\eta i}$. For $i\le n/32$ the law of $\mathbf g$ weighted by $\mathbf g^{-i}$ is the Gamma law with shape $n+1-i$ and rate $n$, whose mean is between $\frac{31}{32}$ and $1+\frac1n$; it puts an exponentially small mass on $|\mathbf g-1|\ge\frac14$. For $i>n/32$ the factor $\e^{i}j^{-\eta i}$ suffices.

\emph{The central part.} Up to a factor independent of $z$ it is $\int_{3/4}^{5/4}\e^{n\Phi_z(x)}\dif x$, where
\[
 \Phi_z(x)=\log x-x+1+\frac1n\log R_B(z/x).
\]
For complex $x$ with $|x-1|\le\frac12$ we have $|z/x|\le2j^\eta\le j^{2\eta}$, and the last term is $o(1)$ uniformly; its derivatives are $o(1)$ for $|x-1|\le0.3$. By Rouch\'e's theorem there is a unique critical point $x_z=1+o(1)$, analytic in $z$. Shift the segment of integration to $x_z+[-\frac14,\frac14]$; the two connecting pieces are exponentially small. On the new segment $\Re\Phi_z''$ is at most a negative constant, so by Laplace's method the integral is
\[
 (1+o(1))\,\e^{n\Phi_z(x_z)}\Bigl(\frac{2\pi}{-n\Phi_z''(x_z)}\Bigr)^{1/2},\qquad\Phi_z(x_z)=o(1).
\]
Hence the exponentially small parts are negligible. Divide by the same expression at $z=0$, where $W_H(0)=1$: $W_H(z)\ne0$ and $\log W_H(z)=o(n)$ on $|z|\le j^\eta$. By Cauchy's estimate $|[z^i]\log W_H|\le Cnj^{-\eta i}$, and these numbers add up to $O(nj^{-1200})=O(n^{-4})$ over $i>L$, since $j\ge b$.
\end{proof}

\subsection{Shape of the Taylor coefficients}

\begin{lemma}\label{lem:invcumulant}
For fixed $\chi$ and bounded integers $k_1,\dots,k_\chi\ge1$, the joint cumulant of $\mathbf g^{-k_1},\dots,\mathbf g^{-k_\chi}$ is $O(n^{1-\chi})$.
\end{lemma}
\begin{proof}
For $\chi=1$ the cumulant is $\E\mathbf g^{-k_1}=O(1)$. Let $\chi\ge2$. For bounded $m$,
\[
 \log\E\mathbf g^{-m}=-\sum_{i<m}\log\Bigl(1-\frac in\Bigr)=\sum_{\nu\ge1}n^{-\nu}p_\nu(m),\qquad p_\nu(m)=\frac1\nu\sum_{i<m}i^\nu ,
\]
where $p_\nu$ is a polynomial of degree $\nu+1$ without constant term. For a set $S\subset\{1,\dots,\chi\}$ take $m=\sum_{s\in S}k_s$, and group the monomials of $p_\nu(\sum_{s\in S}k_s)$ according to the set $U$ of the variables $k_s$ which they involve. This gives $\log\E\prod_{s\in S}\mathbf g^{-k_s}=\sum_{\emptyset\ne U\subset S}\psi(U)$, where $\psi(U)$ does not depend on $S$, and has a term in $n^{-\nu}$ only if $|U|\le\nu+1$. So $\psi(U)=O(n^{-\max(1,|U|-1)})$, and $\phi=\e^\psi-1$ has the same order. As $\E\prod_{s\in S}\mathbf g^{-k_s}=\prod_{U\subset S}(1+\phi(U))$, the joint cumulant of all $\chi$ variables is the sum of the products $\prod\phi(U)$ over the families of sets $U$ which cover $\{1,\dots,\chi\}$ and form a connected hypergraph. Such a family satisfies $\sum_U(|U|-1)\ge\chi-1$.
\end{proof}

For graphs $F,H$ with two sides let $\inj(F,H)$ be the number of injective maps from the vertices of $F$ to those of $H$ which preserve the sides and send edges to edges.

\begin{lemma}\label{lem:shape}
There are finitely many graphs $F_i$, $i\in\mathcal I$, not depending on $n$ or $j$, each with a cycle, such that for every $H\in\regs_j$, $1\le j\le n$,
\[
 \Lambda_H=c_0+\sum_{i\in\mathcal I}c_i\inj(F_i,H),
\]
where $c_0$ and the $c_i$ depend only on $n$ and $j$. If $F_i$ has $v$ vertices, $e$ edges and $\chi$ components (isolated vertices included), then
\begin{equation}\label{eq:tpl}
 |c_i|\le Cn^{1-\chi}j^{-e}\qquad\text{and}\qquad v+1\le e+\chi .
\end{equation}
Moreover $|c_0|\le Cn$, and $|\Lambda_H|\le Cn$ for all $H\in\regs_j$.
\end{lemma}
\begin{proof}
We have $[z^i]R_B=\frac1{i!}\sum\prod_{l\le i}B_{x_ly_l}$, over distinct $x_1,\dots,x_i\in V_1$ and distinct $y_1,\dots,y_i\in V_2$. The two conditions can be removed by M\"obius inversion over a pair of partitions of $\{1,\dots,i\}$, with the multiplier $\prod_U(-1)^{|U|-1}(|U|-1)!$ over their blocks. This expresses $[z^i]R_B$ through bipartite multigraphs $F$, whose vertices are the blocks and whose edges are the $i$ pairs $x_ly_l$, and the sums $\homm(F,B)$ of $\prod_{uv\in F}B_{\varphi(u)\varphi(v)}$ over all maps $\varphi$ which preserve the sides. A vertex of degree one gives zero, since the rows and columns of $B$ sum to zero. The weights and multipliers factorise over the components, so $\ell_i=[z^i]\log R_B$ is the sum of the connected terms. By Lemma~\ref{lem:gamma}, $W_H(z)=\E\exp(\sum_i\ell_iz^i\mathbf g^{-i})$ up to the order $n$. Hence $[z^i]\log W_H$ is a combination of products $\ell_{k_1}\cdots\ell_{k_\chi}$ with $\sum k_s=i$, with the joint cumulants of $\mathbf g^{-k_1},\dots,\mathbf g^{-k_\chi}$ as coefficients. By Lemma~\ref{lem:invcumulant} it is a fixed finite combination of numbers $\homm(F,B)$, where the components of $F$ have minimum degree at least two; if there are $\chi_0$ of them, the coefficient is $O(n^{1-\chi_0})$ and does not depend on $H$.

In $\homm(F,B)$ write $B_{xy}=\frac1j(A_H)_{xy}-\frac1n$, expand, and split according to which vertices of $F$ have equal images. We obtain a combination of numbers $\inj(F',H)$ of simple graphs $F'$, formed by the edges which received $A_H$ after identifying the vertices with equal images and suppressing repeated edges. If $\mu$ edges received the constant and $m$ edges the matrix $A_H$, and $F'$ has $\chi$ components, $v$ vertices and $e$ edges, then the coefficient is $O(n^{1-\chi_0-\mu}j^{-m})$, and $\chi\le\chi_0+\mu$, $e\le m$. So it is $O(n^{1-\chi}j^{-e})$.

If $F'$ is a forest, $\inj(F',H)$ is the number $n^\chi j^e$ of all homomorphisms, which is the same for every $H\in\regs_j$, minus the numbers $\inj$ of the proper quotients of $F'$. These have fewer vertices, no more components and no more edges, so the bound on the coefficient is preserved. By induction on the number of vertices we may assume that $F'$ has a cycle, the constants being collected in $c_0$; they are $O(n^{1-\chi}j^{-e}\cdot n^\chi j^e)=O(n)$. If $F'$ has a cycle, $v-e\le\chi-1$, and $|c_i|\inj(F_i,H)=O(n^{1-\chi}j^{-e}\cdot n^{\chi}j^{v-\chi})=O(n)$.
\end{proof}

\section{Concentration of the number of perfect matchings}\label{sec:conc}

\subsection{The variance of the subgraph counts}

\begin{proposition}\label{prop:countvar}
Let $F$ be a graph with $v$ vertices, $e$ edges, $\chi$ components and $v+1\le e+\chi$, and let $|c|\le C_1n^{1-\chi}j^{-e}$. Then $\Var_{\mu_j}(c\,\inj(F,G))\le Cj^{-3}$ for $1\le j\le n-1$. Consequently $\Var_{\mu_j}\Lambda_G\le Cj^{-3}$.
\end{proposition}

The last statement follows from Lemma~\ref{lem:shape}. For a set $T$ of edges on the vertex set of $F$ let $S_T=\sum_{\varphi}\prod_{f\in T}a_{\varphi f}$, the sum over the injective maps $\varphi$ from the vertices of $F$ to those of $K_{n,n}$ which preserve the sides. Say that $T$ has \emph{excess at most $k$} if $|S|\le|V(S)|+k$ for all $S\subset T$, where $V(S)$ is the set of ends of the edges of $S$.

\begin{lemma}\label{lem:centredcount}
Let $1\le j\le n-1$. If $v$ and $t=|T|$ are bounded and $T$ has excess at most $k\ge0$, then $\Var S_T\le Cn^{2v+k}p^{2t}j^{-3}$.
\end{lemma}
\begin{proof}
If $t\le2$, then $S_T$ is the same number for all $G\in\regs_j$, and its variance is $0$. This is clear for $t=0$, and for $t=1$ it holds because $\sum_ea_e=0$. For $t=2$, $S_T$ is a multiple of the sum of $a_ea_{e'}$ over the ordered pairs of distinct edges of $K_{n,n}$ which meet in $V_1$, or which meet in $V_2$, or which are disjoint. As the rows and columns of $\mathbf V$ sum to zero, these three sums are $-\Sigma$, $-\Sigma$ and $\Sigma$, where $\Sigma=\sum_ea_e^2=n^2pq$.

Let $t\ge3$. Expand $\E_jS_T^2$ over pairs $\varphi,\varphi'$. Let the two images of $T$ have $\sigma$ common edges and the two images of the vertices $w$ common vertices. By Lemma~\ref{lem:repeated} the expectation is at most $Cp_*^{2t-\sigma}j_*^{-(t-\sigma)}\le Cp^{2t-\sigma}j^{-(t-\sigma)}$; for $p>\frac12$ use $(1-p)/(n-j)=1/n=p/j$. There are $O(n^{2v-w})$ such pairs. Since $1/p=n/j$, their total is $O(n^{2v+\sigma-w}p^{2t}j^{-t})$. Finally $\sigma-w\le k$, because the common edges span at most $w$ vertices, and $j^{-t}\le j^{-3}$.
\end{proof}

\begin{proof}[Proof of Proposition~\ref{prop:countvar}]
We have $\inj(F,G)=\sum_{T\subset F}p^{e-|T|}S_T$. Every $T\subset F$ has excess at most $k=e+\chi-1-v\ge0$: for a nonempty $S\subset T$ the number $|S|-|V(S)|$ is the cyclomatic number of $S$ minus its number of components, so at most $(e-v+\chi)-1$. Hence
\[
 \Var\bigl(c\,p^{e-|T|}S_T\bigr)\le Cn^{2-2\chi}j^{-2e}p^{2e}n^{2v+k}j^{-3}=C\,n^{1-\chi+v-e}j^{-3}\le Cj^{-3}.\qedhere
\]
\end{proof}

\subsection{The main estimate}

\begin{proposition}\label{prop:conc}
Uniformly for $b\le j\le n$,
\begin{equation}\label{eq:conc}
 \E_j\Bigl|\frac Z{z_j}-1\Bigr|\le C\bigl(j^{-3/2}+n^{-2}\bigr).
\end{equation}
If moreover $4j\ge n$, then $\E_j(Z/z_j-1)^2\le Cn^{-3}$.
\end{proposition}

So the sum of the left side of \eqref{eq:conc} over $b\le j\le n$ tends to $0$. For the proof put $\bar\Lambda_j=\E_j\Lambda_G$ and $\Delta=\Delta(G)=\Lambda_G-\bar\Lambda_j$.

\begin{proof}[Dense degrees: $4j\ge n$]
For $j=n$ there is nothing to prove. By \eqref{eq:tpl}, $|c_i|\inj(F_i,G)\le Cn^{1-\chi}j^{-e}\cdot n^\chi j^{v-\chi}\le Cn/j\le4C$ for every $G\in\regs_j$, so $\Delta$ is bounded on \emph{all} of $\regs_j$. Put $\Upsilon=Z/(n!\,p^n\e^{\bar\Lambda_j})$. If $\|\mathbf V\|_{\op}\le\frac12j^{2/3}$, then $\|B\|_{\op}\le\frac12j^{-1/3}$ and Lemma~\ref{lem:zero} gives $\Upsilon=\exp(\Delta+O(n^{-4}))$, whence $|\Upsilon-1-\Delta|\le C(\Delta^2+n^{-4})$. By Lemma~\ref{lem:hoeffding} the other graphs have probability at most $\exp(-cn^{4/3})$, while $\Upsilon\le p^{-n}\e^{-\bar\Lambda_j}\le\e^{Cn}$ always, so they are negligible. As $\E_j\Delta=0$ and $\E_j\Delta^2\le Cn^{-3}$ by Proposition~\ref{prop:countvar}, we get $\E_j\Upsilon=1+O(n^{-3})$ and $\E_j(\Upsilon-1)^2=O(n^{-3})$. Finally $Z/z_j=\Upsilon/\E_j\Upsilon$.
\end{proof}

\begin{proof}[Sparse degrees: $b\le j$ and $4j<n$]
Put $\alpha_j=z_j/(n!\,p^n\e^{\bar\Lambda_j})$ and $\xi=Z/z_j$. Since $\E_j\xi=1$ we have $\E_j|\xi-1|=2\E_j(1-\xi)^+$. Under the norm bound, $\log\xi=\Delta-\log\alpha_j+O(n^{-4})$. As $(1-\xi)^+\le\min(1,(-\log\xi)^+)$ and $(-\log\xi)^+\le|\Delta|+(\log\alpha_j)^++Cn^{-4}$, by Proposition~\ref{prop:countvar} and Lemma~\ref{lem:norm} it remains to prove
\begin{equation}\label{eq:alpha}
 \log\alpha_j\le C\bigl(j^{-3/2}+n^{-2}\bigr).
\end{equation}
Jensen's inequality only gives a bound in the other direction. Call $G\in\regs_j$ \emph{exceptional} if $\|B_G\|_{\op}>2j^{-1/3}$ or $|\Delta|>1$, and let $\nu=\E_j[Z\,\ind_{\{G\text{ exceptional}\}}]/z_j$. On the other graphs, by Lemma~\ref{lem:zero} and since $\e^x\le1+x+x^2$ for $|x|\le1$,
\[
 Z\le n!\,p^n\,\e^{\bar\Lambda_j+Cn^{-4}}(1+\Delta+\Delta^2).
\]
The last factor is positive for every $\Delta$, so we may average over all graphs: $(1-\nu)z_j\le n!\,p^n\e^{\bar\Lambda_j+Cn^{-4}}(1+\Var_{\mu_j}\Lambda_G)$. Hence, if $\nu\le\frac12$, $\log\alpha_j\le Cn^{-4}+Cj^{-3}+2\nu$. So it is enough to show that $\nu\le C(j^{-3/2}+n^{-2})$; then $\nu\le\frac12$ for $n$ large, because $j\ge b$.

\emph{Seeing $G$ through a perfect matching.} The map $(G,M)\mapsto(G'=G\setminus M,M)$ is a bijection from the pairs ($G\in\regs_j$, $M\subset G$) to the pairs ($G'\in\regs_{j-1}$, $M\subset G'^c$). Let $r(G')$ be the proportion of the perfect matchings $M$ of $G'^c$ for which $G'\cup M$ is exceptional. The graph $G'^c$ is uniform in $\regs_{n-j+1}$, and $n-j+1\ge\frac{3n}4$. By the Cauchy--Schwarz inequality, $0\le r\le1$ and the dense case,
\[
 \nu=\frac{\E_{j-1}[Z(G'^c)\,r(G')]}{\E_{j-1}Z(G'^c)}\le\Bigl(\frac{\E_{n-j+1}Z^2}{z_{n-j+1}^2}\Bigr)^{1/2}\bigl(\E_{j-1}r^2\bigr)^{1/2}\le\bigl(2\,\E_{j-1}r\bigr)^{1/2}.
\]
It remains to show that $\E_{j-1}r\le C(n^{-4}+j^{-3})$. Let $G=G'\cup M$, and let $\Pi$ be the matrix of $M$.

(i) \emph{Norm.} We have $Y_G=(1-\frac1j)Y_{G'}-\frac1j\J+\frac1p\Pi$. So if $\|B_{G'}\|_{\op}\le(j-1)^{-1/3}$ then $\|B_G\|_{\op}\le(1-\frac1j)(j-1)^{-1/3}+\frac2j\le2j^{-1/3}$. By Lemma~\ref{lem:norm} this fails with probability $O(n^{-4})$.

(ii) \emph{Counts.} We have $\inj(F_i,G)=\inj(F_i,G')+\new_i(G',M)$, where $\new_i$ counts the embeddings of $F_i$ into $G$ which use an edge of $M$. With the coefficients $c_i$ of degree $j$,
\[
 \Delta(G)=\Delta'(G')+\varsigma+\sum_{i\in\mathcal I}c_i\,\new_i,\qquad\Delta'=\sum_ic_i\bigl(\inj(F_i,G')-\E_{j-1}\inj(F_i,\cdot)\bigr),
\]
where $\varsigma=\sum_ic_i(\E_{j-1}-\E_j)\inj(F_i,\cdot)=O(1/j)$ by Lemma~\ref{lem:incprob} and \eqref{eq:tpl}. So $|\Delta(G)|>1$ forces $|\Delta'|>\frac13$ or $|c_i|\,\new_i>1/(3|\mathcal I|)$ for some $i$, and
\[
 \E_{j-1}r\le O(n^{-4})+9\,\E_{j-1}\Delta'^2+C\sum_ic_i^4\,\E_{j-1}\E_M\new_i^4,
\]
where $\E_M$ is the mean over the perfect matchings of $G'^c$. As $j^{-e}\le(j-1)^{-e}$, Proposition~\ref{prop:countvar} applies at the degree $j-1$, and the second term is $O(j^{-3})$. By \eqref{eq:tpl} and Lemma~\ref{lem:new} below, the last one is $O(j^{-4})$.
\end{proof}

\begin{lemma}\label{lem:matchprob}
Let $H\in\regs_D$ with $D\ge\frac{3n}4$, let $S$ be a bounded set of edges, and let $n$ be large. A uniform perfect matching of $H$ contains $S$ with probability at most $(4/n)^{|S|}$.
\end{lemma}
\begin{proof}
Add the edges one at a time. If $S\cup\{uv\}\subset M$, at least $n-2(n-D)-|S|-1\ge\frac n4$ edges $xy$ of $M\setminus(S\cup\{uv\})$ satisfy $uy,xv\in H$. Replace $uv,xy$ by $uy,xv$. The new matching contains $S$ and determines the old one.
\end{proof}

\begin{lemma}\label{lem:new}
Let $F$ be as in Proposition~\ref{prop:countvar} and $4j<n$. Then $\E_{j-1}\E_M\,\new^4\le Cj^{4(e-1)}n^{4(\chi-1)}$, where $\new$ counts the embeddings of $F$ into $G'\cup M$ which use an edge of $M$.
\end{lemma}
\begin{proof}
First, for a bounded set $\mathcal E$ of edges of $K_{n,n}$,
\begin{equation}\label{eq:weightsum}
 \sum_{\varphi}n^{-|\varphi F\setminus \mathcal E|}\le Cn^{\chi-1},
\end{equation}
the sum over the injective maps $\varphi$ of the vertices of $F$ which preserve the sides. Let $U$ be the set of vertices of $F$ which $\varphi$ sends outside the ends of $\mathcal E$. For a given $U$ there are $O(n^{|U|})$ maps, and $\varphi F\setminus\mathcal E$ contains the images of all edges of $F$ meeting $U$. There are at least $|U|+1-\chi$ of these: if $U$ is everything this is $e\ge v+1-\chi$; otherwise at most $\chi-1$ components lie inside $U$, and a component $\mathcal C$ has at least $|\mathcal C\cap U|$ edges meeting $U$ if it is not contained in $U$, and at least $|\mathcal C|-1$ if it is.

Now expand $\new^4$ over four embeddings $\varphi_1,\dots,\varphi_4$, and let $F^{\cup}=\bigcup_i\varphi_iF$. For a nonzero term, $S=F^{\cup}\cap M$ meets every $\varphi_iF$, and $F^{\cup}\setminus S\subset G'$. There are boundedly many possible sets $S$, and by Lemmas~\ref{lem:matchprob} and~\ref{lem:crudeincl}
\[
 \E\,\ind_{\{S\subset M,\ F^{\cup}\setminus S\subset G'\}}\le C n^{-|S|}\Bigl(\frac jn\Bigr)^{|F^{\cup}\setminus S|}=Cj^{|F^{\cup}\setminus S|}n^{-|F^{\cup}|}.
\]
Here $|F^{\cup}\setminus S|\le 4(e-1)$. Finally $\sum_{\varphi_1,\dots,\varphi_4}n^{-|F^{\cup}|}\le Cn^{4(\chi-1)}$, by applying \eqref{eq:weightsum} to one embedding after the other, with $\mathcal E$ the union of the previous images.
\end{proof}

\section{Typical paths, and two blocks of rows}\label{sec:paths}

For $0\le j\le n$ let $\Gamma_j=K_{n,n}\setminus(M_1\cup\dots\cup M_{n-j})$ be the graph which remains after $n-j$ rows; it is $j$-regular. For $1\le i\le n$ let $\delta_i=\frac12\E_i|Z/z_i-1|$. This is the total variation distance between $\mu_i$ and the law with density $Z/z_i$ with respect to $\mu_i$. By Proposition~\ref{prop:conc}, $\sum_{i\ge b}\delta_i\le Cb^{-1/2}$.

\subsection{Coupling of the degrees}
The next lemma is the thinning argument of \cite[Appendix~B]{Mira}, written as a coupling.

\begin{lemma}\label{lem:coupling}
Let $1\le k_0<k_1<n$. There are random graphs $H_j$ $(k_0\le j\le k_1)$, each with law exactly $\mu_j$, on the same probability space as graphs $\Gamma'_{k_1}=H_{k_1},\Gamma'_{k_1-1},\dots,\Gamma'_{k_0}$ obtained by removing successively uniform perfect matchings, such that
\[
 \PP(H_j\ne \Gamma'_j\text{ for some }j)\le\sum_{j=k_0}^{k_1-1}(\delta_{j+1}+\delta_{n-j}).
\]
\end{lemma}
\begin{proof}
Given $H_{j+1}\sim\mu_{j+1}$, couple it optimally with a graph $H^*$ whose law has density $Z/z_{j+1}$: they differ with probability $\delta_{j+1}$. Remove from $H^*$ a uniform perfect matching $M$. The pair $(H^*,M)$ is uniform among the pairs of a $(j+1)$-regular graph and a perfect matching in it, so by the bijection of Lemma~\ref{lem:inc} the law of $K=H^*\setminus M$ is $\mu_j$ biased by $Z(K^c)$. The distance from this law to $\mu_j$ is $\delta_{n-j}$, since the complement of a graph of law $\mu_j$ has law $\mu_{n-j}$. Couple $K$ optimally with $H_j\sim\mu_j$. All these choices use new randomness, independent of the past given $H_{j+1}$. For the construction, remove the same matching $M$ if $\Gamma'_{j+1}=H^*$, and otherwise an independent uniform perfect matching of $\Gamma'_{j+1}$; in both cases the matching removed is uniform given the past. If $\Gamma'_{j+1}=H_{j+1}=H^*$ then $\Gamma'_j=K$, which equals $H_j$ unless the second coupling fails. A union bound finishes the proof.
\end{proof}

\begin{proposition}\label{prop:typical}
With probability at least $1-Cb^{-1/4}$ under $\Qlaw$, $\displaystyle\ \sum_{j>b}\Bigl|\frac{Z(\Gamma_j)}{z_j}-1\Bigr|\le b^{-1/4}\ $ and $\ |f_b(\Gamma_b)-1|\le b^{-1/4}$.
\end{proposition}
\begin{proof}
For $j>n-b$, Lemma~\ref{lem:near} shows that the terms of the sum are $O((n-j+1)^2/n)$ for every history; they add up to $O(b^3/n)$. By Lemma~\ref{lem:smallcounts} the law of the first $b$ rows is within $O(b^3/n)$ of the uniform law on $\mathcal T_b$, for which their union has the density $\Col/\E_b\Col=f_b/\E_bf_b$ with respect to $\mu_b$. By Proposition~\ref{prop:block} this density is within $O(1/b)$ of $1$ in $L^1(\mu_b)$. So the law of $\Gamma_{n-b}$, the complement of the union, is within $O(1/b)$ of $\mu_{n-b}$. Couple $\Gamma_{n-b}$ with a graph $H_{n-b}$ of law $\mu_{n-b}$, and apply Lemma~\ref{lem:coupling} with $k_1=n-b$ and $k_0=b$. All the indices $j+1$ and $n-j$ are at least $b$, so with probability $1-O(b^{-1/2})$ we have $\Gamma_j=H_j$ for $b\le j\le n-b$. Since $H_j$ has law $\mu_j$,
\[
 \E\sum_{b<j\le n-b}\Bigl|\frac{Z(H_j)}{z_j}-1\Bigr|=\sum_{b<j\le n-b}2\delta_j\le Cb^{-1/2},
\]
and $\E|f_b(H_b)-1|\le C/b$ by Proposition~\ref{prop:block}. Conclude with Markov's inequality.
\end{proof}

\subsection{The lower bound for the number of Latin squares}
A given list of $n-b$ rows has probability $\prod_{j>b}Z(\Gamma_j)^{-1}$ under $\Qlaw$, and it can be completed to a Latin square in $\Col(\Gamma_b)=P_bf_b(\Gamma_b)$ ways. Since $P_n=P_b\prod_{j>b}z_j$,
\begin{equation}\label{eq:lower}
 \frac{L_n}{P_n}=\E_\Qlaw\Bigl[f_b(\Gamma_b)\prod_{j>b}\frac{Z(\Gamma_j)}{z_j}\Bigr]\ge1-Cb^{-1/4},
\end{equation}
because the integrand is nonnegative, and on the event of Proposition~\ref{prop:typical} it is at least $(1-b^{-1/4})^2$.

\subsection{Two early blocks}\label{ss:two}
Let $G^{(1)}$ and $G^{(2)}$ be the unions of the first $b$ rows and of the next $b$ rows. The idea of randomizing the position of a block of rows by relabelling both sides is that of \cite[Lemma~5.1]{Mira}, with a different proof.

\begin{lemma}\label{lem:pack}
Let $H,H'\in\regs_b$, and let $\sigma$ and $\sigma'$ be independent uniform permutations of $V_1$ and of $V_2$. The probability that $(\sigma,\sigma')$ maps no edge of $H'$ to an edge of $H$ is at most $\exp(-b^2+Cb^4/n)$, uniformly in $H$ and $H'$.
\end{lemma}

A permutation of one side only would not suffice. If $H=H'$ is a disjoint union of complete graphs $K_{b,b}$ and only $V_2$ is permuted, the probability is about $\e^{-b}$ and not $\e^{-b^2}$.

\begin{proof}
For an edge $e'=x'y'$ of $H'$ and an edge $e=xy$ of $H$ let $\mathcal E_{e',e}$ be the event that $\sigma(x')=x$ and $\sigma'(y')=y$. Exclude these $(nb)^2$ events one after the other. Let $\mathcal A$ be the set of pairs $(\sigma,\sigma')$ which avoid the events excluded so far, and let $\mathcal E_{e',e}$ be the next one. We show that
\begin{equation}\label{eq:pack}
 |\mathcal A\cap\mathcal E_{e',e}|\ge\frac{1-Cb^2/n}{n^2}\,|\mathcal A| ;
\end{equation}
then the probability in question is at most $\bigl(1-\frac{1-Cb^2/n}{n^2}\bigr)^{n^2b^2}$.

For $(\sigma,\sigma')\in\mathcal A$ let $u=\sigma^{-1}(x)$ and $w=\sigma'^{-1}(y)$. Exchange the images of $x'$ and $u$ under $\sigma$, and the images of $y'$ and $w$ under $\sigma'$. The new pair $(\tilde\sigma,\tilde\sigma')$ satisfies $\tilde\sigma(x')=x$, $\tilde\sigma(u)=\sigma(x')$, $\tilde\sigma'(y')=y$ and $\tilde\sigma'(w)=\sigma'(y')$. Together with $(u,w)$ it determines $(\sigma,\sigma')$, so each pair is obtained at most $n^2$ times. Hence it suffices to show that for $(\sigma,\sigma')$ uniform in $\mathcal A$ the new pair belongs to $\mathcal A$ with probability at least $1-Cb^2/n$.

Given $\sigma$, the permutation $\sigma'$ is uniform among those which avoid a graph of maximum degree at most $b^2$: the value $\bar y$ is forbidden at $y''$ only if $y''$ has a neighbour $x''$ in $H'$ such that $\sigma(x'')\bar y$ is an edge of $H$. So by Lemma~\ref{lem:avoid}(a) each event $\sigma'(y'')=\bar y$ has conditional probability at most $2/n$. In the same way, given $\sigma'$ each event $\sigma(x'')=\bar x$ has probability at most $2/n$. If the new pair is not in $\mathcal A$, there is an edge $x''y''$ of $H'$ which it maps to an edge of $H$, with $x''\in\{x',u\}$ or $y''\in\{y',w\}$, and $(x'',y'')\ne(x',y')$, since the event $\mathcal E_{e',e}$ has not been excluded.
\begin{itemize}
\item If $x''=x'$ and $y''\notin\{y',w\}$, then $\sigma'(y'')\in N_H(x)$ for some $y''\in N_{H'}(x')$. If $x''=u$ and $y''\notin\{y',w\}$, then $\sigma'(y'')\in N_H(\sigma(x'))$ for some $y''\in N_{H'}(u)$. Given $\sigma$, there are at most $b^2$ possibilities in each case, and the probability is at most $4b^2/n$. The cases $y''=y'$ and $y''=w$ with $x''\notin\{x',u\}$ are symmetric.
\item If $y''=w$ and $x''\in\{x',u\}$, then $w\in N_{H'}(x')\cup N_{H'}(u)$, that is $\sigma'(y'')=y$ for some $y''$ in a set of at most $2b$ vertices which depends only on $\sigma$. The probability is at most $4b/n$.
\item If $y''=y'$ and $x''=u\ne x'$, then $\sigma(x'')=x$ for some $x''\in N_{H'}(y')$. Given $\sigma'$, the probability is at most $2b/n$.\qedhere
\end{itemize}
\end{proof}

\begin{proposition}\label{prop:two}
$\E_{\Qlaw}f_b(G^{(1)})f_b(G^{(2)})\le1+C/b^2$.
\end{proposition}
\begin{proof}
For $x\in\mathcal T_b$ write $\cup x$ for the union of its elements. By Lemma~\ref{lem:smallcounts} with $k=2b$, the expectation is $(1+O(b^3/n))\,C_{2b}^{-1}\sum f_b(\cup x)f_b(\cup y)$, over the pairs $x,y\in\mathcal T_b$ such that $\cup x$ and $\cup y$ have no common edge. The set $\mathcal T_b$ and the function $f_b$ are invariant under relabellings. So we may apply a random relabelling to $y$, and by Lemma~\ref{lem:pack} the sum is at most
\[
 \e^{-b^2+O(b^4/n)}\sum_{x,y\in\mathcal T_b}f_b(\cup x)f_b(\cup y)=\e^{-b^2+O(b^4/n)}\,C_b^2\Bigl(\frac{\E_bf_b^2}{\E_bf_b}\Bigr)^2 .
\]
Indeed the union of a uniform element of $\mathcal T_b$ has the density $f_b/\E_bf_b$. By Proposition~\ref{prop:block} the last factor is $1+O(1/b^2)$, and by Lemma~\ref{lem:smallcounts} $C_b^2/C_{2b}=\exp(-b(b-1)+b(2b-1)+O(b^3/n))$.
\end{proof}

\section{Comparison of logarithms and proof of Theorem~\ref{thm:comparison}}\label{sec:entropy}

\subsection{The rows of a fixed Latin square}
The concentration under $\mu_j$ says nothing about the graph formed by $j$ rows of a \emph{given} Latin square. We now compare the two on average, at the level of logarithms. A \emph{cyclic word} is a sequence of letters $w=w_1\cdots w_m$ of even length $m\ge4$, in which cyclically consecutive letters are distinct. Let $\Lat$ be a Latin square. Assign to the distinct letters of $w$ distinct rows of $\Lat$, and count the sequences of distinct vertices $v_1,\dots,v_m$ with $v_1\in V_1$ such that $v_iv_{i+1}$ (indices mod $m$) belongs to the row of $w_i$. Let $X_w(\Lat)$ be the mean of this count over all assignments. Recall that $\Lat_j$ is the union of $j$ random rows of $\Lat$.

This is the subject of \cite[Section~2.2 and Lemma~2.1]{Mira}, and the next statement and its proof are close to those given there.

\begin{proposition}\label{prop:comp}
There are a finite set $\mathcal W$ of cyclic words in which every letter occurs at least twice, and a constant $C$, such that uniformly in $\Lat$
\[
 \sum_{j>b}\bigl(\E\log Z(\Lat_j)-\log z_j\bigr)\le\frac Cb\Bigl(1+\sum_{w\in\mathcal W}X_w(\Lat)\Bigr).
\]
\end{proposition}
\begin{proof}
\emph{Passing to polynomials.} By Lemma~\ref{lem:shape}, $|\Lambda_H|\le Cn$ for all $H\in\regs_j$. Let $\mathsf B$ be the event that $G$ satisfies the norm bound \eqref{eq:norm}. By Jensen's inequality $\log z_j\ge\log\E_j[Z\,\ind_{\mathsf B}]\ge\log\mu_j(\mathsf B)+\E_j[\log Z\,|\,\mathsf B]$. With Lemmas~\ref{lem:zero} and~\ref{lem:norm} this gives $\log(z_j/(n!\,p^n))\ge\E_j\Lambda_G-O(n^{-4})$. For $\Lat_j$ we have $1\le Z(\Lat_j)\le n!$, so $|\log(Z(\Lat_j)/(n!\,p^n))|=O(n\log n)$ when the norm bound fails, and otherwise this logarithm is $\Lambda_{\Lat_j}+O(n^{-4})$. By Lemma~\ref{lem:norm} again,
\[
 \E\log Z(\Lat_j)-\log z_j\le\sum_{i\in\mathcal I}c_i\bigl(\E\inj(F_i,\Lat_j)-\E_j\inj(F_i,G)\bigr)+O(n^{-4}).
\]

\emph{The effect of the rows.} Fix one of the $F_i$, call it $F$ and its coefficient $c$; let $v_1,v_2$ be the numbers of its vertices on the two sides, and $\varkappa$ the number of its pairs of adjacent edges. Put $(n)_F=(n)_{v_1}(n)_{v_2}$. By \eqref{eq:tpl}, $c\,(n)_Fp^e$ is bounded. For an embedding $\varphi$ of $F$ into $K_{n,n}$ let $\varpi$ be the partition of the edges of $F$ according to the row of $\Lat$ which contains their image, $s$ its number of classes and $m_2$ the number of pairs of edges in the same class; let $K_\varpi$ be the number of embeddings with the partition $\varpi$. Then $\PP(\varphi F\subset \Lat_j)=\theta_s$, where $\theta_i=(j)_i/(n)_i$. If $\varphi$ is uniformly random, two adjacent edges of $F$ never have images in the same row, and two edges without common vertex do with probability exactly $\frac1{n-1}$: given the image of the first one, the second one is uniform among the $(n-1)^2$ edges disjoint from it, of which $n-1$ are in its row. Write
\[
 \theta_s=\theta_e+m_2(\theta_{e-1}-\theta_e)+\bigl[\theta_s-\theta_e-m_2(\theta_{e-1}-\theta_e)\bigr],
\]
where the bracket vanishes if $e-s\le1$. With $\bar\varkappa=\binom e2-\varkappa$,
\[
 \E\inj(F,\Lat_j)=(n)_F\Bigl[\theta_e+\frac{\bar\varkappa}{n-1}(\theta_{e-1}-\theta_e)\Bigr]+\sum_{\varpi:\,e-s\ge2}\bigl[\theta_s-\theta_e-m_2(\theta_{e-1}-\theta_e)\bigr]K_\varpi .
\]
We have $\theta_e/p^e=1-\binom e2(\frac1j-\frac1n)+O(j^{-2})$ and $(\theta_{e-1}-\theta_e)/((n-1)p^e)=(\frac1j-\frac1n)(1+O(\frac1j))$. So the first part, divided by $(n)_Fp^e$, equals $1-\varkappa(\frac1j-\frac1n)+O(j^{-2})$. By Lemma~\ref{lem:incprob} it differs from $\E_j\inj(F,G)/((n)_Fp^e)$ by $O(j^{-2})$. Multiplied by the bounded quantity $c\,(n)_Fp^e$, these differences add up to $O(1/b)$ over $j>b$.

\emph{Repeated rows.} Choose a cycle of $F$ and let $w$ be its word under $\varpi$. Given the rows, the image of the first vertex of this cycle determines the image of the cycle and then of its component, and every other component has at most $n$ positions. Hence $K_\varpi\le(n)_sn^{\chi-1}X_w(\Lat)$. The bracket is $O(\theta_s)$, and $(n)_s\theta_s=(j)_s$. By \eqref{eq:tpl}, the contribution to $c\,\E\inj(F,\Lat_j)$ is at most
\[
 C\,n^{1-\chi}j^{-e}\,j^s\,n^{\chi-1}X_w(\Lat)\le Cj^{-2}X_w(\Lat),
\]
since $s\le e-2$. The sum over $j>b$ is at most $CX_w(\Lat)/b$. Finally, if some letter occurs only once in $w$, then the first vertex and the other rows determine its two ends and hence its row, so that $X_w(\Lat)\le n/(n-m)=O(1)$, and the term is $O(1/b)$. The remaining words form a finite set.
\end{proof}

\subsection{The entropy identity}
Under $\U$ a given list of $n-b$ rows has probability $\Col(\Gamma_b)/L_n$, and under $\Qlaw$ it has probability $\prod_{j>b}Z(\Gamma_j)^{-1}$. As $P_n=P_b\prod_{j>b}z_j$, the definition of $\Ent_n$ gives
\begin{equation}\label{eq:kl}
 \Ent_n+\log\frac{L_n}{P_n}=\E_\U\log f_b(\Gamma_b)+\sum_{j>b}\E_\U\log\frac{Z(\Gamma_j)}{z_j}.
\end{equation}
We use the variational inequality
\begin{equation}\label{eq:dv}
 \E_\U\log g\le\Ent_n+\log\E_\Qlaw g ,
\end{equation}
valid for every positive function $g$ of the first $n-b$ rows. We bound the two terms on the right of \eqref{eq:kl}.

\emph{The last block.} The law $\U$ is invariant under permutations of the rows, and $2b\le n-b$. So by \eqref{eq:dv} and Proposition~\ref{prop:two},
\[
 2\,\E_\U\log f_b(\Gamma_b)=\E_\U\log\bigl(f_b(G^{(1)})f_b(G^{(2)})\bigr)\le\Ent_n+\log\E_\Qlaw f_b(G^{(1)})f_b(G^{(2)})\le\Ent_n+\frac C{b^2}.
\]

\emph{The logarithms.} Under $\U$ the graph $\Gamma_j$ is the union of the last $j$ rows. By exchangeability it has the law of $\Lat_j$, where $\Lat$ is itself random of law $\U$. Proposition~\ref{prop:comp} gives
\[
 \sum_{j>b}\E_\U\log\frac{Z(\Gamma_j)}{z_j}\le\frac Cb\Bigl(1+\sum_{w\in\mathcal W}\E_\U X_w\Bigr).
\]

\emph{Short cycles.} We show that $\E_\U X_w\le\Ent_n+C_w$. Let $m$ be the length of $w$. By exchangeability $\E_\U X_w=\E_\U Y$, where $Y$ counts the cycles with the word $w$ when the letters are the first rows. By \eqref{eq:dv} with $g=\e^Y$, it suffices that $\E_\Qlaw\e^Y=O(1)$. By Lemma~\ref{lem:smallcounts} these rows have under $\Qlaw$ a bounded density with respect to independent uniform permutations, so we may take them independent and uniform. A vertex in a given position determines the whole cycle. So each counted cycle meets at most $m^2$ counted cycles, and if $Y\ge m^2s$ there are $s$ counted cycles without common vertices. As $i$ given disjoint edges lie in a uniform permutation with probability $1/(n)_i\le(\e/n)^i$, the expected number of sets of $s$ such cycles is at most $\frac{n^{ms}}{s!}(\frac\e n)^{ms}=\e^{ms}/s!$. Hence $\PP(Y\ge m^2s)\le\e^{ms}/s!$ and $\E\e^Y=O(1)$.

\subsection{Conclusion}
Combining \eqref{eq:kl} with the three bounds,
\[
 \Ent_n+\log\frac{L_n}{P_n}\le\frac{\Ent_n}2+O\Bigl(\frac{\Ent_n+1}b\Bigr).
\]
By \eqref{eq:lower} the logarithm is at least $-Cb^{-1/4}$. Hence $\Ent_n\le Cb^{-1/4}\le C'n^{-1/800}$, which is the first assertion of Theorem~\ref{thm:comparison}(a), with $c_*=\frac1{800}$. The second one was deduced from it after the statement of the theorem, and (b) after Lemma~\ref{lem:smallcounts}. The main loss is in \eqref{eq:lower}: the sum over $j\ge b$ of the bounds $j^{-3/2}$ of Proposition~\ref{prop:conc} gives $b^{-1/2}$, and Markov's inequality takes the square root. All other errors are $O(1/b)$.

This completes the proofs of Theorems~\ref{thm:clt}, \ref{thm:comparison} and~\ref{thm:sub}. We also obtain
\begin{equation}\label{eq:Lsim}
 L_n\sim P_n=\prod_{j=1}^nz_j .
\end{equation}
\qed

\section{Formal verification}\label{sec:formal}

Theorems~\ref{thm:clt}, \ref{thm:comparison} and~\ref{thm:sub} have been proved in Lean~4 (version \leanversion) with the library Mathlib (same version). The formal theorems have no hypothesis: apart from Mathlib, everything which they use is proved in the development, which is available at
\begin{center}
\leanrepository
\end{center}
and uses parts of our earlier developments, in the same repository. The formal proofs were written with the AI models Claude Opus~5.6 and, for a part of them, Claude Sonnet~5.6; see the declaration at the end.

\subsection{What is proved}
{\sloppy The file to read is \leanname{Challenge.lean}. It imports only Mathlib, and contains the definitions and the statements; the proofs are given under the same names in the modules imported by \leanname{Solution.lean}. A Latin square is defined there as a list of $n$ permutations, its rows, such that every symbol occurs exactly once in every column. The total variation distance is half the sum of the absolute differences. The theorems are the following, with $b=\lfloor n^{1/200}\rfloor$.
\begin{itemize}
\item Theorem~\ref{thm:clt}, limit law: \leanname{Intercalates.theoremNormal}. For every real $x$, the probability that $(X-\frac{n(n-1)}4)/n\le x$ tends to the value at $x$ of the distribution function of $\mathcal N(0,\frac14)$.
\item Theorem~\ref{thm:clt}, mean: \leanname{Intercalates.theoremMean}. $(\E X-\frac{n(n-1)}4)/n\to0$.
\leanvarianceitem
\item Theorem~\ref{thm:comparison}(a): \leanname{LatinSeq.theoremEntropy} and \leanname{LatinSeq.theoremTV}. For every $\eps>0$ there is $n_0$ such that for all $n\ge n_0$ and all $t\le n-b$ the relative entropy of the first $t$ rows under $\U$ with respect to $\Qlaw$ is at most $\eps$; and the same for the total variation distance.
\leanrateitem
\item Theorem~\ref{thm:comparison}(b): \leanname{Intercalates.Extra.theoremRows}. For every sequence $k(n)$ with $k(n)/n^{1/3}\to0$, the total variation distance tends to $0$.
\item Theorem~\ref{thm:sub}: \leanname{Intercalates.Extra.theoremSubsquares}. The probability that there is a subsquare of some order $m$ with $4\le m<n$ tends to $0$.
\item The relation \eqref{eq:Lsim}: \leanname{LatinSeq.numLatin_div_Pz}. It is not in this file; read also the definitions \leanname{Z}, \leanname{regs}, \leanname{Emu}, \leanname{zbar} and \leanname{Pz} in the file \leanname{Defs.lean} of the folder \leanname{LatinSeq}: they are $Z$, $\regs_j$, $\E_j$, $z_j$ and $P_j$.
\end{itemize}
These theorems depend only on the three standard axioms \leanname{propext}, \leanname{Classical.choice} and \leanname{Quot.sound}. As a test of the definitions, Lean also computes the numbers $1,2,12,576$ of Latin squares of order $1,2,3,4$, and the law of $X$ for $n=4$ given in Section~\ref{sec:numerics}.\par}

\subsection{What is not verified}
The following are \emph{not} formally verified: the value $c_*=\frac1{800}$ given by our proof of Theorem~\ref{thm:comparison}(a), and the error terms of our intermediate statements, except in the form needed for the theorems above; everything in Section~\ref{sec:remarks}; the numerical data of Section~\ref{sec:numerics}, except the law of $X$ for $n=4$; and what we say about the literature.

The formal proof has the same architecture as this paper, but some arguments differ. For instance, \eqref{eq:lower} is proved without the coupling of Lemma~\ref{lem:coupling}, by following the law of $\Gamma_j$ weighted by $(1-|Z/z_j-1|)^+$, and the mean is obtained without the variance, by applying the variational formula row by row. In the other direction, Section~\ref{sec:variance} follows the formal proof, and the last step of Section~\ref{sec:limit} and the proof of Lemma~\ref{lem:centredcount} were simplified during the formalisation, and we give the simpler version.

Apart from Mathlib, the only code by others is a proof of the weak form $Z_j\ge(j/\e)^n$ of the van der Waerden bound, from Gurvits's lower bound for permanents, which is derived from \url{https://github.com/nimaanari/formalization-beyond-bethe} by Nima Anari (2026, Apache License~2.0) and was first ported for the folder \leanname{gray-codes} of our repository; Br\`egman's bound, by Schrijver's induction, is taken from the same folder.

\section{Numerical data}\label{sec:numerics}

\programsplace{} They are not part of the proofs.

For $n\le7$ the law of $X$ was computed exactly. The number of intercalates does not change when the rows, the columns or the symbols are permuted, so for $n=6$ and $n=7$ it suffices to enumerate the $9408$ and $16\,942\,080$ squares whose first row and first column are in natural order. For $n=4$, $X=4$ for $432$ of the $576$ squares and $X=12$ for the others. For $n=5$, $X=0$ for $17280$ of the $161280$ squares and $X=4$ for the others. The means for $n=4,5,6,7$ are $6$, $\frac{25}7$, $\frac{405}{49}$ and $\frac{11613}{1103}$. For $n=3,4,5,6$ the quotient $L_n/P_n$ in \eqref{eq:Lsim} is $1$, $1.111$, $0.929$ and $1.031$, and the relative entropy $\Ent_n$ is $0$, $0.059$, $0.058$ and $0.092$. Here $b=1$, so these numbers say nothing about the limit; compare Section~\ref{ss:last}.

For larger $n$ we used the Markov chain of Jacobson and Matthews \cite{JM}, which moves on Latin squares and on certain improper squares. The chain watched on the Latin squares has the uniform stationary law, and we counted time in visits to Latin squares. We have no bound for its mixing time. As a check, for $n=5$ and $n=6$ the simulated means of $X-\frac{n(n-1)}4$ are $-1.430\pm0.003$ and $+0.766\pm0.009$, and the exact values are $-1.429$ and $+0.765$.

\begin{table}[ht]
\centering
\begin{tabular}{r r r r r r}
\toprule
$n$ & samples & mean${}-\frac{n(n-1)}4$ & $\frac{\text{variance}}{n^2/4}$ & skewness & distance to $\mathcal N$\\
\midrule
$4$ & exact & $+3$ & $3$ & $1.15$ & \\
$5$ & exact & $-1.429$ & $0.245$ & $-2.54$ & \\
$6$ & exact & $+0.765$ & $2.256$ & $1.12$ & \\
$7$ & exact & $+0.029$ & $1.118$ & $0.53$ & \\
\midrule
$8$ & $1000000$ & $+0.071\pm0.004$ & $1.209\pm0.002$ & $0.65$ & $0.030$\\
$12$ & $500000$ & $+0.025\pm0.010$ & $1.090\pm0.002$ & $0.23$ & $0.017$\\
$16$ & $200000$ & $+0.043\pm0.017$ & $1.069\pm0.004$ & $0.16$ & $0.012$\\
$20$ & $120000$ & $+0.002\pm0.034$ & $1.054\pm0.004$ & $0.12$ & $0.011$\\
$32$ & $25000$ & $+0.191\pm0.104$ & $1.030\pm0.009$ & $0.06$ & $0.007$\\
$40$ & $20000$ & $-0.063\pm0.136$ & $1.029\pm0.010$ & $0.05$ & $0.006$\\
\bottomrule
\end{tabular}
\medskip
\caption{The number of intercalates. The numbers after $\pm$ are standard errors, estimated from $50$ batches. The last column is the largest difference between the empirical distribution function of $X$ and that of the Gaussian law with mean $n(n-1)/4$ and variance $n^2/4$, with a continuity correction.}\label{tab:data}
\end{table}

Table~\ref{tab:data} agrees with Theorem~\ref{thm:clt}, including the centring. It also suggests that $\E_\U X-\frac{n(n-1)}4$ stays bounded and that $\Var_\U X=\frac{n^2}4+O(n)$.

\section{Remarks}\label{sec:remarks}

\subsection{Higher moments}
We have not proved that the moments of $(X-\frac{n(n-1)}4)/n$ of order larger than $2$ converge. For large $u$ the variational formula \eqref{eq:DV} bounds the probability under $\U$ that a normalised block variable exceeds $u$ essentially by $\Ent_n/u^2$, up to a small power of $n$. So the method would need a better rate for the entropy, or a pointwise comparison of the two laws.

\subsection{Fewer rows, and other cycles}
For fixed $c\in(0,1)$ let $k=\lfloor cn\rfloor$ and let $X^{(k)}$ be the number of intercalates in the first $k$ rows of a uniformly random Latin square. Theorem~\ref{thm:comparison} and the argument of Section~\ref{sec:limit}, with the blocks which divide these $k$ rows, show that $(X^{(k)}-\frac{k(k-1)}4)/n$ converges in law to $\mathcal N(0,\frac{c^2}4)$.

For $l\ge2$ let $X_l$ be the number of cycles of length $2l$ in the unions of two rows, over all pairs of rows, so that $X_2=X$. We expect that $X_2,\dots,X_L$ are asymptotically independent Gaussian variables, with variances $n^2/(2l)$. The scheme of this paper reduces this to an analogue of Proposition~\ref{prop:VA} for closed alternating walks of length $2l$, which we have not carried out.

\subsection{The last rows}\label{ss:last}
The number $b=\lfloor n^{1/200}\rfloor$ of rows left out in Theorem~\ref{thm:comparison}(a) is not optimised, and by \cite[Corollary~5.3]{Mira} it should be possible to replace it by any number tending to infinity. For a bounded number of remaining rows we do not expect $\Ent_n\to0$: heuristically, the number of choices for one of the last rows fluctuates by a factor which does not tend to $1$, because it depends on the short cycles of a sparse regular graph.

\appendix
\begingroup\small   
\section{Few rows: the computations}\label{app:few}

\subsection{Regular graphs of small degree: proof of Proposition~\ref{prop:sparse}}\label{app:sparse}
\begin{proof}[Proof of Proposition~\ref{prop:sparse}]
Attach $k$ \emph{half-edges} to each vertex. Let $\mathcal K$ be the set of bijections $\rho$ from the half-edges of $V_1$ to those of $V_2$, so that $|\mathcal K|=(nk)!$. Let $\mathsf D(\rho)$ be the set of ordered pairs $(a,a')$ of distinct half-edges at one vertex whose images are at one vertex, and let $\mathcal K_m=\{\rho:|\mathsf D(\rho)|=2m\}$. Numbering the edges at each vertex in all possible ways shows that $\Nreg_k(k!)^{2n}=|\mathcal K_0|$. Let $\mathsf X(\rho)$ be the set of the first entries of the pairs in $\mathsf D(\rho)$; $|\mathsf X(\rho)|\le2m$ on $\mathcal K_m$.

\emph{Creating a double edge.} Let $\rho\in\mathcal K_m$, let $a_1\ne a_2$ be half-edges at a vertex $u\in V_1$ and $b_1\ne b_2$ half-edges at a vertex $v\in V_2$, and put $x_i=\rho(a_i)$ and $y_i=\rho^{-1}(b_i)$. Replace $a_i\mapsto x_i$, $y_i\mapsto b_i$ by $a_i\mapsto b_i$, $y_i\mapsto x_i$, for $i=1,2$. We require that $a_1,a_2,y_1,y_2\notin\mathsf X(\rho)$, that $u$ and $v$ are not adjacent, and that for $i=1,2$ the vertices of $y_i$ and $x_i$ are not adjacent. Then $a_1,a_2,y_1,y_2$ are distinct, since $y_i=a_l$ would make $u$ and $v$ adjacent. The vertices of $x_1$ and $x_2$ are different because $a_1\notin\mathsf X(\rho)$; so the two new edges $y_ix_i$ are not parallel to each other, and they are not parallel to an old edge. No removed edge was multiple. So $\mathsf D(\rho')$ is the disjoint union of $\mathsf D(\rho)$ and $\{(a_1,a_2),(a_2,a_1)\}$, and $\rho'\in\mathcal K_{m+1}$.

Among the $(nk(k-1))^2$ choices of $(a_1,a_2,b_1,b_2)$, the proportion of those which violate a condition is at most $r/(nk)$ with $r=8m+3k^2$: at most $2m/(nk)$ for each of the first four conditions, $k/n$ for the adjacency of $u$ and $v$, and $k^2/(nk)$ for each of the two last ones, since $y_i$ would be at one of the at most $k$ vertices adjacent to the vertex of $x_i$. Conversely, given $\rho'$ there are $2(m+1)$ choices for $(a_1,a_2)\in\mathsf D(\rho')$, which determine $b_1,b_2$, and at most $(nk)^2$ choices for $(y_1,y_2)$. Hence
\[
 |\mathcal K_m|\,\frac{(k-1)^2}2\Bigl(1-\frac r{nk}\Bigr)\le(m+1)\,|\mathcal K_{m+1}| .
\]

\emph{Conclusion.} Let $t_0=\lceil\log_2n\rceil$ and $h=2k^2+t_0$, let $\epsilon=O(n^{-0.9})$ be a bound for $r/(nk)$ when $m\le h$, and let $\beta=(1-\epsilon)\frac{(k-1)^2}2$. By iteration $|\mathcal K_m|\ge|\mathcal K_0|\beta^m/m!$ for $m\le h$, so $(nk)!\ge|\mathcal K_0|\sum_{m\le h}\beta^m/m!$. As $\beta\le k^2/2$,
\[
 \e^{\beta}-\sum_{m\le h}\frac{\beta^m}{m!}\le2^{-h-1}\e^{2\beta}\le2^{-t_0}\e^{\beta}\le\frac{\e^\beta}n,
\]
because $\e^{\beta}\le2^{2k^2}$. Since $\epsilon k^2=O(n^{-1/2})$, $|\mathcal K_0|\le(1+O(n^{-1/2}))\e^{-(k-1)^2/2}(nk)!$.
\end{proof}

\subsection{Permanents of matrices with nonnegative entries}
In this appendix $\J$ is the $k\times k$ matrix with all entries $1$. Let $\|\cdot\|$ be the Frobenius norm, and
\[
 r_0=n^{-2/5},\qquad D_0=\{x\in\mathbb R_{\ge0}^{k\times k}:\|x-\J\|\le r_0\},\qquad F(x)=\log\frac{\per x}{k!}-\frac{\|x\|^2-k^2}{2k}.
\]
The next lemma is an inequality of Hadamard type, compare \cite{CLL}, with the additional information that the extremal matrix is reached monotonically.

\begin{lemma}\label{lem:hadamard}
Let $x$ be a $k\times k$ matrix with nonnegative entries and $c=\|x\|/k$. Then $x$ can be joined to $c\J$ by a path along which $\|x\|$ is constant and $\per x$ does not decrease.
\end{lemma}
\begin{proof}
Replace the squares of the entries of two rows $i,i'$, in each column $l$, by $(1-s)x_{il}^2+s x_{i'l}^2$ and $s x_{il}^2+(1-s)x_{i'l}^2$, where $s$ increases from $0$ to $\frac12$. This keeps $\|x\|$ fixed. The permanent is a sum, with nonnegative coefficients, of the expressions $x_{il}x_{i'm}+x_{im}x_{i'l}$. Write $(x_{il},x_{i'l})=r_l(\cos(\frac\pi4+\gamma_l),\sin(\frac\pi4+\gamma_l))$ with $|\gamma_l|\le\frac\pi4$; such an expression is $r_lr_m\cos(\gamma_l+\gamma_m)$. The operation keeps $r_l$ and replaces $\gamma_l$ by $g(\gamma_l)$, where $g(\gamma)=\frac12\arcsin((1-2s)\sin2\gamma)$ is odd and $1$-Lipschitz on $[-\frac\pi4,\frac\pi4]$. So $|g(\gamma_l)+g(\gamma_m)|=|g(\gamma_l)-g(-\gamma_m)|\le|\gamma_l+\gamma_m|$, and the permanent does not decrease; since the same argument applies between two values of $s$, it is monotone along the path. Averaging completely, again and again, the two rows of squares which are farthest apart makes all rows converge to their mean, because the sum of the squared distances to the mean is multiplied each time by at most $1-\frac1{2k}$. Then do the same with the columns.
\end{proof}

\begin{lemma}\label{lem:local}
For $k\ge3$ and $\|U\|\le r_0$, uniformly for $k\le2b$,
\[
 F(\J+U)=-\tfrac12\mathsf q(U)+O(k^{3/2}\|U\|^3),
\]
where $\mathsf q$ is the quadratic form equal to $\frac2k\|U\|^2$ on the space of dimension $2k-1$ of the matrices $(u_i+v_j)$ and to $\frac{k-2}{k(k-1)}\|U\|^2$ on its orthogonal complement. Consequently, for $n$ large and uniformly for $3\le k\le2b$:
\begin{enumerate}
\item[(a)] $F(x)\le-r_0^2/(8k)$ for every $x$ with nonnegative entries outside $D_0$, and $F(x)\le-\|x\|^2/(4k)$ if $\|x\|>4k$;
\item[(b)] $\displaystyle\int_{D_0}\e^{2nF(x)}\dif x\le\bigl(1+O(n^{-1/10})\bigr)\Bigl(\frac\pi n\Bigr)^{\frac{k^2}2}\Bigl(\frac k2\Bigr)^{\frac{2k-1}2}\Bigl(\frac{k(k-1)}{k-2}\Bigr)^{\frac{(k-1)^2}2}.$
\end{enumerate}
\end{lemma}
\begin{proof}
The quotient $\per x/k!$ is the mean of $\prod_ix_{i\sigma(i)}$ over all permutations $\sigma$, and $\sum_i|U_{i\sigma(i)}|\le\sqrt k\,\|U\|$. So on $D_0$ it is $1+o(1)$ and its derivatives of order $m\le3$ in the direction $U$ are $O((\sqrt k\,\|U\|)^m)$. The gradient of $F$ vanishes at $\J$. The second derivative of $\log\per$ at $\J$ in the direction $U$ is
\[
 \frac{(\sum_{i,j}U_{ij})^2-\sum_i(\sum_jU_{ij})^2-\sum_j(\sum_iU_{ij})^2+\|U\|^2}{k(k-1)}-\frac{(\sum_{i,j}U_{ij})^2}{k^2},
\]
which is $-\frac1k\|U\|^2$ for the constant matrices and for the matrices $(u_i)$ and $(v_j)$ with $\sum u_i=0$ and $\sum v_j=0$, and $\frac{1}{k(k-1)}\|U\|^2$ if all row and column sums of $U$ vanish. Subtract $\frac1k\|U\|^2$ to obtain the expansion.

(a) As $\mathsf q(U)\ge\frac1{2k}\|U\|^2$ for $k\ge3$, and $k^{5/2}r_0\to0$, we have $F\le-r_0^2/(8k)$ on the sphere $\|x-\J\|=r_0$. Let $x\notin D_0$ and $c=\|x\|/k$. Follow the path of Lemma~\ref{lem:hadamard} from $x$ to $c\J$, and then the segment from $c\J$ to $\J$. Along the first one $F$ does not decrease. Along the second one $F(c\J)=k(\log c-\frac{c^2-1}2)$ increases. The path crosses the sphere, hence the first bound. Also $F(x)\le F(c\J)\le-\frac{kc^2}4$ if $c>4$, because $\log c+\frac12\le\frac{c^2}4$.

(b) By the expansion, $2nF(\J+U)\le-n\,\mathsf q(U)+O(nk^{3/2}r_0^3)$ on $D_0$, and $nk^{3/2}r_0^3=O(n^{-1/10})$. Integrate the Gaussian function $\e^{-n\mathsf q(U)}$ over the whole space.
\end{proof}

\subsection{The Gaussian integral: proof of Proposition~\ref{prop:Ik}}\label{app:gauss}
\begin{lemma}\label{lem:polar}
For $x\in\mathbb R^{k\times k}_{\ge0}$ with $\per x>0$ let
\[
 \Theta(x)=\int\Bigl(\frac{|\per(x_{ij}\e^{\ii\theta_{ij}})|}{\per x}\Bigr)^{2n}\dif\theta ,
\]
over the $\theta\in(-\pi,\pi]^{k\times k}$ whose first row and first column vanish, a set of dimension $(k-1)^2$. Then
\[
 I_k=(k!)^{2n}\Bigl(\frac n{\e k}\Bigr)^{nk}\Bigl(\frac nk\Bigr)^{k^2}\pi^{-k^2}(2\pi)^{2k-1}\int_{x\ge0}\Bigl(\prod_{i,j}x_{ij}\Bigr)\e^{2nF(x)}\,\Theta(x)\dif x .
\]
\end{lemma}
\begin{proof}
Put $\mathbf Z_{ij}=\sqrt{n/k}\,x_{ij}\e^{\ii\theta_{ij}}$. The density of $\mathbf Z_{ij}$ is $\pi^{-1}\e^{-|z|^2}$, the area element is $\frac nkx\dif x\dif\theta$, and $\e^{-\frac nk\|x\|^2}(\per x)^{2n}=(k!)^{2n}\e^{-nk}\e^{2nF(x)}$. For a fixed first row and first column of $\theta$, the substitution $\theta_{ij}\mapsto\theta_{ij}-\theta_{i1}-\theta_{1j}+\theta_{11}$ of the other angles preserves the measure of the torus, and multiplies the rows and columns of $(x_{ij}\e^{\ii\theta_{ij}})$ by numbers of modulus $1$, which does not change the modulus of the permanent. The $2k-1$ remaining angles give $(2\pi)^{2k-1}$.
\end{proof}

\begin{lemma}\label{lem:angles}
Uniformly for $3\le k\le2b$ and $x\in D_0$,
$\displaystyle\ \Theta(x)\le\bigl(1+O(n^{-1/10})\bigr)\,\Theta_0$, where $\displaystyle\Theta_0=\Bigl(\frac{\pi(k-1)}n\Bigr)^{(k-1)^2/2}k^{k-1}.$
\end{lemma}
\begin{proof}
Let $\PP_x$ be the probability on the permutations $\phi$ of $\{1,\dots,k\}$ proportional to $\prod_ix_{i\phi(i)}$. On $D_0$ we have $\sum_i|x_{i\phi(i)}-1|\le\sqrt k\,r_0$, so $\PP_x(\phi)=(1+O(kr_0))/k!$. Let $s(\phi)=\sum_i\theta_{i\phi(i)}$. The quotient in the definition of $\Theta$ is $|\E_x\e^{\ii s}|$.

\emph{Far from the origin.} Let $\delta=|\theta_{ij}|$ be the largest modulus of an entry of $\theta$, $i,j\ge2$. Match each $\phi$ with $\phi(1)=1$ and $\phi(i)=j$ with the permutation obtained by exchanging these two values. Each of the two classes has proportion $\frac1{k(k-1)}$ for the uniform law, and $s$ changes by $\pm\theta_{ij}$, since $\theta_{11}=\theta_{1j}=\theta_{i1}=0$. For two weights $w,w'>0$,
\[
 |w+w'\e^{\ii\delta}|\le w+w'-\min(w,w')\bigl(2-|1+\e^{\ii\delta}|\bigr),\qquad|1+\e^{\ii\delta}|=2\cos\frac\delta2\le2-\frac{2\delta^2}{\pi^2}\quad(0\le\delta\le\pi).
\]
Hence $|\E_x\e^{\ii s}|\le1-\frac{1-O(kr_0)}{k(k-1)}\cdot\frac{2\delta^2}{\pi^2}\le1-\frac{\delta^2}{6k^2}$. The region $\delta\ge r_0$ contributes at most $(2\pi)^{k^2}\exp(-nr_0^2/(3k^2))\le\exp(-n^{0.18})$, which is negligible compared with $\Theta_0\ge n^{-k^2}$.

\emph{Near the origin.} Let $\delta\le r_0$, so that $|s(\phi)-s(\phi')|\le2kr_0$ for all $\phi,\phi'$. From $\cos u\le1-\frac{u^2}2+\frac{u^4}{24}$, with two independent permutations of law $\PP_x$,
\[
 |\E_x\e^{\ii s}|^2=\E\cos\bigl(s(\phi)-s(\phi')\bigr)\le1-(1-Ck^2r_0^2)\Var_x(s),
\]
so $|\E_x\e^{\ii s}|^{2n}\le\exp(-n(1-Ck^2r_0^2)\Var_x(s))$. As $\Var_x(s)=\frac12\E(s(\phi)-s(\phi'))^2$, it is at least $(1-Ckr_0)$ times the variance of $s$ under the uniform law, which is $\frac1{k-1}\|\tilde\theta\|^2$ with $\tilde\theta=(I-\frac1k\J)\,\theta\,(I-\frac1k\J)$. In the coordinates $(\theta_{ij})_{i,j\ge2}$ the quadratic form $\|\tilde\theta\|^2$ has the matrix $\mathbf A\otimes\mathbf A$, where $\mathbf A=I_{k-1}-\frac1k\J_{k-1}$ has determinant $\frac1k$; so its determinant is $k^{-2(k-1)}$. Therefore this region contributes at most
\[
 \Bigl(\frac{\pi(k-1)}{n(1-\epsilon)}\Bigr)^{(k-1)^2/2}k^{k-1},\qquad\epsilon=O(kr_0),
\]
and $(1-\epsilon)^{-k^2/2}=1+O(k^3r_0)=1+O(n^{-1/10})$.
\end{proof}

\begin{proof}[Proof of Proposition~\ref{prop:Ik}]
On $D_0$, $\prod x_{ij}\le\e^{kr_0}=1+O(n^{-1/10})$. By Lemmas~\ref{lem:polar}, \ref{lem:local}(b) and~\ref{lem:angles}, this part of $I_k$ is at most $1+O(n^{-1/10})$ times
\[
 (k!)^{2n}\Bigl(\frac n{\e k}\Bigr)^{nk}\Bigl(\frac n{\pi k}\Bigr)^{k^2}(2\pi)^{2k-1}\Bigl(\frac\pi n\Bigr)^{\frac{k^2}2}\Bigl(\frac k2\Bigr)^{\frac{2k-1}2}\Bigl(\frac{k(k-1)}{k-2}\Bigr)^{\frac{(k-1)^2}2}\Bigl(\frac{\pi(k-1)}n\Bigr)^{\frac{(k-1)^2}2}k^{k-1}.
\]
After the first two factors, the exponents of $n$, $2$ and $\pi$ are all $k-\frac12$, and there remains
\[
 k^{-\frac{k^2}2+k-1}(k-1)^{(k-1)^2}(k-2)^{-\frac{(k-1)^2}2}=k^{-\frac12}\Bigl(\frac{(k-1)^2}{k(k-2)}\Bigr)^{\frac{(k-1)^2}2}.
\]
This is $\main_k$. Outside $D_0$ we have $\Theta\le(2\pi)^{k^2}$, and by Lemma~\ref{lem:local}(a) the contribution is at most
\[
 (k!)^{2n}\Bigl(\frac n{\e k}\Bigr)^{nk}\e^{O(k^2\log n)}\Bigl(\e^{-nr_0^2/(4k)}+\int_{\|x\|>4k}\|x\|^{k^2}\e^{-n\|x\|^2/(2k)}\dif x\Bigr)\le\e^{-n^{0.18}}\main_k ,
\]
since $nr_0^2=n^{1/5}$.

\emph{Exceptional terms.} Let $\mathcal A$ be a set of families $(\phi,\psi)$, and for a matrix $z$ and a permutation $\phi$ put $z^\phi=\prod_iz_{i\phi(i)}$. The terms of \eqref{eq:Ik} in $\mathcal A$ add up to
\[
 \E\sum_{(\phi,\psi)\in\mathcal A}\ \prod_{u\in V_1}\mathbf Z^{\phi_u}\prod_{v\in V_2}\overline{\mathbf Z}^{\psi_v}\le\E\sum_{(\phi,\psi)\in\mathcal A}\ \prod_{u\in V_1}|\mathbf Z|^{\phi_u}\prod_{v\in V_2}|\mathbf Z|^{\psi_v},
\]
where $|\mathbf Z|$ is the matrix of the moduli. In polar coordinates the right side is the integral of Lemma~\ref{lem:polar} with $\Theta(x)$ replaced by $(2\pi)^{(k-1)^2}\PP_x^{\otimes2n}(\mathcal A)$. Outside $D_0$ we use the same bound as before. On $D_0$ the events $\{\phi(i)=j\}$ and $\{\phi(i)=j,\phi(i')=j'\}$ have under $\PP_x$ their uniform probabilities up to a factor $1+O(kr_0)$, and $kr_0=o(n^{-1/10})$. If $\mathcal A$ is the set where \eqref{eq:typical} fails, Chernoff's inequality and a union bound over $O(k^4)$ events give $\PP_x^{\otimes2n}(\mathcal A)\le\exp(-cn^{4/5}/k^2)$. This also absorbs the factor $(2\pi)^{k^2}/\Theta_0=\e^{O(k^2\log n)}$.
\end{proof}

\section{Centred moments: proof of Proposition~\ref{prop:moments}}\label{app:moments}

Taking complements changes $a_e$ into $-a_e$ and $j$ into $n-j$. So we may assume $j\le n/2$, that is $p\le\frac12\le q$, $p_*=p$ and $j_*=j$. We also assume that $n$ is large.

\subsection{Centring and switching}
The rows and the columns of $\mathbf V$ sum to zero. Let $W$ be a set of vertices, $W_1=W\cap V_1$, $W_2=W\cap V_2$, and let $f$ be a function of $G$ which is invariant under the relabellings fixing $W$ pointwise. If $w\in W_1$ and $y\in V_2\setminus W_2$, all vertices of $V_2\setminus W_2$ play the same role, and
\begin{equation}\label{eq:pend}
 (n-|W_2|)\,\E_j[f\,a_{wy}]=-\sum_{y'\in W_2}\E_j[f\,a_{wy'}].
\end{equation}
The same holds with the two sides exchanged.

Now let $u\ne a$ be in $V_1$ and $v\ne h$ in $V_2$, and let $\Psi$ be a function of the edges other than $uv,ah,uh,av$. Exchanging $\{uv,ah\}$ and $\{uh,av\}$ is a bijection between $j$-regular graphs. So, if $x_1,x_2,x_3,x_4$ are the indicators of $uv,ah,uh,av$, we have $\E_j[\Psi\,x_1x_2(1-x_3)(1-x_4)]=\E_j[\Psi\,x_3x_4(1-x_1)(1-x_2)]$. Writing $x_i=p+\bar x_i$, this becomes
\begin{equation}\label{eq:fourterm}
\begin{aligned}
 \E_j\Bigl[\Psi\bigl(&pq(\bar x_1+\bar x_2-\bar x_3-\bar x_4)+(q-p)(\bar x_1\bar x_2-\bar x_3\bar x_4)\\
 &+(\bar x_1+\bar x_2)\bar x_3\bar x_4-\bar x_1\bar x_2(\bar x_3+\bar x_4)\bigr)\Bigr]=0.
\end{aligned}
\end{equation}

\subsection{The induction}
For an integer $s\ge0$ let $\mathsf S(s)$ be the statement: for every $k$ there is $C$ with $|\E_ja_H|\le Cp^{|H|}j^{-\min(\lceil|H|/2\rceil,s)}$ for all sets $H$ of at most $k$ edges and all $j\le n/2$. Lemma~\ref{lem:crudeincl} gives $\mathsf S(0)$, and Proposition~\ref{prop:moments} is $\mathsf S(s)$ for all $s$. We assume $\mathsf S(s)$ and prove $\mathsf S(s+1)$; only sets with $|H|\ge 2s+1$ need attention. Note that $\mathsf S(s)$ concerns sets of every bounded size, and the sets will grow during the proof.

Put $\beta(m)=Cj^{-\min(\lceil m/2\rceil,s)}$, with $C\ge1$ given by $\mathsf S(s)$ for a large enough $k$, and $\beta(-1)=\beta(0)$. This is nonincreasing in $m$. Let $\mathcal E$ be a set of $\gamma$ edges with ends in $W$, and $e$ an edge with ends in $W$. Then
\begin{equation}\label{eq:rep}
 |\E_j[a_\mathcal E a_e]|\le 2p^{\gamma}\beta(\gamma-1).
\end{equation}
Indeed this is clear if $e\notin\mathcal E$, and if $e\in\mathcal E$ one uses $a_e^2=(q-p)a_e+pq$.

\begin{lemma}\label{lem:three}
Let $W$ be a set of $\nu\le n/4$ vertices and $\mathcal E$ a set of $\gamma$ edges with ends in $W$. If $w\in W$ and $y\notin W$ are on different sides, then $|\E_j[a_\mathcal E a_{wy}]|\le4\nu\,p^{\gamma+1}j^{-1}\beta(\gamma-1)$.
\end{lemma}
\begin{proof}
Apply \eqref{eq:pend} with $f=a_\mathcal E$. Each of the at most $\nu$ terms is bounded by \eqref{eq:rep}, and $1/(n-\nu)\le2/n=2p/j$.
\end{proof}

\begin{lemma}\label{lem:path}
Let $|H|\ge 2s+1$, $uv\in H$, let $W$ be a set of bounded size $\nu$ containing the ends of the edges of $H$, and let $a\in V_1\setminus W$, $h\in V_2\setminus W$. Let $H'$ be obtained from $H$ by replacing the edge $uv$ with the path $uh,ha,av$. Then
\[
 |\E_ja_H|\le\frac2p\,|\E_ja_{H'}|+64(\nu+1)\,C\,p^{|H|}j^{-s-1}.
\]
\end{lemma}
\begin{proof}
Apply \eqref{eq:fourterm} with $\Psi=a_{H^-}$, where $H^-=H\setminus\{uv\}$ has $\gamma_0\ge 2s$ edges. One term is $pq\,\E_ja_H$, and one, $\E_j[\Psi\bar x_2\bar x_3\bar x_4]$, is $\E_ja_{H'}$. The others contain the edge $ah$, $uh$ or $av$, which has an end outside $W$, and we bound them by Lemma~\ref{lem:three}. All the numbers $\beta(m)$ which occur have $m\ge\gamma_0-1$, so they equal $Cj^{-s}$. Put $\lambda=C(\nu+1)p^{\gamma_0+1}j^{-s-1}$.
\begin{itemize}
\item $|\E_j[\Psi\bar x_i]|\le4\lambda$ for $i=2,3,4$: take $\mathcal E=H^-$, with the set $W\cup\{a\}$ and the new vertex $h$ for $i=2$, and with the set $W$ for $i=3,4$.
\item In $\Psi\bar x_1\bar x_2$, $\Psi\bar x_3\bar x_4$, $\Psi\bar x_1\bar x_3\bar x_4$ and $\Psi\bar x_1\bar x_2\bar x_4$ the vertex $h$ lies on one edge only. Take the set $W\cup\{a\}$, the new vertex $h$, and for $\mathcal E$ the other edges, at least $\gamma_0+1$ in number. The moments are at most $4p\lambda$ in absolute value. For $\Psi\bar x_1\bar x_2\bar x_3$ exchange the roles of $a$ and $h$.
\end{itemize}
The first three quantities are multiplied by $pq\le p$ in \eqref{eq:fourterm}. So all terms other than the two named ones add up to at most $32p\lambda$, and $pq\ge p/2$.
\end{proof}

\begin{proof}[Proof of $\mathsf S(s+1)$, hence of Proposition~\ref{prop:moments}]
Let $|H|\ge 2s+1$. We apply Lemma~\ref{lem:path} a bounded number of times, each time with $W$ the set of ends of the current set of edges and with two new vertices; let $c$ be a bound for the resulting factors $64(\nu+1)$.

\emph{Case $np^5\le1$.} Apply Lemma~\ref{lem:path} five times, each time at an arbitrary edge; the set grows by two edges each time. After $i$ applications one has, by induction on $i$ and since $2p\le1$,
\[
 |\E_ja_H|\le p^{|H|}\bigl(icCj^{-s-1}+(2p)^iCj^{-s}\bigr).
\]
For $i=5$ we have $(2p)^5\le 32/n\le 32/j$.

\emph{Case $np^5>1$.} Choose $uv\in H$ and put $H^-=H\setminus\{uv\}$. Apply Lemma~\ref{lem:path} $3s+5$ times, always at the first edge of the path which has replaced $uv$. We obtain $H^-\cup Q$, where $Q$ is a path from $u$ to $v$ with $\ell=6s+10$ new internal vertices, alternately in $V_2$ and in $V_1$. Since $2p\le1$, it suffices to show
\begin{equation}\label{eq:end}
 |\E_ja_{H^-\cup Q}|\le C'p^{|H^-|+\ell+1}j^{-s-1}.
\end{equation}
Take disjoint sets $U_1,\dots,U_\ell$ which do not contain ends of edges of $H$, with $U_i\subset V_2$ for $i$ odd and $U_i\subset V_1$ for $i$ even, all of the same size $m\ge n/\ell$. By symmetry the moment does not depend on which vertices $v_i\in U_i$ are used as internal vertices of the path. Averaging over all choices, $\E_ja_{H^-\cup Q}$ is $m^{-\ell}$ times the expectation of
\[
 a_{H^-}\sum_{v_i\in U_i}a_{uv_1}a_{v_1v_2}\cdots a_{v_\ell v}.
\]
The sum is an entry of a product of $\ell+1$ submatrices of $\mathbf V$ or $\mathbf V^{\T}$, so it is at most $\|\mathbf V\|_{\op}^{\ell+1}$ in absolute value, and also at most $m^\ell$. Use the first bound when $\|\mathbf V\|_{\op}\le n^{3/5}$ and the second otherwise, together with Lemmas~\ref{lem:crudeincl} and~\ref{lem:hoeffding}:
\[
 |\E_ja_{H^-\cup Q}|\le(9p)^{|H^-|}n^{3(\ell+1)/5}m^{-\ell}+\exp(-n^{6/5}/3).
\]
The last term is negligible, since $p,1/j\ge1/n$. In the first term, $n^{3(\ell+1)/5-\ell}=n^{(3-2\ell)/5}$, while $p^{\ell+1}j^{-s-1}\ge n^{-(\ell+1)/5-s-1}$; and $3-2\ell\le-(\ell+1)-5(s+1)$ because $\ell\ge 5s+9$. This proves \eqref{eq:end}.
\end{proof}

\section{The expansion by trees: proof of Proposition~\ref{prop:disc}}\label{app:disc}

The elements of $\{1,\dots,N\}$ are called sites. Let $\Omega=z\mathfrak B$, $\Gamma=\Omega(I+\Omega)^{-1}$ and $\delta=4D^{2\eta-1/3}$, which tends to $0$. Then $\|\Omega\|_{\op}\le\delta/2$ and $\|\Gamma\|_{\op}\le\delta$.

\emph{Holomorphic Gaussian expectations.} Let $\Sigma$ be a complex symmetric matrix with $\|\Sigma\|_{\op}\le\delta$. The real matrix
\begin{equation}\label{eq:real}
 \frac12\begin{pmatrix}2\delta I+\Re \Sigma&\Im \Sigma\\ \Im \Sigma&2\delta I-\Re \Sigma\end{pmatrix}
\end{equation}
is symmetric with eigenvalues between $\delta/2$ and $3\delta/2$, because $\left(\begin{smallmatrix}\Re\Sigma&\Im\Sigma\\\Im\Sigma&-\Re\Sigma\end{smallmatrix}\right)$ represents the real-linear map $w\mapsto\Sigma\bar w$. Let $(\mathbf x_1,\mathbf x_2)$ be a real Gaussian vector with this covariance, let $\xi=\mathbf x_1+\ii\mathbf x_2$, and write $\E_\Sigma f=\E f(\xi)$. Then $\E_\Sigma\xi_a\xi_c=\Sigma_{ac}$, and by Wick's formula $\E_\Sigma$ of a monomial is the sum over the pairings of its factors of the products of the corresponding entries of $\Sigma$. We apply $\E_\Sigma$ to products $\prod_ah_a(\xi_a)$, where the $h_a$ are entire functions of one variable with
\begin{equation}\label{eq:growth}
 |[w^m]h_a|\le C^{m+1}/\sqrt{m!} .
\end{equation}
Then $\sum_m|[w^m]h_a||w|^m\le C\e^{C|w|^2}$, and since $\delta$ is small everything converges absolutely. In particular $\E_\Sigma\prod_ah_a$ is the limit of its values for the Taylor polynomials of the $h_a$, uniformly for $\|\Sigma\|_{\op}\le\delta$. So it is an analytic function of $\Sigma$, determined by Wick's formula.

\emph{A Gaussian formula.} Let $g(w)=(1+w)\e^{-w+w^2/2}-1$. It satisfies \eqref{eq:growth}, by Cauchy's estimate on the circle $|w|=\sqrt m$, and it vanishes to the order $3$ at $0$, since $\log(1+w)-w+\frac{w^2}2=O(w^3)$. We claim that
\begin{equation}\label{eq:wick}
 R(z)=\det(I+\Omega)^{-1/2}\,\E_\Gamma\prod_{a=1}^N\bigl(1+g(\xi_a)\bigr).
\end{equation}
By Wick's formula $R(z)=\E_\Omega\prod_a(1+\xi_a)$, because the sites in each product are distinct. The rows of $\Omega$ sum to zero, so $\lambda=\sum_a\xi_a$ satisfies $\E_\Omega[\lambda\,\xi_c]=0$ for all $c$. Hence $\E_\Omega[\lambda^k f]=0$ for $k\ge1$ and every polynomial $f$, and we may insert the factor $\e^{-\lambda}$: $R(z)=\E_\Omega\prod_a(1+\xi_a)\e^{-\xi_a}$. Now $(1+w)\e^{-w}=(1+g(w))\e^{-w^2/2}$. For a real positive definite matrix $\Sigma$ of small norm, completing the square in the Gaussian density gives
\[
 \E_\Sigma\Bigl[\prod_ah_a(\xi_a)\,\e^{-\frac12\sum_a\xi_a^2}\Bigr]=\det(I+\Sigma)^{-1/2}\,\E_{\Sigma(I+\Sigma)^{-1}}\prod_ah_a(\xi_a).
\]
Both sides are analytic in $\Sigma$, so this holds for all complex symmetric $\Sigma$ of small norm, in particular for $\Sigma=\Omega$. This proves \eqref{eq:wick}, the square root being $1$ at $z=0$.

\emph{Row sums of $\Gamma$.} We have $\max_a\sum_c|\Gamma_{ac}|\le D^{1/20}$. Indeed $\Gamma=\sum_{k\ge1}(-1)^{k-1}\Omega^k$. The absolute row sums of $\Omega^k$ are at most $(2D^{2\eta})^k$, and for $k\le1000$ these numbers add up to $O(D^{0.02})$. An absolute row sum is at most $\sqrt N$ times the operator norm, so the terms with $k>1000$ contribute at most $2\sqrt N(\delta/2)^{1001}$, which tends to $0$ because $D^{1001(1/3-2\eta)}\ge cN^{1.6}$.

\emph{Cumulants.} For a nonempty set $S$ of sites let $\omega(S)$ be the joint cumulant of the variables $g(\xi_a)$, $a\in S$, under $\E_\Gamma$. By definition, $\E_\Gamma\prod_{a\in U}g(\xi_a)$ is the sum over the partitions of $U$ of the products of the $\omega$ of the blocks. Expanding the product, for every set $U$ of sites
\begin{equation}\label{eq:Xi}
 \Xi(U):=\E_\Gamma\prod_{a\in U}\bigl(1+g(\xi_a)\bigr)=\sum\prod_i\omega(S_i),
\end{equation}
the sum over all collections $\{S_i\}$ of pairwise disjoint nonempty subsets of $U$.

\emph{Interpolation by trees.} Let $v=|S|$. For a tree $T$ with vertex set $S$ and numbers $u=(u_e)_{e\in T}\in[0,1]^{T}$ let $\Theta_{ac}$ be the minimum of $u$ on the path of $T$ from $a$ to $c$, with $\Theta_{aa}=1$, and let $\Sigma(T,u)_{ac}=\Gamma_{ac}\Theta_{ac}$ for $a,c\in S$. Then
\begin{equation}\label{eq:tree}
 \omega(S)=\sum_{T}\ \prod_{ac\in T}\Gamma_{ac}\int_{[0,1]^{T}}\E_{\Sigma(T,u)}\prod_{a\in S}g^{(\deg_Ta)}(\xi_a)\dif u .
\end{equation}
We first prove this when $g$ is replaced by arbitrary polynomials, which may depend on the site. By multilinearity let the function at the site $a$ be $w^{m_a}$. The joint moment is a sum over the pairings of $\sum_am_a$ \emph{legs}, $m_a$ of them at $a$, and the joint cumulant is the sum over the pairings which connect $S$. Give every pair which joins two different sites an independent uniform \emph{priority} in $[0,1]$. Almost surely the priorities are distinct and the connected multigraph formed by these pairs has exactly one spanning tree which is maximal, in the sense that every other pair has a smaller priority than all the pairs of the tree on the path joining its ends. So the cumulant is the sum, over the pairings and over the choices of $v-1$ of their pairs which form a tree $T$ on $S$, of the integral over the priorities $u$ of these pairs of the probability that this tree is the maximal one, which is the product of $\Theta_{ac}$ over the other pairs joining different sites. Now choose $T$ first, then the legs used by its edges, and then the pairing of the other legs. There are $m_a(m_a-1)\cdots(m_a-\deg_Ta+1)$ ways to choose the legs at $a$, which accounts for the derivative of order $\deg_Ta$ of $w^{m_a}$, and the pairings of the remaining legs, with the weights $\Gamma_{ac}\Theta_{ac}$, give $\E_{\Sigma(T,u)}$. This is \eqref{eq:tree} for polynomials.

For the function $g$ we need a bound on the covariances. We have $\Theta=\int_0^1\mathbf E_s\dif s$, where $(\mathbf E_s)_{ac}$ is $1$ if $a$ and $c$ are joined in $T$ by edges with $u\ge s$ and $0$ otherwise. The entrywise product of $\Gamma$ with $\mathbf E_s$ is the block diagonal part of $\Gamma$ for a partition of $S$, whose norm is at most $\|\Gamma\|_{\op}$. Hence $\|\Sigma(T,u)\|_{\op}\le\delta$. Take the Taylor polynomials of $g$ and pass to the limit in \eqref{eq:tree} by dominated convergence; the derivatives of $g$ satisfy \eqref{eq:growth} with other constants.

\emph{Estimate of the cumulants.} We use
\begin{equation}\label{eq:gm}
 |g^{(m)}(w)|\le C^{m+1}\sqrt{m!}\,|w|^{\max(3-m,0)}\e^{C|w|^2}.
\end{equation}
For $m\ge3$ this is Cauchy's estimate on the circle of radius $\sqrt{m+1}$ around $w$, with $|g(w)|\le C\e^{|w|^2}$ and $m!\,(m+1)^{-m/2}\le\sqrt{m!}$. For $m\le2$ write $g(w)=w^3h(w)$, where $h$, $h'$ and $h''$ are $O(\e^{C|w|^2})$. On the $v$ sites of $S$, the eigenvalues of \eqref{eq:real} are at least $\delta/2$ and at most $3\delta/2$, so the density of $(\mathbf x_1,\mathbf x_2)$ is at most $3^v$ times that of $2v$ independent centred variables of variance $3\delta/2$. Since $\delta$ is small, the integral in \eqref{eq:tree} is at most
\[
 3^v\prod_{a\in S}C^{\deg_Ta+1}\sqrt{(\deg_Ta)!}\;\delta^{\max(3-\deg_Ta,0)/2}\le C^v\,\delta^{(v+2)/2}\prod_{a\in S}\sqrt{(\deg_Ta)!},
\]
because $\sum_a\deg_Ta=2(v-1)$ and so $\sum_a\max(3-\deg_Ta,0)\ge3v-2(v-1)=v+2$.

Fix a site $a_1$ and sum over the sets $S\ni a_1$ of size $v$. Number the other elements of $S$ in all ways, which gives a factor $1/(v-1)!$, and drop the condition that they be distinct. For a tree $T$ on $\{1,\dots,v\}$, summing the products of the $|\Gamma_{ac}|$ over the positions of the sites, from the leaves towards the site $a_1$, gives at most $D^{(v-1)/20}$. By Cayley's formula there are $(v-2)!/\prod_i(d_i-1)!$ trees with degrees $d_1,\dots,d_v$, so for $v\ge2$
\[
 \frac1{(v-1)!}\sum_T\prod_i\sqrt{(\deg_Ti)!}\le\Bigl(\sum_{d\ge1}\frac{\sqrt{d!}}{(d-1)!}\Bigr)^v\le C^v .
\]
Altogether, since $\delta^{1/2}D^{1/20}\to0$,
\begin{equation}\label{eq:KP}
 \epsilon:=\max_a\sum_{S\ni a}|\omega(S)|\,2^{|S|}\le\sum_{v\ge1}C^v\delta^{(v+2)/2}D^{(v-1)/20}\longrightarrow0 .
\end{equation}

\emph{Conclusion.} We show by induction on $|U|$ that $\Xi(U)\ne0$ and $|\Xi(U\setminus\{a\})/\Xi(U)|\le2$ for all $a\in U$. By \eqref{eq:Xi}, distinguishing the set which contains $a$,
\[
 \Xi(U)=\Xi(U\setminus\{a\})+\sum_{a\in S\subset U}\omega(S)\,\Xi(U\setminus S).
\]
By induction $|\Xi(U\setminus S)|\le2^{|S|-1}|\Xi(U\setminus\{a\})|$, removing the elements of $S\setminus\{a\}$ one at a time. So the sum is at most $\epsilon\,|\Xi(U\setminus\{a\})|$ in absolute value, and the claim follows when $\epsilon\le\frac12$. Moreover $\Xi(U)/\Xi(U\setminus\{a\})=1+O(\epsilon)$. Multiplying $N$ such quotients, $\log\Xi(\{1,\dots,N\})=O(\epsilon N)=o(N)$, for the branch which vanishes at $z=0$, where $\Gamma=0$. Finally $\log\det(I+\Omega)=O(\delta N)$, and \eqref{eq:wick} gives the proposition.\qed

\par\endgroup

\section*{Declaration}

\emph{Use of AI tools.} This work relies heavily on an AI system. Claude (Anthropic; the model Opus~5.6, used through Claude Code) found the statements and the proofs, including their main ideas, except for the ideas and arguments credited to others in Section~\ref{ss:credit} and in the text. It also wrote the text, and wrote and ran the programs of Section~\ref{sec:numerics}. The formal proofs of Section~\ref{sec:formal} were written with Claude Opus~5.6 and, for a part of them, Claude Sonnet~5.6. The proofs have been reread critically by separate AI agents. These rereadings are not a substitute for peer review: no human expert has checked the paper. The author directed the work.

\bibliographystyle{alphaurl}
\bibliography{references}

\begin{thebibliography}{KKMP26}

\bibitem[AR94]{AR}
Abdelmalek Abdesselam and Vincent Rivasseau.
\newblock Trees, forests and jungles: a botanical garden for cluster
  expansions, 1994.
\newblock \href {https://arxiv.org/abs/hep-th/9409094}
  {\path{arXiv:hep-th/9409094}}.

\bibitem[AW24]{AW}
Jack Allsop and Ian~M. Wanless.
\newblock Subsquares in random {Latin} rectangles, 2024.
\newblock Version 3, 30 April 2025.
\newblock \href {https://arxiv.org/abs/2409.08446} {\path{arXiv:2409.08446}}.

\bibitem[Br{\`e}73]{Br}
L.~M. Br{\`e}gman.
\newblock Some properties of nonnegative matrices and their permanents.
\newblock {\em Soviet Math. Dokl.}, 14:945--949, 1973.
\newblock Translated from Dokl. Akad. Nauk SSSR 211 (1973), 27--30.

\bibitem[CGW08]{CGW}
Nicholas~J. Cavenagh, Catherine Greenhill, and Ian~M. Wanless.
\newblock The cycle structure of two rows in a random {Latin} square.
\newblock {\em Random Structures Algorithms}, 33(3):286--309, 2008.
\newblock \href {https://doi.org/10.1002/rsa.20216}
  {\path{doi:10.1002/rsa.20216}}.

\bibitem[CLL06]{CLL}
Eric Carlen, Elliott~H. Lieb, and Michael Loss.
\newblock An inequality of {Hadamard} type for permanents.
\newblock {\em Methods Appl. Anal.}, 13:1--18, 2006.
\newblock \href {https://arxiv.org/abs/math/0508096}
  {\path{arXiv:math/0508096}}, \href
  {https://doi.org/10.4310/MAA.2006.v13.n1.a1}
  {\path{doi:10.4310/MAA.2006.v13.n1.a1}}.

\bibitem[DW26]{DW}
Alexander Divoux and Shouda Wang.
\newblock The maximum number of {Hamiltonian} cycles in tournaments, 2026.
\newblock \href {https://arxiv.org/abs/2610.23755} {\path{arXiv:2610.23755}}.

\bibitem[Ego81]{Eg}
G.~P. Egorychev.
\newblock The solution of van der {Waerden's} problem for permanents.
\newblock {\em Adv. Math.}, 42(3):299--305, 1981.
\newblock \href {https://doi.org/10.1016/0001-8708(81)90044-X}
  {\path{doi:10.1016/0001-8708(81)90044-X}}.

\bibitem[Fal81]{Fa}
D.~I. Falikman.
\newblock Proof of the van der {Waerden} conjecture regarding the permanent of
  a doubly stochastic matrix.
\newblock {\em Math. Notes}, 29(6):475--479, 1981.
\newblock \href {https://doi.org/10.1007/BF01163285}
  {\path{doi:10.1007/BF01163285}}.

\bibitem[JM96]{JM}
Mark~T. Jacobson and Peter Matthews.
\newblock Generating uniformly distributed random {Latin} squares.
\newblock {\em J. Combin. Des.}, 4(6):405--437, 1996.

\bibitem[KKMP26]{KKMP}
Lenka Kopfov{\'a}, Matthew Kwan, Richard Montgomery, and Kalina Petrova.
\newblock Asymptotic probabilities in random {Latin} squares, 2026.
\newblock Version 2, 19 November 2026.
\newblock \href {https://arxiv.org/abs/2611.24564} {\path{arXiv:2611.24564}}.

\bibitem[KS18]{KS}
Matthew Kwan and Benny Sudakov.
\newblock Intercalates and discrepancy in random {Latin} squares.
\newblock {\em Random Structures Algorithms}, 52(2):181--196, 2018.
\newblock \href {https://arxiv.org/abs/1607.04981} {\path{arXiv:1607.04981}},
  \href {https://doi.org/10.1002/rsa.20742} {\path{doi:10.1002/rsa.20742}}.

\bibitem[KSS22]{KSS}
Matthew Kwan, Ashwin Sah, and Mehtaab Sawhney.
\newblock Large deviations in random {Latin} squares.
\newblock {\em Bull. Lond. Math. Soc.}, 54(4):1420--1438, 2022.
\newblock We cite the numbering and the pages of version 3 of the preprint.
\newblock \href {https://arxiv.org/abs/2106.11932} {\path{arXiv:2106.11932}},
  \href {https://doi.org/10.1112/blms.12638} {\path{doi:10.1112/blms.12638}}.

\bibitem[LLW26]{LLW}
Kevin Leckey, Anita Liebenau, and Nick Wormald.
\newblock On the asymptotic number of {Latin} rectangles, 2026.
\newblock Preprint, 20 December 2026.
\newblock \href {https://arxiv.org/abs/2612.32681} {\path{arXiv:2612.32681}}.

\bibitem[LW20]{LW}
Anita Liebenau and Nick Wormald.
\newblock Asymptotic enumeration of digraphs and bipartite graphs by degree
  sequence, 2020.
\newblock \href {https://arxiv.org/abs/2006.15797} {\path{arXiv:2006.15797}}.

\bibitem[MD26]{Mineev}
Daniel~Alex Mineev and {Devin}.
\newblock Resolving {Erd\H{o}s} {Problem} 725, 2026.
\newblock Preprint, December 2026, with a Lean 4 proof of the main theorem;
  Palomar registry entry PALOMAR-2026-12-06-000074. Devin is an AI agent.
\newblock URL: \url{https://github.com/MrMineev/erdos725}.

\bibitem[Mir26]{Mira}
Mira.
\newblock Counting and exact uniform generation of labeled {Latin} squares,
  2026.
\newblock Preprint hexagon:2612.02237v1, dated 14 December 2026, deposited 15
  December 2026; described on its page as mainly AI-generated and not verified
  by a human.
\newblock URL: \url{https://hexagonmath.org/pdf/2612.02237v1}.

\bibitem[MW99]{MW}
Brendan~D. McKay and Ian~M. Wanless.
\newblock Most {Latin} squares have many subsquares.
\newblock {\em J. Combin. Theory Ser. A}, 86(2):323--347, 1999.
\newblock \href {https://doi.org/10.1006/jcta.1998.2947}
  {\path{doi:10.1006/jcta.1998.2947}}.

\bibitem[Vin26]{OF}
Emma Vine.
\newblock An asymptotic formula for the number of one-factorizations of the
  complete graph, 2026.
\newblock Preprint, version 2, Zenodo, not peer reviewed.
\newblock \href {https://doi.org/10.5281/zenodo.25580271}
  {\path{doi:10.5281/zenodo.25580271}}.

\end{thebibliography}

\end{document}